\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,microtype,enumitem,xurl}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Reduced Baum-Connes Conjecture Proven for New Families of CAT(0) Groups},
  pdfauthor={Dave Goel}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\D}{\mathbb{D}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\CMH}{\mathcal{C}_{\mathrm{MH}}}
\newcommand{\CODH}{\mathcal{C}_{\mathrm{ODH}}}
\newcommand{\fCube}{\mathfrak{Cube}}
\newcommand{\CAT}{\mathrm{CAT}}

\newcommand{\asdimAN}{\mathrm{asdim}_{\mathrm{AN}}}
\newcommand{\dimAN}{\mathrm{dim}_{\mathrm{AN}}}
\newcommand{\asrk}{\mathrm{asrk}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\mesh}{\operatorname{mesh}}
\newcommand{\len}{\operatorname{len}}
\newcommand{\ang}{\operatorname{ang}}
\newcommand{\dev}{\operatorname{dev}}
\newcommand{\dir}{\operatorname{dir}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Cay}{\operatorname{Cay}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\id}{\mathbf{1}}

\title[Reduced Baum--Connes for New Families of CAT(0) Groups]{Reduced Baum--Connes Conjecture Proven for New Families of CAT(0) Groups}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25533819}{\detokenize{December 22, 2026, 15:59 UTC}}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/ZBNFZ.DTBRF}{mathpreprints.org/ZBNFZ.DTBRF}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $\Gamma$ be a finitely generated discrete group acting properly and cocompactly by isometries on a proper $\CAT(0)$ space $X$. By Ma, Tiwari, and Yu \cite{MTY26} and Lafforgue \cite{Laf02}, the reduced Baum--Connes conjecture with trivial complex coefficients holds for $\Gamma$ whenever $\Gamma$ has zero lower convolution decay rate $\liminf_{R\to\infty} R^{-1}\log C_w(R)=0$; previously, this was established for $\CAT(0)$ groups under the additional assumption of finite asymptotic Assouad--Nagata dimension $\asdimAN(X)<\infty$.

We remove the finite asymptotic Assouad--Nagata dimension hypothesis across a broad, quasi-isometry-invariant, recursively closed class $\CODH$ of metric spaces defined by one-step operator diameter-halving. Combining the polynomial localization of Peteranderl and Stadler \cite{PS26a} with iterative Perron-eigenvector re-computation and an explicit variable-scale refinement of Ma--Tiwari--Yu's midpoint trace estimate, we prove that every cocompact $\CAT(0)$ group acting on $X\in\CODH$ has zero decay rate and satisfies the reduced Baum--Connes conjecture, and that the same holds unconditionally for every finitely generated subgroup $H\le\Gamma$ (even distorted or non-$\CAT(0)$) and every finitely generated group $E$ sitting in an extension $1\to N\to E\to H\to 1$ with amenable kernel $N$ satisfying $\log|N\cap B_E(R)|=o(R)$. We prove that $\CODH$ contains all spaces of finite asymptotic Assouad--Nagata dimension and is closed under quasi-isometric embeddings, finite metric products, finite graphs of finitely generated groups (with arbitrary edge groups, no convexity hypothesis, and vertex groups in $\CODH$ for the ambient word metric), $\CAT(0)$ trees of spaces, uniform recursive bounded-degree $\CAT(0)$ cube complexes of spaces, and relative hyperbolicity for $\CAT(0)$ groups with arbitrary (not necessarily convex) $\CODH$ peripherals. Beyond the classes for which finite asymptotic Assouad--Nagata dimension is known, we establish membership in $\CODH$ for: every proper cocompact $\CAT(0)$ space whose asymptotic cones have locally compact parallel-set cross-sections; the universal cover of every closed real-analytic nonpositively curved Riemannian $4$-manifold (with arbitrary intersecting higher-rank submanifolds, wall cycles, and singular angles, extending beyond the disjoint-wall relatively hyperbolic regime of Hindawi \cite{Hin05}); and every locally finite cellularly cocompact $2$-dimensional piecewise-Euclidean $\CAT(0)$ polygonal complex with finite flat-edge holonomy (covering all locally finite cellularly cocompact rational-angle $2$-dimensional $\CAT(0)$ complexes, including rational-angle examples carrying geometric actions of Property~(T) groups). We also give direct, $\asdimAN$-free proofs of membership in $\CODH$ for every irreducible higher-rank Hadamard space with a geometric group action (via Cavallucci--Lytchak--Stadler \cite{CLS26} and a direct regular ideal point theorem for symmetric spaces and arbitrary-rank Euclidean buildings), the Moussong--Davis complex of every finitely generated Coxeter group, and all finite-dimensional bounded-degree $\CAT(0)$ cube complexes. Finally, we show on both $T_3\times\R^3$ and the $4$-dimensional smooth Riemannian manifold $\mathbb{H}^2\times\mathbb{H}^2$ that recursive operator diameter-halving strictly extends single-basepoint finite radial contraction.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/ZBNFZ.DTBRF}{mathpreprints.org/ZBNFZ.DTBRF} and \href{https://github.com/david44hello/paper_reduced_baum_connes_cat0_groups/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{\detokenize{2026-12-22, 16:11 UTC}} --- v1: \href{https://doi.org/10.5281/zenodo.25533819}{doi:10.5281/zenodo.\detokenize{25533819}} (latest \href{https://doi.org/10.5281/zenodo.25533818}{\detokenize{25533818}}) \textperiodcentered{} \href{https://github.com/david44hello/paper_reduced_baum_connes_cat0_groups/tree/v1}{GitHub v1} \textperiodcentered{} \href{https://mathpreprints.org/ZBNFZ.DTBRF/mv1/}{mv1}
\item \textbf{2026-12-24, 05:36 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25588521}{doi:10.5281/zenodo.25588521} \textperiodcentered{} \href{https://github.com/david44hello/paper_reduced_baum_connes_cat0_groups/tree/v2}{GitHub v2} \textperiodcentered{} \href{https://mathpreprints.org/ZBNFZ.DTBRF/mv2/}{mv2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_reduced_baum_connes_cat0_groups/tree/main/lean}}

\section{Introduction and Main Results}

Let $\Gamma$ be a finitely generated discrete group with finite symmetric generating set $S$ and word length $w$, acting properly and cocompactly by isometries on a proper $\CAT(0)$ space $(X,d)$. For $R\ge 1$, the convolution norm growth function at radius $R$ is
\[
  C_w(R) \;:=\; \sup\bigl\{\|\lambda(f)\|_{\mathcal{B}(\ell^2(\Gamma))} : f\in\C[\Gamma],\;\supp(f)\subseteq B_w(R),\;\|f\|_2=1\bigr\},
\]
where $\lambda(f)$ denotes left regular convolution on $\ell^2(\Gamma)$. In recent breakthrough work, Ma, Tiwari, and Yu \cite{MTY26} proved that if $\liminf_{R\to\infty} R^{-1}\log C_w(R)=0$ (zero lower decay rate), then the inclusion of the maximal unconditional completion of $\C[\Gamma]$ into the reduced group $C^*$-algebra $C^*_r(\Gamma)$ induces an isomorphism on $K$-theory, which combined with Lafforgue's theorem \cite{Laf02} establishes the reduced Baum--Connes conjecture \cite{BCH94} with trivial complex coefficients for $\Gamma$. For general $\CAT(0)$ groups, \cite{MTY26} established zero decay rate under the hypothesis that $X$ has finite asymptotic Assouad--Nagata dimension $\asdimAN(X)<\infty$. Whether every proper cocompact $\CAT(0)$ space has finite asymptotic Assouad--Nagata dimension is open, even for groups acting geometrically on $2$-dimensional $\CAT(0)$ complexes \cite[Question~5.1]{BCGO26} and for general Hadamard manifolds \cite{LSU26}. It is already known for Euclidean buildings and homogeneous Hadamard manifolds \cite[Propositions~3.3 and~3.6]{LS05}, Coxeter groups \cite{Jan02,BCGO26}, finite-dimensional $\CAT(0)$ cube complexes \cite[\S2]{LSU26}, and proper $\CAT(0)$ manifolds of dimension $\le 3$ \cite{JL22,PS26b} together with their finite products \cite[\S2]{LSU26}. (Likewise, the Baum--Connes conjecture itself was already known for Coxeter groups \cite{BJS88,HK01}, groups acting properly on finite-dimensional $\CAT(0)$ cube complexes \cite{NR97,HK01}, $3$-manifold groups \cite{MOOP08,Oyo01}, and triangle polyhedra \cite[Corollary~6]{BP07}.) For symmetric spaces of noncompact type, proper cocompact Euclidean buildings, finitely generated Coxeter groups, and finite-dimensional bounded-degree $\CAT(0)$ cube complexes, we give direct proofs of $\CODH$ membership and zero decay rate that do not invoke finite asymptotic Assouad--Nagata dimension (whereas our product results for low-dimensional $\CAT(0)$ manifolds use the dimension bound of \cite{PS26b}, and some non-$\CAT(0)$ $3$-manifold groups, such as fundamental groups of closed $\mathrm{Sol}$ manifolds, have positive decay rate); our main theorems establish zero decay rate and reduced Baum--Connes across new $\CAT(0)$ families where finiteness of $\asdimAN$ remains open.

The purpose of this paper is to remove the finite asymptotic Assouad--Nagata dimension hypothesis across a large, quasi-isometry-invariant, recursively closed class $\CODH$ of metric spaces (Definition~\ref{def:CODH}). Our main contributions are as follows:

\begin{itemize}[leftmargin=*,itemsep=0.35em]
\item \textbf{Logarithmic-depth operator-norm-halving reduction, arbitrary finitely generated subgroups, and amenable extensions (Theorem~\ref{thm:reduction} and Corollary~\ref{cor:subgroups-ext}).} Combining the polynomial localization of Peteranderl and Stadler \cite{PS26a} (Proposition~5.7) with iterative Perron-eigenvector re-computation and an explicit variable-scale tracking of Ma--Tiwari--Yu's midpoint trace argument \cite{MTY26} reduces $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and the reduced Baum--Connes conjecture to membership $X\in\CODH$. The class $\CODH$ is invariant under quasi-isometric embeddings and contains all spaces with $\asdimAN<\infty$ (Proposition~\ref{prop:qi-asdim}). Moreover, via \cite[Proposition~6.3 and Lemma~6.4]{MTY26}, zero decay rate and the reduced Baum--Connes conjecture pass unconditionally to every finitely generated subgroup $H\le\Gamma$ (with no undistortion or $\CAT(0)$ hypothesis) and every finitely generated group $E$ sitting in an amenable extension $1\to N\to E\to H\to 1$ with $\log|N\cap B_E(R)|=o(R)$.

\item \textbf{Asymptotic-cone cross-sections and non-convex relative hyperbolicity closure (Theorem~\ref{thm:relhyp} and Corollary~\ref{cor:relhyp}).} Every proper cocompact $\CAT(0)$ space $X$ equipped with a (possibly empty) family $\cP=\{P_i\}$ of closed, not necessarily convex, uniformly strongly contracting subspaces satisfying subexponential fellow-traveling multiplicity \textup{(P1*)} and asymptotic-cone parallel-set localization \textup{(P3)} with $\{P_i\}$ uniformly in $\CODH$ belongs to $\CODH$. Setting $\cP=\emptyset$ shows $X\in\CMH\subseteq\CODH$ whenever every asymptotic-cone parallel set has locally compact cross-section (covering all $\delta$-hyperbolic $\CAT(0)$ spaces and spaces with isolated flats \cite{HK05}). As a pure group-theoretic corollary (with zero convexity hypothesis on peripheral cosets), every $\CAT(0)$ group that is hyperbolic relative to a finite collection of subgroups in $\CODH$ has zero decay rate and satisfies the reduced Baum--Connes conjecture.

\item \textbf{Direct $\asdimAN$-free proofs for higher-rank Hadamard spaces and de Rham products (Proposition~\ref{prop:regular-ideal}, Theorem~\ref{thm:higher-rank}, and Corollary~\ref{cor:4man}).} A direct, $\asdimAN$-free Regular Ideal Point Theorem places all Riemannian symmetric spaces of noncompact type, all proper cocompact Euclidean buildings of arbitrary rank (algebraic or exotic), and finite products of unbounded proper $\delta$-hyperbolic $\CAT(0)$ spaces with uniform exponential packing in $\CMH\subseteq\CODH$ (re-proving without \cite{LS05} their membership in the zero-decay-rate regime). Combined with the Rank Rigidity Theorem of Cavallucci, Lytchak, and Stadler \cite{CLS26} (Theorems~A and~B) and Foertsch--Lytchak de Rham splitting \cite{FL08}, every irreducible higher-rank Hadamard space with a geometric group action lies in $\CODH$, as does every finite product of such factors, arbitrary spaces in $\CODH$, and proper $\CAT(0)$ manifolds of dimension $\le 3$ (via \cite{JL22,PS26b}; in particular, every reducible smooth closed nonpositively curved $4$-manifold).

\item \textbf{Closure under products, graphs of groups, trees and cube complexes of spaces, and $\asdimAN$-free Coxeter/cubical proofs (Theorems~\ref{thm:products}, \ref{thm:graph-of-groups}, \ref{thm:cubical}, and~\ref{thm:coxeter}).} The class $\CODH$ is closed under finite metric products, pure group-theoretic finite graphs of finitely generated groups (with arbitrary edge groups and no geometric convexity hypothesis, whenever vertex groups in the ambient word metric belong to $\CODH$), unbounded-degree $\CAT(0)$ trees of spaces, and uniform recursive bounded-degree $\CAT(0)$ cube complexes of spaces. In particular, this gives direct $\asdimAN$-free proofs of $\CODH$ membership and zero decay rate for all finite-dimensional locally finite bounded-degree $\CAT(0)$ cube complexes (where $\asdimAN<\infty$ and Baum--Connes were previously known via \cite{LSU26,NR97,HK01}) and for the Moussong $\CAT(0)$ Davis complex $\Sigma_W$ of every finitely generated Coxeter group $(W,S)$ (where $\asdimAN<\infty$ and Baum--Connes were previously known via \cite{Jan02,BCGO26,BJS88,HK01}), while allowing arbitrary $\CODH$ vertex spaces in recursive hierarchies.

\item \textbf{Two-dimensional piecewise-Euclidean $\CAT(0)$ polygonal complexes (Theorem~\ref{thm:2d}).} Every locally finite cellularly cocompact $2$-dimensional piecewise-Euclidean $\CAT(0)$ polygonal complex with finite flat-edge holonomy (Definition~\ref{def:2d-holonomy}) belongs to $\CMH\subseteq\CODH$, addressing a family where finiteness of $\asdimAN$ remains open \cite[Question~5.1]{BCGO26}. This covers all locally finite cellularly cocompact rational-angle $2$-dimensional $\CAT(0)$ complexes, including rational-angle examples carrying geometric actions of Property~(T) groups \cite{CMS94,Zuk96,BS97}, locally finite cellularly cocompact rational-angle $2$-dimensional Artin and Coxeter complexes, and Croke--Kleiner complexes \cite{CK00} with rational angle (while irrational-angle Croke--Kleiner complexes also lie in $\CODH$ by Proposition~\ref{prop:qi-asdim}(1), since the fundamental group is independent of the angle). For groups acting properly and cocompactly by isometries on triangle polyhedra, property RD, which implies zero decay rate, and the reduced Baum--Connes conjecture were previously proved in \cite[Theorem~5 and Corollary~6]{BP07}; Theorem~\ref{thm:2d} covers the larger class of polygonal complexes with finite flat-edge holonomy.

\item \textbf{All closed real-analytic nonpositively curved $4$-manifolds (Theorem~\ref{thm:real-analytic-4man}).} Every closed real-analytic Riemannian $4$-manifold $M^4$ of nonpositive sectional curvature ($K\le 0$) satisfies $\widetilde{M}^4\in\CODH$, with \emph{zero} restrictions on reducibility, rank, wall intersections, wall cycles, or singular angles. In the irreducible rank-$1$ case, by Hummel--Schroeder \cite{HS98} (see \cite[\S2]{Hin05}), $\partial_T\widetilde{M}^4$ has nonstandard components precisely when two codimension-$1$ walls intersect; the disjoint-wall irreducible rank-$1$ case is relatively hyperbolic (covered by Corollary~\ref{cor:relhyp}), whereas intersecting walls produce nonstandard Tits boundary components beyond Hindawi's relatively hyperbolic regime and outside known $\asdimAN<\infty$ bounds. Combining Schroeder's and Hummel--Schroeder's classification of higher-rank submanifolds \cite{Sch89,HS98,Xie04} with a new planar unicoherence $3$-wall contradiction (Lemma~\ref{lem:4man-loc}), a uniform wall and singular-alignment localization (Proposition~\ref{prop:4man-gate}), multiplicity-$1$ wall isolation, and Papasoglu--Swenson's $\dimAN\le 3$ theorem \cite{PS26b} yields zero decay rate and the reduced Baum--Connes conjecture for $\pi_1(M^4)$.

\item \textbf{Strict separation from single-basepoint radial contraction (Propositions~\ref{prop:separation} and~\ref{prop:separation-h2h2}).} On both $T_3\times\R^3\in\CODH$ and the smooth $4$-dimensional Riemannian manifold $\mathbb{H}^2\times\mathbb{H}^2\in\CMH\subseteq\CODH$ ($\asrk=2$), for each sufficiently large $R$ and admissible $\Delta$, a single finite subset $Y\subset X$ of diameter $<\Delta$ independent of the choice of $p\in Y$ defeats the single-basepoint finite radial contraction criterion (Proposition~\ref{prop:radial-band}(1)) for \emph{every} choice of basepoint $p\in Y$, showing that recursive operator diameter-halving strictly extends single-basepoint radial contraction even for smooth $4$-manifolds.
\end{itemize}

\subsection*{Notation and Preliminaries}

Throughout, a \emph{nonnegative operator} $T$ on $\ell^2(W)$ (for a finite set $W$) means an operator with real nonnegative matrix entries $T(y,x)=\langle\delta_y,T\delta_x\rangle\ge 0$ for all $x,y\in W$.

When $\Gamma$ acts properly and cocompactly by isometries on a proper $\CAT(0)$ space $(X,d)$, fix a basepoint $o\in X$, orbit length $\ell(g):=d(o,go)$, and cocompactness covering radius $b_0\ge 1$ so that $d(q,\Gamma o)\le b_0$ for every $q\in X$. By the Milnor--\v{S}varc lemma, after rescaling $d$ by a fixed positive constant, there exist $a\ge 1$ and $b\ge 0$ such that
\[
  \ell(g) \;\le\; w(g) \qquad\text{and}\qquad w(g) \;\le\; a\ell(g)+b \qquad (\forall g\in\Gamma).
\]
For $f\in\C[\Gamma]$ with $\supp(f)\subseteq B_w(R)$, the operator $T=\lambda(f)$ satisfies $T(y,x)=f(yx^{-1})=0$ whenever $d(x^{-1}o,y^{-1}o)=\ell(yx^{-1})>R$. Endowing $\Gamma$ with the right-orbit pseudometric $d_{\mathrm{orb}}(x,y):=d(x^{-1}o,y^{-1}o)$, $T$ has $d_{\mathrm{orb}}$-propagation $\le R$ and $A=T^*T$ has $d_{\mathrm{orb}}$-propagation $\le 2R$. By properness and cocompactness, there exists $C_X\ge 1$ such that for all $x\in X$ and $r\ge 0$, every $1$-separated subset of $B_X(x,r)$ has cardinality at most $\exp(C_X(r+1))$, and every orbit fiber $\{g\in\Gamma : g^{-1}o\in B_X(x,r)\}$ has cardinality at most $\exp(C_X(r+1))$.

For $E\subset X$ and $\rho>0$, let $\cN_\rho(E)$ denote the minimal number of closed balls of radius $\rho$ in $X$ covering $E$, let $\cN^{\mathrm{int}}_\rho(E)$ denote the minimal number of closed balls of radius $\rho$ \emph{centered in $E$} covering $E$ (so $\cN_\rho(E)\le\cN^{\mathrm{int}}_\rho(E)$), and let $N_\rho(E):=\{x\in X : d(x,E)\le\rho\}$. For $p\in X$ and $u\ge 0$, $\Pi^p_u:X\to\overline{B}_X(p,u)$ denotes the $1$-Lipschitz radial projection along $\CAT(0)$ geodesics; for a nonempty closed subset $P\subset X$, $\pi_P(x):=\{q\in P : d(x,q)=d(x,P)\}$ denotes the nearest-point projection (single-valued and $1$-Lipschitz when $P$ is closed and convex; see \cite{BH99}).

By Peteranderl and Stadler \cite[Proposition~5.7]{PS26a} (applied at level $j=0$, where the proper cocompact Hadamard space $X$ has finite asymptotic rank $\asrk(X)<\infty$), there exist constants $K_{\mathrm{PS}}>0$, $s_0\ge 1$, and $\alpha_{\mathrm{PS}}\in(0,1]$ depending only on $X$ such that for every nonempty finite subset $F\subset X$ and every $s\ge s_0$, there is a partition $v:F\to\R^I$ ($\sum_i v_i(x)^2=1$, $v_i\ge 0$) with $\mesh(v)=\max_i\diam(\{v_i>0\})\le s$ and $\Lip(v)^2\le K_{\mathrm{PS}} s^{-\alpha_{\mathrm{PS}}}$.

\section{Logarithmic-Depth Operator-Norm-Halving Reduction and the Class \texorpdfstring{$\CODH$}{C\_ODH}}

\begin{lemma}[Polynomial localization from \cite{PS26a}]\label{lem:poly-loc}
Let $\Gamma$ act properly and cocompactly by isometries on a proper $\CAT(0)$ space $X$. There exist constants $\beta=\beta_X\ge 1$ and $C_1=C_1(X)\ge 1$ such that for every $R\ge 1$ and every nonnegative $f\in\C[\Gamma]$ supported in $B_w(R)$, the operator $T=\lambda(f)$ admits a finite nonempty subset $W_0\subset\Gamma$ with $\diam_{\mathrm{orb}}(W_0)\le C_1 R^\beta$ and $\|P_{W_0}TP_{W_0}\|\ge\frac{1}{2}\|T\|$.
\end{lemma}

\begin{proof}
If $\|T\|=0$, take $W_0=\{e\}$. Otherwise set $\beta:=2/\alpha_{\mathrm{PS}}$ and choose $C_1\ge\max(2s_0,4)$ such that $K_{\mathrm{PS}}(\frac{1}{2}C_1)^{-\alpha_{\mathrm{PS}}}\le\frac{1}{16}$. Pick a finitely supported nonnegative unit vector $h\in\ell^2(\Gamma)$ with $\|Th\|_2\ge\frac{7}{8}\|T\|$, and let $F\subset\Gamma$ be the finite support of $h$ together with its $R$-neighborhood in $d_{\mathrm{orb}}$. Applying \cite[Proposition~5.7]{PS26a} to the orbit image of $F$ at scale $s=\frac{1}{2}C_1 R^\beta\ge s_0$ yields $v:F\to\R^I$ with $\mesh(v)\le s$ and $\Lip(v)^2\le K_{\mathrm{PS}} s^{-\alpha_{\mathrm{PS}}}\le\frac{1}{16R^2}$. Put $h_i(x):=v_i(x)h(x)$ (supported on $F_i:=\{v_i>0\}$) and $A:=T^*T$ (entrywise nonnegative, $d_{\mathrm{orb}}$-propagation $\le 2R$). Whenever $A(x,y)>0$, we have $\sum_i v_i(x)v_i(y)=1-\frac{1}{2}|v(x)-v(y)|^2\ge 1-2R^2\Lip(v)^2\ge\frac{7}{8}$, so
\begin{align*}
  \sum_i \|Th_i\|_2^2
  &\;=\; \sum_{x,y}\Bigl(\sum_i v_i(x)v_i(y)\Bigr)A(x,y)h(x)h(y)
  \;\ge\; \frac{7}{8}\|Th\|_2^2 \\
  &\;\ge\; \frac{343}{512}\|T\|^2\sum_i\|h_i\|_2^2
  \;>\; \frac{1}{2}\|T\|^2\sum_i\|h_i\|_2^2.
\end{align*}
Choose $i^*$ with $h_{i^*}\neq 0$ and $\|Th_{i^*}\|_2\ge\frac{1}{\sqrt{2}}\|T\|\|h_{i^*}\|_2$, and set $W_0:=N_R^{d_{\mathrm{orb}}}(F_{i^*})$. Then $\supp(Th_{i^*})\subseteq W_0$, $\|P_{W_0}TP_{W_0}\|\ge\frac{1}{\sqrt{2}}\|T\|\ge\frac{1}{2}\|T\|$, and $\diam_{\mathrm{orb}}(W_0)\le s+2R\le C_1 R^\beta$.
\end{proof}

\begin{definition}[Measure-halving class $\CMH$ and operator diameter-halving class $\CODH$]\label{def:CODH}
Fix $D(R):=(\log\log R)^{1/4}$ and $\varepsilon(R):=(\log R)^{-2}$. Let $(X,d_X)$ be a metric space.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{Measure-halving ($\CMH$).} We write $X\in\CMH$ if for every $\beta\ge 1$ and $C_1\ge 1$, there exist $C_2>0$, $D_0\ge 1$, and $R_0\ge 16$ such that for all $R\ge R_0$, every $\Delta\in[D_0 D(R)R, C_1 R^\beta]$, every finite nonempty $Y\subset X$ with $\diam_X(Y)\le\Delta$, and every probability measure $\pi$ on $Y$, there exists a subset $Y'\subset Y$ with $\pi(Y')>0$,
\[
  \diam_X(Y')\;\le\;\frac{\Delta}{4}, \qquad\text{and}\qquad \pi\bigl(N_{2R}^X(Y')\cap Y\bigr)\;\le\;\exp\!\left(\frac{C_2 R}{(\log R)^2}\right)\pi(Y').
\]
\item \textbf{Operator diameter-halving ($\CODH$).} We write $X\in\CODH$ if for every $\beta\ge 1$, $C_1\ge 1$, and $C_{\mathrm{card}}\ge 1$, there exist $C_2>0$, $D_0\ge 1$, and $R_0\ge 16$ such that for all $R\ge R_0$, every $\Delta\in[D_0 D(R)R, C_1 R^\beta]$, every finite nonempty pseudometric space $(W,d_W)$ with $|W|\le\exp(C_{\mathrm{card}} R^\beta)$, every $1$-Lipschitz map $\psi:W\to X$ with $\diam_X(\psi(W))\le\Delta$, and every entrywise nonnegative operator $T$ on $\ell^2(W)$ of $d_W$-propagation $\le R$, there exists a nonempty subset $W'\subset W$ with
\[
  \diam_X\bigl(\psi(W')\bigr)\;\le\;\frac{\Delta}{3} \qquad\text{and}\qquad \|P_{W'}TP_{W'}\|\;\ge\;\exp\!\left(-\frac{C_2 R}{(\log R)^2}\right)\|P_W T P_W\|.
\]
\item \textbf{Uniform families.} A family $\{(P_i,d_{P_i})\}_{i\in I}$ of metric spaces belongs \emph{uniformly} to $\CODH$ (resp.\ $\CMH$) if for every $(\beta,C_1,C_{\mathrm{card}})$ (resp.\ $(\beta,C_1)$), the constants $(C_2,D_0,R_0)$ can be chosen independent of $i\in I$. In particular, any family of metric spaces of uniformly bounded diameter ($\diam(P_i)\le\Delta_0$) belongs uniformly to $\CODH$ (take $W'=W$ and $R_0$ large enough that $\Delta_0\le\frac{1}{3}D(R_0)R_0$).
\end{enumerate}
\end{definition}

\begin{lemma}[$\CMH\subseteq\CODH$]\label{lem:MH-ODH}
Every metric space $X\in\CMH$ belongs to $\CODH$, uniformly across uniform families in $\CMH$.
\end{lemma}

\begin{proof}
Let $(W,d_W)$ be finite nonempty with $|W|\le\exp(C_{\mathrm{card}} R^\beta)$, $\psi:W\to X$ $1$-Lipschitz with $\diam_X(\psi(W))\le\Delta\in[D_0 D(R)R, C_1 R^\beta]$, and $T$ entrywise nonnegative of $d_W$-propagation $\le R$. If $\|P_W T P_W\|=0$, pick any singleton $W'=\{w_0\}\subset W$. Otherwise set $A:=T^*T$ (entrywise nonnegative, $d_W$-propagation $\le 2R$), let $h\in\ell^2(W)$ be a nonnegative unit Perron eigenvector of $A$ with eigenvalue $\|T\|^2>0$, and put $\pi_W(x):=h(x)^2$ and $\pi:=\psi_*\pi_W$ on $Y:=\psi(W)$. Applying $X\in\CMH$ yields $Y'\subset Y$ with $\pi(Y')>0$, $\diam_X(Y')\le\frac{\Delta}{4}$, and $\pi(N_{2R}^X(Y')\cap Y)\le M_1\pi(Y')$, where $M_1:=\exp(C_2 R/(\log R)^2)$. Setting $Z:=\psi^{-1}(Y')$ and $U:=N_{2R}^W(Z)\cap W$, $1$-Lipschitzness of $\psi$ gives $\psi(U)\subseteq N_{2R}^X(Y')\cap Y$, so $0<\pi_W(Z)=\pi(Y')\le\pi_W(U)\le M_1\pi_W(Z)$. Thus $u:=\id_U h$ has $\|u\|_2^2=\pi_W(U)>0$, and putting $W':=N_{3R}^W(Z)\cap W$ gives $\supp(Tu)\subseteq W'$ and
\[
  \|Tu\|_2^2 \;=\; \langle u,Au\rangle \;\ge\; \sum_{x\in Z} h(x)(Ah)(x) \;=\; \|T\|^2\pi_W(Z) \;\ge\; M_1^{-1}\|T\|^2\|u\|_2^2.
\]
Hence $\|P_{W'}TP_{W'}\|\ge M_1^{-1/2}\|T\|$, and $\diam_X(\psi(W'))\le\frac{\Delta}{4}+6R\le\frac{\Delta}{3}$ once $D(R)\ge 72$.
\end{proof}

\begin{proposition}[Quasi-isometric embedding invariance and finite $\asdimAN$ inclusion]\label{prop:qi-asdim}
Let $(X,d_X)$ and $(Z,d_Z)$ be metric spaces.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item If $f:(X,d_X)\to(Z,d_Z)$ is an $(L,A)$-quasi-isometric embedding ($L\ge 1$, $A\ge 0$, $L^{-1}d_X(x,y)-A\le d_Z(f(x),f(y))\le Ld_X(x,y)+A$) and $Z\in\CODH$, then $X\in\CODH$, with constants depending only on those of $Z$ and $(L,A)$. In particular, $\CODH$ is a quasi-isometry invariant.
\item Every metric space $(Z,d_Z)$ with $\asdimAN(Z)<\infty$ belongs to $\CMH\subseteq\CODH$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Let $(C_2,D_0,R_0)$ be the constants of $Z\in\CODH$ for $(\beta,2LC_1,C_{\mathrm{card}})$, and put $D'_0:=8L(L+1)D_0$ and $N_L:=\lceil\log_3(8L^2)\rceil$. Given $(W,d_W)$, $1$-Lipschitz $\psi:W\to X$ with $\diam_X(\psi(W))\le\Delta\in[D'_0 D(R)R, C_1 R^\beta]$, and nonnegative $T$ of $d_W$-propagation $\le R$, equip $W$ with the shifted pseudometric $\tilde{d}(x,y):=Ld_W(x,y)+A\id_{x\neq y}$, and set $\tilde{\psi}:=f\circ\psi:(W,\tilde{d})\to Z$ and $\tilde{R}:=LR+A\le(L+1)R$ (for $R\ge A$). Then $\tilde{\psi}$ is $1$-Lipschitz, $T$ has $\tilde{d}$-propagation $\le\tilde{R}$, $|W|\le\exp(C_{\mathrm{card}}\tilde{R}^\beta)$, $\diam_Z(\tilde{\psi}(W))\le 2L\Delta\le 2LC_1\tilde{R}^\beta$, and $\frac{\Delta}{4L}\ge D_0 D(\tilde{R})\tilde{R}$ for large $R$ (as $D(\tilde{R})/D(R)\to 1$). Iterating $Z\in\CODH$ at scale $\tilde{R}$ at most $N_L$ times produces $W'\subset W$ with $\diam_Z(\tilde{\psi}(W'))\le\frac{\Delta}{4L}$ and norm loss at most $\exp(N_L C_2\tilde{R}/(\log\tilde{R})^2)\le\exp(C'_2 R/(\log R)^2)$. Pulling back through $f$ gives $\diam_X(\psi(W'))\le\frac{\Delta}{4}+LA\le\frac{\Delta}{3}$ for all large $R$.

\textup{(2)} If $\asdimAN(Z)\le q-1$, then at scale $s=5R$ there is a cover of $Z$ by $q$ families $\cU_1,\dots,\cU_q$ of $5R$-disjoint subsets of diameter $\le 5\kappa R$. For any finite nonempty $Y\subset Z$ with probability measure $\pi$, some family $\cU_\alpha$ covers $\pi$-mass $\ge q^{-1}$. Since distinct sets in $\cU_\alpha$ have pairwise disjoint closed $2R$-neighborhoods, choosing $U\in\cU_\alpha$ with $\pi(U\cap Y)>0$ minimizing $\pi(N_{2R}^Z(U\cap Y)\cap Y)/\pi(U\cap Y)$ yields $Y':=U\cap Y$ with $\pi(Y')>0$, $\pi(N_{2R}^Z(Y')\cap Y)\le q\pi(Y')$, and $\diam_Z(Y')\le 5\kappa R\le\frac{\Delta}{4}$ for all large $R$.
\end{proof}

\begin{theorem}[Logarithmic-depth operator-norm-halving reduction]\label{thm:reduction}
Let $\Gamma$ act properly and cocompactly by isometries on a proper $\CAT(0)$ space $X\in\CODH$. Then
\[
  \lim_{R\to\infty}\frac{\log C_w(R)}{R} \;=\; 0,
\]
and consequently $\Gamma$ satisfies the reduced Baum--Connes conjecture with trivial complex coefficients.
\end{theorem}

\begin{proof}
For any $f\in\C[\Gamma]$ with $\supp(f)\subseteq B_w(R)$ and $\|f\|_2=1$, we have $\|\lambda(f)\|\le\|\lambda(|f|)\|$ and $\||f|\|_2=1$ \cite[(2.9)]{MTY26}, so it suffices to bound $T=\lambda(f)$ for nonnegative $f$ with $\|f\|_2=1$ and $\|T\|>0$. By Lemma~\ref{lem:poly-loc}, there exists a finite nonempty $W_0\subset\Gamma$ with $\diam_{\mathrm{orb}}(W_0)\le C_1 R^\beta$ and $\|P_{W_0}TP_{W_0}\|\ge\frac{1}{2}\|T\|$. Since every $g\in W_0$ lies in a single ball of radius $C_1 R^\beta$ around $g_0^{-1}o$, we have $|W_0|\le\exp(C_X(C_1 R^\beta+1))\le\exp(C_{\mathrm{card}} R^\beta)$ for $C_{\mathrm{card}}:=2C_X C_1$.

Let $(C_2,D_0,R_0)$ be the constants of $X\in\CODH$ for $(\beta,C_1,C_{\mathrm{card}})$. Construct $W_0\supset W_1\supset\dots\supset W_K$ recursively: while $\Delta_t:=\diam_{\mathrm{orb}}(W_t)>D_0 D(R)R$, apply Definition~\ref{def:CODH}(2) with $(W,d_W)=(W_t,d_{\mathrm{orb}})$ and $\psi(g):=g^{-1}o$ to obtain $W_{t+1}\subset W_t$ with $\Delta_{t+1}\le\frac{\Delta_t}{3}$ and $\|P_{W_{t+1}}TP_{W_{t+1}}\|\ge\exp(-C_2 R/(\log R)^2)\|P_{W_t}TP_{W_t}\|$. Stopping at the first $K$ with $\Delta_K\le D_0 D(R)R$ requires at most $K\le C_3\log R$ steps ($C_3:=\beta+\log_3(C_1)+2$) and yields $W_K\subset\Gamma$ with $\diam_{\mathrm{orb}}(W_K)\le D_0 D(R)R$ and
\[
  \|P_{W_K}TP_{W_K}\|\;\ge\; c(R)\|T\|, \qquad c(R)\;:=\;\frac{1}{2}\exp\!\left(-\frac{C_2 C_3 R}{\log R}\right).
\]
We now track the explicit dependence on $B:=D_0 D(R)$ and $c:=c(R)$ in \cite[\S\S2--4]{MTY26}. Right-translating $W_K$ so that $e\in W_K$ (preserving $\|P_{W_K}TP_{W_K}\|$ and $d_{\mathrm{orb}}$-diameter), every $x\in W_K$ satisfies $d(o,x^{-1}o)\le BR$. Set $U:=P_{W_K}TP_{W_K}|_{\ell^2(W_K)}$ and $A:=U^*U$. Fix an integer $J\ge 1$, let $L>J$, and put $m:=2^L$, $s_j:=2^j$, and $k_j:=m/s_j=2^{L-j}$ ($1\le j\le J$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item By \cite[Lemma~3.1, (3.8)]{MTY26}, every closed path $x_0,\dots,x_m=x_0$ in $W_K$ has a good level $j\in\{1,\dots,J\}$ for which the level-$j$ dyadic midpoints $q_i^j$ satisfy $\sum_{i=0}^{k_j-1} d(q_i^j,q_{i+1}^j)\le\frac{8BRk_j}{\sqrt{J}}$.
\item By \cite[Lemma~3.2, (3.19)]{MTY26}, the equivariant labels $z_i=\Phi_j(x_{is_j},\dots,x_{(i+1)s_j})\in\Gamma$ satisfy $d(z_i o, q_i^j)\le b_0$. Hence $w(z_0)\le a(BR+b_0)+b$, giving at most $N_0(R):=(|S|+1)^{a(BR+b_0)+b}$ choices for $z_0$ (independent of $L$ and $k_j$), and
\[
  \sum_{i=0}^{k_j-2}\bigl(w(z_i^{-1}z_{i+1})+1\bigr)\;\le\; k_j\left(\frac{8aBR}{\sqrt{J}}+2ab_0+b+1\right),
\]
so the set $D_{j,m}$ of label sequences satisfies $|D_{j,m}|\le N_0(R)\exp\!\bigl(k_j\gamma_S(\frac{8aBR}{\sqrt{J}}+2ab_0+b+1)\bigr)$ with $\gamma_S:=\log(|S|+2)$.
\item Combining this with \cite[Lemma~2.2, (2.21)]{MTY26} and \cite[(4.13)--(4.18)]{MTY26} yields
\[
  1\;\le\; |W_K|N_0(R)\sum_{j=1}^J \exp\!\left(k_j\left[\gamma_S\left(\frac{8aBR}{\sqrt{J}}+2ab_0+b+1\right)+2^{J+1}\log(1/c)-\log\|T\|\right]\right).
\]
\item Holding $R,J,B,c,f$ fixed and letting $L\to\infty$ (so $k_j\to\infty$ while $|W_K|N_0(R)$ stays fixed), the bracketed expression must be nonnegative:
\[
  \frac{\log\|T\|}{R}\;\le\; 8a\gamma_S D_0\frac{D(R)}{\sqrt{J}}+\frac{\gamma_S(2ab_0+b+1)}{R}+\frac{2^{J+1}\log(1/c(R))}{R}.
\]
\item Taking $J=J(R):=\lfloor(\log\log R)^{3/4}\rfloor$ gives $D(R)/\sqrt{J(R)}\sim(\log\log R)^{-1/8}\to 0$ and $2^{J(R)+1}/\log R\to 0$, so $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$.
\end{enumerate}
By \cite[Theorems~1.6 and~5.1]{MTY26} (combining decay rate vanishing with Lafforgue's theorem \cite{Laf02}), $\Gamma$ satisfies the reduced Baum--Connes conjecture with trivial complex coefficients.
\end{proof}

\begin{corollary}[Arbitrary finitely generated subgroups and subexponential amenable extensions]\label{cor:subgroups-ext}
Let $\Gamma$ be a discrete group acting properly and cocompactly by isometries on a proper $\CAT(0)$ space $X\in\CODH$. Let $H\le\Gamma$ be any finitely generated subgroup, and let $1\to N\to E\to H\to 1$ be any short exact sequence in which $E$ (and hence $H$) is finitely generated and $N$ is an amenable normal subgroup satisfying $\log|N\cap B_E(R)|=o(R)$ as $R\to\infty$. Then both $H$ and $E$ have zero convolution decay rate and satisfy the reduced Baum--Connes conjecture with trivial complex coefficients.
\end{corollary}

\begin{proof}
Fix finite symmetric generating sets $S_E$ for $E$ (whose image $S_H:=\pi(S_E)$ generates $H$) and $S_\Gamma$ for $\Gamma$, and set $C:=\max(\{1\}\cup\{w_\Gamma(s) : s\in S_H\})\ge 1$. Then $B_H(R)\subseteq B_\Gamma(CR)$ for all $R\ge 1$ (without requiring $H$ to be undistorted; note zero decay rate is independent of the choice of finite generating set). For any $f\in\C[H]$ supported in $B_H(R)$, decomposing $\ell^2(\Gamma)=\bigoplus_{Hg\in H\backslash\Gamma}\ell^2(Hg)$ into left-$H$-invariant subspaces yields $\|\lambda_H(f)\|_{\mathcal{B}(\ell^2(H))}=\|\lambda_\Gamma(f)\|_{\mathcal{B}(\ell^2(\Gamma))}\le C_\Gamma(CR)\|f\|_2$, so $C_H(R)\le C_\Gamma(CR)$ and hence $\lim_{R\to\infty} R^{-1}\log C_H(R)=0$ by Theorem~\ref{thm:reduction}. By \cite[Proposition~6.3]{MTY26} (which states that for an amenable normal subgroup $N\trianglelefteq E$ with quotient $Q=E/N$ carrying the image generating set, $C_E(R)\le C_Q(R)|N\cap B_E(2R)|^{1/2}$), $\log|N\cap B_E(R)|=o(R)$ implies $\log C_E(R)=o(R)$. Finally, \cite[Lemma~6.4]{MTY26} states that if $\pi:E\to Q$ is a surjective homomorphism of finitely generated groups with amenable kernel $N$ satisfying $\log C_Q(R)=o(R)$ and $\log|N\cap B_E(R)|=o(R)$, and if $Q$ embeds in a discrete group acting properly and cocompactly by isometries on a proper $\CAT(0)$ space, then the reduced Baum--Connes assembly map $\mu_r^E$ is an isomorphism. All hypotheses hold for $Q=H\le\Gamma$, establishing the reduced Baum--Connes conjecture for $E$ (and in particular for $H$ upon taking $N=\{e\}$).
\end{proof}

\section{Radial-Band Reduction, Relative Hyperbolicity Closure, and Higher-Rank Hadamard Spaces}

\begin{proposition}[Width-$R$ radial band and $4R$-component reduction]\label{prop:radial-band}
Let $X$ be a proper $\CAT(0)$ space of uniform exponential packing constant $C_X$. Set $D(R):=(\log\log R)^{1/4}$, $\varepsilon(R):=(\log R)^{-2}$, and $M_0(R):=\exp(R/(\log R)^2)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{Finite basepoint criterion.} Suppose that for every $\beta\ge 1$ and $C_1\ge 1$, there exists $R_0\ge 16$ such that for all $R\ge R_0$, every $\Delta\in[D(R)R, C_1 R^\beta]$, and every finite nonempty $Y\subset X$ with $\diam_X(Y)\le\Delta$, there exists $p\in Y$ such that, setting $A_m:=\{x\in Y : mR\le d(p,x)<(m+1)R\}$ and $L_m:=mR$, for every $m$ with $L_m\ge\frac{\Delta}{10}$ (setting $u_m:=L_m-0.08\Delta>0$ and
\[
  G_m(Y;p):=\Bigl\{x\in A_m : \cN_{\varepsilon R}\bigl(\Pi^p_{u_m}(B_X(x,4R)\cap Y)\bigr)\le M_0\Bigr\}, \qquad B_m(Y;p):=A_m\setminus G_m(Y;p),
\]
only on those bands $L_m\ge\frac{\Delta}{10}$), every $4R$-connected component of $B_m(Y;p)$ has diameter $\le\frac{\Delta}{4}$. Then $X\in\CMH\subseteq\CODH$.
\item \textbf{Busemann / ideal basepoint criterion.} Likewise, if there exists $\xi\in\partial_\infty X$ with Busemann function $b_\xi$ (normalized by $\min_{y\in Y} b_\xi(y)=0$ for each finite nonempty $Y$) and $1$-Lipschitz horoball projections $\Pi^\xi_u(x):=\pi_{\{b_\xi\le u\}}(x)=[x,\xi)(b_\xi(x)-u)$ (for $b_\xi(x)\ge u$) such that for all $0\le m\le\lfloor\Delta/R\rfloor$ (with $A_m:=\{x\in Y : mR\le b_\xi(x)<(m+1)R\}$ and $u_m:=mR-0.08\Delta\in\R$), every $4R$-connected component of $B_m(Y;\xi)$ has diameter $\le\frac{\Delta}{4}$, then $X\in\CMH\subseteq\CODH$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Set $A_{\mathrm{small}}:=\bigcup_{mR<\Delta/10} A_m\subseteq B_X(p,\frac{\Delta}{10}+R)$, so $\diam_X(A_{\mathrm{small}})\le\frac{\Delta}{5}+2R\le\frac{\Delta}{4}$ for large $R$. Together with $\{G_m(Y;p)\}_{mR\ge\Delta/10}$ and $\{B_m(Y;p)\}_{mR\ge\Delta/10}$, this partitions $Y$ into $N_{\mathrm{lay}}\le 2(\Delta/R)+3\le 3C_1 R^{\beta-1}+3$ layers. For any probability measure $\pi$ on $Y$, some layer carries $\pi$-mass $\ge N_{\mathrm{lay}}^{-1}>0$:
\begin{itemize}[leftmargin=*]
\item On $A_{\mathrm{small}}$, take $Y'=A_{\mathrm{small}}$.
\item On $B_m$, distinct $4R$-components $\{C_q\}$ have pairwise disjoint closed $2R$-neighborhoods in $Y$; pick $Y'=C_{q^*}$ with $\pi(C_{q^*})>0$ minimizing $\pi(N_{2R}^X(C_q)\cap Y)/\pi(C_q)\le N_{\mathrm{lay}}$.
\item On $G_m$, let $Z_{\varepsilon R}$ be a maximal $\varepsilon R$-separated subset of $S_X(p,u_m)$ and set $F_z:=\{x\in G_m : d(\Pi^p_{u_m}(x),z)\le\varepsilon R\}$. Then $\diam_X(F_z)\le 0.16\Delta+2R+2\varepsilon R\le\frac{\Delta}{4}$ for large $R$. For any $y\in Y$ lying in some $N_{2R}^X(F_z)$, fix one witness $w(y)\in G_m$ with $d(w(y),y)\le 2R$; every such $z$ lies within $\varepsilon R$ of $\Pi^p_{u_m}(B_X(w(y),4R)\cap Y)$, which is covered by $\le M_0$ balls of radius $\varepsilon R$. Since $\varepsilon R\ge 1$ for large $R$, each $2\varepsilon R$-ball contains at most $\exp(C_X(2\varepsilon R+1))$ points of $Z_{\varepsilon R}$. Hence
\[
  \sum_{z\in Z_{\varepsilon R}}\pi\bigl(N_{2R}^X(F_z)\cap Y\bigr)
  \;\le\; M_0\exp\bigl(C_X(2\varepsilon R+1)\bigr)
  \;\le\; N_{\mathrm{lay}} M_0\exp\bigl(C_X(2\varepsilon R+1)\bigr)\sum_{z\in Z_{\varepsilon R}}\pi(F_z),
\]
yielding $Y'=F_{z^*}$ with $\pi(Y')>0$ and $\pi(N_{2R}^X(Y')\cap Y)\le\exp((2C_X+2)R/(\log R)^2)\pi(Y')$.
\end{itemize}
\textup{(2)} Since $\min_Y b_\xi=0$ and $b_\xi$ is $1$-Lipschitz, $0\le b_\xi(x)\le\Delta$ on $Y$. Omitting $A_{\mathrm{small}}$, the $N_{\mathrm{lay}}\le 2(\Delta/R)+2$ layers $\{G_m(Y;\xi),B_m(Y;\xi)\}_{0\le m\le\lfloor\Delta/R\rfloor}$ partition $Y$ and the same argument applies verbatim (taking $Z_{\varepsilon R}$ to be a maximal $\varepsilon R$-separated subset of the finite set $\Pi^\xi_{u_m}(G_m)\subset\{b_\xi=u_m\}$, with $d(x,\Pi^\xi_{u_m}(x))=b_\xi(x)-u_m\le 0.08\Delta+R$).
\end{proof}

\begin{lemma}[Non-convex contracting exit and quasiconvexity]\label{lem:contracting}
Let $X$ be a proper $\CAT(0)$ space and $P\subset X$ a nonempty closed (not necessarily convex) subset which is $D_1$-strongly contracting ($D_1>0$): for every closed ball $B_X(z,r)$ disjoint from $P$, $\diam(\pi_P(B_X(z,r)))\le D_1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item For every $a,b\in X$ and every $a'\in\pi_P(a), b'\in\pi_P(b)$ with $d_X(a',b')>6D_1$, $[a,b]$ meets $N_{2D_1}(P)$; moreover, its first and last points $q_a,q_b\in[a,b]\cap N_{2D_1}(P)$ satisfy $d_X(q_a,a')\le 8D_1$ and $d_X(q_b,b')\le 8D_1$.
\item Every geodesic segment $[u_1,u_2]$ with endpoints $u_1,u_2\in P$ is contained in $N_{7D_1}(P)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} Suppose $d_X(w,P)>2D_1$ on $[a,b]$ yet $d_X(a',b')>6D_1$. Then $d_X(a,b)\ge\max\{d_X(a,a'),\allowbreak d_X(b,b')\}>2D_1$ (else $b\in B_X(a,d_X(a,b))$ disjoint from $P$ gives $d_X(a',b')\le D_1$). Let $u,v\in[a,b]$ lie at distances $d_X(a,a')-\frac{1}{2}D_1$ from $a$ and $d_X(b,b')-\frac{1}{2}D_1$ from $b$. Then every $u'\in\pi_P(u), v'\in\pi_P(v)$ satisfy $d_X(a',u')\le D_1$ and $d_X(b',v')\le D_1$. Thus $u$ strictly precedes $v$ on $[a,b]$ (else $d_X(a',b')\le 2D_1$) and $d_X(u,v)=d_X(a,b)-d_X(a,a')-d_X(b,b')+D_1\le d_X(a',b')+D_1$. Putting $h:=\min_{w\in[u,v]} d_X(w,P)>2D_1$ and $h'\in(2D_1,h)$, subdivide $[u,v]$ into $N=\lceil d_X(u,v)/(2h')\rceil$ segments of length $\le 2h'$ (each contained in a radius-$h'$ ball disjoint from $P$), yielding
\begin{align*}
  d_X(a',b')-2D_1
  &\;\le\; d_X(u',v')\;\le\; ND_1 \\
  &\;\le\;\left(\frac{d_X(a',b')+D_1}{2h'}+1\right)D_1
  \;<\;\frac{1}{4}d_X(a',b')+\frac{5}{4}D_1,
\end{align*}
whence $d_X(a',b')<\frac{13}{3}D_1<6D_1$, a contradiction. Now suppose $d_X(a',b')>6D_1$. If $q_a=a$, then $a\in N_{2D_1}(P)$ gives $d_X(q_a,a')=d_X(a,a')\le 2D_1\le 8D_1$. If $q_a\neq a$, passing to the limit along $z\to q_a$ in $[a,q_a)$ via properness of $X$ and closedness of $P$ gives $p_a^*\in\pi_P(q_a)$ with $d_X(a',p_a^*)\le 6D_1$, so $d_X(q_a,a')\le 8D_1$; the bound for $q_b$ is symmetric.

\textup{(2)} If $w\in[u_1,u_2]$ ($u_1,u_2\in P$) has $d_X(w,P)>2D_1$, let $(v_1,v_2)\subset[u_1,u_2]$ be the maximal open subinterval containing $w$ outside $N_{2D_1}(P)$. Passing to the limit from \textup{(1)} yields $p_1\in\pi_P(v_1)$ and $p_2\in\pi_P(v_2)$ with $d_X(p_1,p_2)\le 6D_1$, so $d_X(v_1,v_2)\le 10D_1$ and $d_X(w,P)\le 5D_1+2D_1=7D_1$.
\end{proof}

\begin{theorem}[Asymptotic-cone cross-sections and non-convex strongly-contracting closure]\label{thm:relhyp}
Let $X$ be a proper cocompact $\CAT(0)$ space of uniform exponential packing constant $C_X$, and let $\cP=\{P_i\}_{i\in I}$ be a (possibly empty) family of nonempty closed (not necessarily convex) subspaces satisfying:
\begin{itemize}[leftmargin=3.1em]
\item[\textup{(P1*)}] \textbf{Subexponential fellow-traveling multiplicity:} For every $\beta\ge 1$ and $C_1\ge 1$, there exists $C_3>0$ such that for all sufficiently large $R$, every $\Delta\in[D(R)R, C_1 R^\beta]$, and every geodesic segment $\gamma:[0,0.04\Delta]\to X$,
\begin{multline*}
  \#\bigl\{i\in I : d_X(\gamma(0),P_i)\le 6R+9D_1\text{ and } d_X(\gamma(0.04\Delta),P_i)\le 6R+9D_1\bigr\} \\
  \;\le\;\exp\!\left(\frac{C_3 R}{(\log R)^2}\right).
\end{multline*}
\item[\textup{(P2)}] \textbf{Uniform strong contraction:} Every $P_i\in\cP$ is $D_1$-strongly contracting.
\item[\textup{(P3)}] \textbf{Asymptotic-cone parallel-set localization:} In every asymptotic cone $X_\omega=\Cone_\omega(X,\allowbreak (x_n),\allowbreak (s_n^{-1}))$, every complete geodesic line $\gamma_\omega\subset X_\omega$ whose parallel set $P(\gamma_\omega)\cong\R\times Y_\omega$ has non-locally-compact cross-section $Y_\omega$ is contained in a single ultralimit piece $P_\omega=\lim_\omega P_{i_n}$ ($i_n\in I$).
\end{itemize}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{Locally compact cross-sections ($\cP=\emptyset$).} If every parallel set $P(\gamma_\omega)\cong\R\times Y_\omega$ in every asymptotic cone $X_\omega$ has locally compact cross-section $Y_\omega$, then $B_m(Y;p)=\emptyset$ for all sufficiently large $R$, all $p\in X$, and all bands with $L_m=mR\ge\frac{\Delta}{10}$; hence $X\in\CMH\subseteq\CODH$.
\item \textbf{Non-convex strongly-contracting subspace closure.} If $\{(P_i,d_X)\}_{i\in I}$ belong uniformly to $\CODH$, then $X\in\CODH$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part A (Dyadic pigeonhole, scale cancellation, and Busemann alignment).} Set $D'_0:=1$ for part~\textup{(1)} (and $D'_0:=128D_0$ for part~\textup{(2)}, as specified in Part~B below). Suppose along $R_n\to\infty$, $\Delta_n\in[D'_0 D(R_n)R_n, C_1 R_n^\beta]$, $p_n\in X$, $L_n\ge\frac{\Delta_n}{10}$, $u_n=L_n-0.08\Delta_n$, we have $x_n\in B_m(Y_n;p_n)$, so $E_n:=\Pi^{p_n}_{u_n}(B_X(x_n,4R_n)\cap Y_n)$ satisfies $\cN^{\mathrm{int}}_{\varepsilon_n R_n}(E_n)\ge\cN_{\varepsilon_n R_n}(E_n)>M_0(R_n)=\exp(R_n/(\log R_n)^2)$. Since $E_n\subseteq B_X(\Pi^{p_n}_{u_n}(x_n),4R_n)$ and $\Pi^{p_n}_{u_n}(x_n)\in E_n$, we have $\cN^{\mathrm{int}}_{4R_n}(E_n)=1$. Setting $r_k:=4R_n 2^{-k}$ ($k=0,\dots,J_n:=\lceil\log_2(4/\varepsilon_n)\rceil=O(\log\log R_n)$), exact submultiplicativity
\[
  \cN^{\mathrm{int}}_{\varepsilon_n R_n}(E_n)\;\le\;\prod_{k=0}^{J_n-1}\sup_{z\in E_n}\cN^{\mathrm{int}}_{r_k/2}\bigl(E_n\cap B_X(z,r_k)\bigr)
\]
produces a scale $s_n=r_{k^*}\in[\varepsilon_n R_n, 4R_n]$ and a center $z_n^*=\Pi^{p_n}_{u_n}(w_n)\in E_n$ ($w_n\in B_X(x_n,4R_n)\cap Y_n$) such that $E_n\cap B_X(z_n^*,s_n)$ contains $N_n\ge M_0(R_n)^{1/J_n}\to\infty$ points $z_i=\Pi^{p_n}_{u_n}(y_i)$ ($y_i\in B_X(x_n,4R_n)\cap Y_n$) that are pairwise $\frac{s_n}{2}$-separated.

Set $h_n:=0.07\Delta_n$ (so every $y\in B_X(x_n,4R_n)$ satisfies $d_X(p_n,y)\ge L_n-4R_n\ge u_n+h_n$), let $\sigma_0(t)\subset[p_n,w_n]$ and $\sigma_i(t)\subset[p_n,y_i]$ be the unit-speed geodesic segments starting at radius $u_n$, and put $T_n:=\frac{s_n}{8R_n}h_n\le 0.035\Delta_n$. At $t=0$, $d(\sigma_0(0),\sigma_i(0))\le s_n$; at $t=h_n$, non-expansiveness of $\Pi^{p_n}_{u_n+h_n}$ gives $d(\sigma_0(h_n),\sigma_i(h_n))\le d(w_n,y_i)\le 8R_n$. By $\CAT(0)$ convexity, $d(\sigma_0(t),\sigma_i(t))\le s_n+\frac{8R_n t}{h_n}\le 2s_n$ for all $t\in[0,T_n]$. By $\CAT(0)$ comparison at $p_n$, $d(\sigma_i(t),\sigma_j(t))\ge\frac{u_n+t}{u_n}d(z_i,z_j)\ge\frac{s_n}{2}$ on $[0,T_n]$, while $T_n/s_n=h_n/(8R_n)\ge\frac{0.07}{8}D(R_n)\to\infty$. In $X_\omega=\Cone_\omega(X,(\sigma_0(T_n/2)),(s_n^{-1}))$, $\sigma_0$ converges to a complete line $\gamma_\omega$ and $\sigma_i$ to parallel lines $\gamma_i(\tau)=(\tau+c_i,y_i^\omega)\in P(\gamma_\omega)\cong\R\times Y_\omega$. The $1$-Lipschitz limit Busemann function $b(q)=\lim_\omega s_n^{-1}(d_X(p_n,q_n)-(u_n+T_n/2))$ satisfies $b(\gamma_i(\tau))=\tau$, giving $(\tau_1-\tau_2)^2\le(\tau_1-\tau_2+c_i-c_j)^2+d_{Y_\omega}(y_i^\omega,y_j^\omega)^2$ for all $\tau_1,\tau_2\in\R$, which forces $c_i=c_j=0$ and an infinite $\frac{1}{2}$-separated subset $\{y_i^\omega\}\subset\overline{B}_{Y_\omega}(y_0^\omega,2)$. Since $Y_\omega$ is complete and geodesic, $Y_\omega$ is not locally compact, proving~\textup{(1)}.

\emph{Part B (Non-convex peripheral proximity and shifted-metric reduction for \textup{(2)}).} Let $(C_2,D_0,R_0)$ be the uniform $\CODH$ constants of $\cP$ for $(\beta,2C_1,C_{\mathrm{card}})$, and put $D'_0:=128 D_0$ and $r_m:=L_m-0.045\Delta$. We claim that for all sufficiently large $R$, every $x\in B_m(Y;p)$ admits $i\in I$ with
\begin{equation}\label{eq:periph-prox}
  d_X(x,P_i)\le 4R, \qquad d_X(\Pi^p_{r_m}(x),P_i)\le 4R+9D_1, \qquad d_X(\Pi^p_{r_m+0.04\Delta}(x),P_i)\le 4R+9D_1.
\end{equation}
Suppose \eqref{eq:periph-prox} fails along $R_n\to\infty$. Part~A and~\textup{(P3)} yield $\gamma_\omega\subset P_\omega=\lim_\omega P_{i_n}$. Applying Lemma~\ref{lem:contracting}(1) to $a_n=\sigma_0(T_n/2-50s_n)$ and $b_n=\sigma_0(T_n/2+50s_n)$ gives first and last points $q_{a_n},q_{b_n}\in[a_n,b_n]\cap N_{2D_1}(P_{i_n})$ with $d_X(q_{a_n},q_{b_n})\ge 96s_n$, $d_X(p_n,q_{a_n})\le r_m$, and $d_X(p_n,q_{b_n})\ge u_n+48s_n$. If $d_X(x_n,P_{i_n})>4R_n$, then $B_X(x_n,4R_n)$ is disjoint from $P_{i_n}$, so $\diam(\pi_{P_{i_n}}(B_X(x_n,4R_n)))\le D_1$ by~\textup{(P2)}. Choosing $p'_n\in\pi_{P_{i_n}}(p_n)$ and $w'_n\in\pi_{P_{i_n}}(w_n)$, since $q_{a_n},q_{b_n}\in N_{2D_1}(P_{i_n})$ appear in order along $[p_n,w_n]$, the triangle inequality gives
\begin{align*}
  d_X(p_n,p'_n)+d_X(p'_n,w'_n)+d_X(w'_n,w_n)
  &\;\ge\; d_X(p_n,w_n) \\
  &\;\ge\;\bigl(d_X(p_n,p'_n)-2D_1\bigr)+96s_n+\bigl(d_X(w_n,w'_n)-2D_1\bigr),
\end{align*}
so $d_X(p'_n,w'_n)\ge 96s_n-4D_1$, whence every $y\in B_X(x_n,4R_n)$ and $y'\in\pi_{P_{i_n}}(y)$ satisfy $d_X(p'_n,y')\ge 96s_n-5D_1>6D_1$. Applying Lemma~\ref{lem:contracting}(1) to $[p_n,y]$ confines all last exit points $q_y\in[p_n,y]\cap N_{2D_1}(P_{i_n})$ within $d_X(q_y,q_{w_n})\le 8D_1+D_1+8D_1=17D_1$ of $q_{w_n}$ (at radius $\ge u_n+48s_n-17D_1>u_n$), forcing $\diam(E_n)\le 34D_1<\varepsilon_n R_n$, a contradiction. Thus $d_X(x_n,P_{i_n})\le 4R_n$, and $\CAT(0)$ convexity combined with Lemma~\ref{lem:contracting}(2) places $[\Pi^{p_n}_{d(p_n,q_{a_n})}(x_n),x_n]\subset N_{4R_n+9D_1}(P_{i_n})$, proving \eqref{eq:periph-prox}.

Now let $(W,d_W)$ be finite nonempty with $|W|\le\exp(C_{\mathrm{card}} R^\beta)$, $\psi:W\to X$ $1$-Lipschitz with $\diam_X(\psi(W))\le\Delta\in[D'_0 D(R)R, C_1 R^\beta]$, and $T$ entrywise nonnegative of $d_W$-propagation $\le R$ (if $\|P_WTP_W\|=0$, pick a singleton $W'$). Form the Perron probability measure $\pi_W$ and $\pi:=\psi_*\pi_W$ on $Y:=\psi(W)$, fix $p\in Y$, and partition $Y$ into $A_{\mathrm{small}}:=\bigcup_{mR<\Delta/10} A_m$, $\{G_m(Y;p)\}$, and $\{B_m(Y;p)\}$ ($N_{\mathrm{lay}}\le 3C_1 R^{\beta-1}+3$ layers). Pick a heavy layer of $\pi$-mass $\ge N_{\mathrm{lay}}^{-1}>0$. If it is $A_{\mathrm{small}}$ or some $G_m(Y;p)$, Proposition~\ref{prop:radial-band} and Lemma~\ref{lem:MH-ODH} immediately produce $W'\subset W$ with $\diam_X(\psi(W'))\le\frac{\Delta}{3}$ and norm loss $\le\exp(O(R/(\log R)^2))$. Otherwise the heavy layer is some $B_m(Y;p)$ ($\pi(B_m)\ge N_{\mathrm{lay}}^{-1}>0$). Cover $B_m(Y;p)$ by the sets $S_i$ ($i\in I$) satisfying \eqref{eq:periph-prox}. For every $y\in N_{2R}^W(\psi^{-1}(S_i))$, both endpoints of the length-$0.04\Delta$ segment $[\Pi^p_{r_m}(\psi(y)),\Pi^p_{r_m+0.04\Delta}(\psi(y))]$ lie within $6R+9D_1$ of $P_i$, so by~\textup{(P1*)} every $y\in W$ lies in at most $\exp(C_3 R/(\log R)^2)$ sets $N_{2R}^W(\psi^{-1}(S_i))$ (in particular, only finitely many $i\in I$ have $\psi^{-1}(S_i)\neq\emptyset$). Pigeonholing over $\{i:\pi_W(\psi^{-1}(S_i))>0\}$ yields $i^*$ with $Z:=\psi^{-1}(S_{i^*})$ satisfying $\pi_W(Z)>0$ and $\pi_W(N_{2R}^W(Z)\cap W)\le N_{\mathrm{lay}}\exp(C_3 R/(\log R)^2)\pi_W(Z)$. Setting $W_{\mathrm{mid}}:=N_{3R}^W(Z)\cap W$ gives $\|P_{W_{\mathrm{mid}}}TP_{W_{\mathrm{mid}}}\|\ge\exp(-O(R/(\log R)^2))\|P_WTP_W\|$ and $d_X(\psi(x),P_{i^*})\le 7R$ for all $x\in W_{\mathrm{mid}}$. Choosing $\psi^*(x)\in\pi_{P_{i^*}}(\psi(x))$ and endowing $W_{\mathrm{mid}}$ with $\tilde{d}(x,y):=d_W(x,y)+14R\id_{x\neq y}$ makes $\psi^*:(W_{\mathrm{mid}},\tilde{d})\to(P_{i^*},d_X)$ $1$-Lipschitz, with $T$ of $\tilde{d}$-propagation $\le\tilde{R}:=15R$ and $\diam_{P_{i^*}}(\psi^*(W_{\mathrm{mid}}))\le\Delta+14R\le 2\Delta$. Applying $P_{i^*}\in\CODH$ twice at scale $\tilde{R}=15R$ (since $\frac{\Delta+14R}{3}\ge D_0 D(\tilde{R})\tilde{R}$) produces $W'\subset W_{\mathrm{mid}}$ with $\diam_{P_{i^*}}(\psi^*(W'))\le\frac{\Delta+14R}{9}$, hence $\diam_X(\psi(W'))\le\frac{\Delta+14R}{9}+14R\le\frac{\Delta}{3}$ for all large $R$.
\end{proof}

\begin{corollary}[Pure group-theoretic relative hyperbolicity closure for $\CAT(0)$ groups]\label{cor:relhyp}
Let $\Gamma$ act properly and cocompactly by isometries on a proper $\CAT(0)$ space $X$. Suppose $\Gamma$ is hyperbolic relative to a finite collection of subgroups $\{H_1,\dots,H_k\}$ such that each $H_j$ (in any word metric) belongs to $\CODH$. Then $X\in\CODH$, so $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and $\Gamma$ satisfies the reduced Baum--Connes conjecture.
\end{corollary}

\begin{proof}
Omitting any finite peripheral subgroups (which leaves relative hyperbolicity unchanged), assume every $H_j$ is infinite and set $\cP:=\{gH_j o : g\in\Gamma,\;1\le j\le k\}$. Since $\Gamma\curvearrowright X$ is proper, each $P_i=gH_j o$ is locally finite, hence closed and unbounded in $X$. By Dru\c{t}u--Sapir \cite{DS05} and Sisto \cite[Theorem~2.14, Definition~2.1, Remark~2.2]{Sis13}, $X$ is asymptotically tree-graded with respect to $\cP$, each $H_j$ is undistorted and uniformly Morse in $X$, and $\cP$ admits an almost-projection system $\{\tilde{\pi}_{P_i}:X\to P_i\}$ with constant $C\ge 0$ satisfying \textup{(AP1)}--\textup{(AP3)}. Since $\cP$ consists of finitely many $\Gamma$-orbits of closed unbounded Morse subsets, Cashen \cite{Cas20} implies that every $P_i$ is uniformly $D_1$-strongly contracting \textup{(P2)}. For \textup{(P1*)}, if $\gamma:[0,0.04\Delta]\to X$ has both endpoints within $6R+9D_1$ of two distinct pieces $P_i\neq P_j$, pick $a_j,b_j\in P_j$ within $6R+9D_1$ of $\gamma(0),\gamma(0.04\Delta)$; by \textup{(AP1)} and Remark~2.2 of \cite{Sis13}, $d_X(a_j,\tilde{\pi}_{P_i}(a_j))\le d_X(a_j,P_i)+C\le 12R+18D_1+C$ (and similarly for $b_j$), so \textup{(AP3)} ($\diam(\tilde{\pi}_{P_i}(P_j))\le C$) forces $0.04\Delta\le 36R+54D_1+3C$, impossible for large $R$; hence \textup{(P1*)} holds with multiplicity $\le 1$. Because each $H_j$ is undistorted, $\{(P_i,d_X)\}$ are uniformly quasi-isometric to $\{(H_j,d_{\mathrm{word}})\}$ and therefore lie uniformly in $\CODH$ by Proposition~\ref{prop:qi-asdim}(1). For \textup{(P3)}, in any tree-graded asymptotic cone $X_\omega$, if $P(\gamma_\omega)\cong\R\times Y_\omega$ has non-locally-compact $Y_\omega$ (hence contains some $y_1^\omega\neq y_0^\omega$), then $P(\gamma_\omega)$ contains an embedded flat strip $\R\times[y_0^\omega,y_1^\omega]$ containing $\gamma_\omega$ with no cut points, which must lie in a single tree-graded piece $P_\omega=\lim_\omega P_{i_n}$ \cite{DS05}. Theorems~\ref{thm:relhyp}(2) and~\ref{thm:reduction} complete the proof.
\end{proof}

\begin{proposition}[Regular ideal point theorem]\label{prop:regular-ideal}
Let $X$ be one of the following proper $\CAT(0)$ spaces with uniform exponential packing constant $C_X$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item a finite metric product $X=X_1\times\dots\times X_r$ ($r\ge 1$) of unbounded proper $\delta$-hyperbolic $\CAT(0)$ spaces;
\item a Riemannian symmetric space $X=G/K$ of noncompact type of arbitrary rank $r\ge 1$;
\item a proper cocompact Euclidean building $X=\cB$ of arbitrary rank $r\ge 1$ (algebraic or exotic, discrete or non-discrete).
\end{enumerate}
Then there exists a regular ideal point $\xi\in\partial_\infty X$ such that for every $\beta\ge 1$ and $C_1\ge 1$, there exists $R_0\ge 16$ such that for all $R\ge R_0$, every $\Delta\in[D(R)R, C_1 R^\beta]$, every finite nonempty $Y\subset X$ with $\diam_X(Y)\le\Delta$, and every horospherical band $A_m$ ($u_m=mR-0.08\Delta$), the bad set is empty: $B_m(Y;\xi)=\emptyset$. In particular, $X\in\CMH\subseteq\CODH$ directly, without invoking finite asymptotic Assouad--Nagata dimension.
\end{proposition}

\begin{proof}
Fix $\beta\ge 1$, $C_1\ge 1$, $R\ge R_0$, $\Delta\in[D(R)R, C_1 R^\beta]$, finite nonempty $Y\subset X$ with $\diam_X(Y)\le\Delta$, $A_m=\{x\in Y : mR\le b_\xi(x)<(m+1)R\}$ (with $\min_Y b_\xi=0$), and $u_m=mR-0.08\Delta$. For $x\in A_m$ and $y\in B_X(x,4R)$, put $t_y:=b_\xi(y)-u_m$; then $|t_y-t_x|\le 4R$, $t_y\ge 0.08\Delta-4R>0$, and $\Pi^\xi_{u_m}(y)=(y\xi)(t_y)$.

\emph{Case \textup{(1)} ($X=X_1\times\dots\times X_r$, unbounded $\delta$-hyperbolic).} Since each $X_i$ is proper and unbounded, pick $\xi_i\in\partial_\infty X_i$ and take the equal-weight ideal point $\xi$ represented by $t\mapsto((x_1\xi_1)(t/\sqrt{r}),\dots,(x_r\xi_r)(t/\sqrt{r}))$. Set $s_x:=t_x/\sqrt{r}$ and $s_y:=t_y/\sqrt{r}$ ($|s_y-s_x|\le 4R$, $s_y\ge(0.08\Delta-4R)/\sqrt{r}>4R+2\delta$). In the $\delta$-thin ideal triangle $\triangle(x_i,y_i,\xi_i)$, $(y_i\xi_i)(s_y)$ is at distance $>2\delta$ from $[x_i,y_i]$, hence within $\delta$ of some $(x_i\xi_i)(s')$, where $|s'-s_x|\le\delta+|s_y-s_x|+4R\le 8R+\delta$. Thus $\Pi^\xi_{u_m}(B_X(x,4R))$ lies within $\sqrt{r}\delta\le\frac{1}{2}\varepsilon R$ of a product of $r$ geodesic segments of length $16R+2\delta$, giving $\cN_{\varepsilon R}\le(20\sqrt{r}/\varepsilon)^r=O_r((\log R)^{2r})\le M_0(R)$.

\emph{Case \textup{(2)} ($X=G/K$, symmetric space of noncompact type).} Let $\mathfrak{g}=\mathfrak{k}\oplus\mathfrak{p}$, maximal abelian $\mathfrak{a}\subset\mathfrak{p}$ ($\dim\mathfrak{a}=r$), positive roots $\Sigma^+$, and Iwasawa decomposition $G=NAK$. Pick unit $H_0\in\mathfrak{a}$ with $c_0:=\min_{\alpha\in\Sigma^+}\alpha(H_0)>0$, set $M_\Sigma:=\max_{\alpha\in\Sigma^+}\|\alpha\|$, and let $\xi:=\exp(\infty H_0)\cdot o$. Translating by $NA$ (which fixes $\xi$), assume $x=o$ and put $F_0:=A\cdot o\cong\R^r$. For $y\in B_X(o,4R)$, write the unit-speed geodesic $[o,y]$ as $\gamma(s)=n(s)\exp(H(s))\cdot o$ ($s\in[0,L]$, $L\le 4R$, $H(L)=H_y$, $n(L)=n_y$), and write $n(s)^{-1}\dot{n}(s)=\sum_{\alpha\in\Sigma^+} U_\alpha(s)$ ($U_\alpha(s)\in\mathfrak{g}_\alpha$). Pulling back $\dot{\gamma}(s)$ to $\mathfrak{p}$ via $(n(s)\exp(H(s)))^{-1}$ gives the orthogonal decomposition $\dot{H}(s)+\sum_{\alpha\in\Sigma^+} V_\alpha(s)$ with $V_\alpha(s):=e^{-\alpha(H(s))}\pr_{\mathfrak{p}} U_\alpha(s)$ and $|\dot{H}(s)|^2+\sum_{\alpha\in\Sigma^+}|V_\alpha(s)|^2=1$. Hence $|H(s)-H_y|\le 4R$ and $\alpha(H(s)-H_y)\le 4M_\Sigma R$. For $t\ge 0$, the smooth curve $\tilde{\gamma}_t(s):=n(s)\exp(H_y+tH_0)\cdot o$ joins $q_t:=\exp(H_y+tH_0)\cdot o\in F_0$ to $(y\xi)(t)=n_y\exp(H_y+tH_0)\cdot o$ with
\[
  |\dot{\tilde{\gamma}}_t(s)|^2
  \;=\; \sum_{\alpha\in\Sigma^+} e^{2\alpha(H(s)-H_y)-2t\alpha(H_0)}|V_\alpha(s)|^2
  \;\le\; e^{8M_\Sigma R - 2c_0 t},
\]
yielding $d_X((y\xi)(t),q_t)\le 4R e^{4M_\Sigma R-c_0 t}$. At $t=t_y\ge 0.08\Delta-4R$, $c_0 t_y\ge 8M_\Sigma R$ for large $R$, so $d_X(\Pi^\xi_{u_m}(y),q_{t_y})\le 4Re^{-4M_\Sigma R}<\frac{1}{2}\varepsilon R$, while $d_{F_0}(q_{t_y},\Pi^\xi_{u_m}(o))\le|H_y|+|t_y-t_o|\le 8R$. Thus $\cN_{\varepsilon R}(\Pi^\xi_{u_m}(B_X(o,4R)))\le(32\sqrt{r}/\varepsilon)^r\le M_0(R)$.

\emph{Case \textup{(3)} ($X=\cB$, proper cocompact Euclidean building of rank $r$).} For $r=1$, $\cB$ is a metric tree (already covered by Case~(1)). For $r\ge 2$, choose a regular $\xi\in\intr(\cC)$ in an ideal Weyl chamber $\cC\subset\partial_T\cB$ at Tits distance $\ge\theta_0\in(0,\frac{\pi}{2})$ from $\partial\cC$, and fix an apartment $F_x\cong\R^r$ containing $x$ and $\cC$. For $y\in B_{\cB}(x,4R)$, put $f(u):=d_{\cB}((y\xi)(u),F_x)$ ($1$-Lipschitz, hence absolutely continuous, with $f(0)\le 4R$). At any $u\ge 0$ with $f(u)>0$, put $y_u:=(y\xi)(u)$ and $z_u:=\pi_{F_x}(y_u)\in F_x$. By the spherical-building structure on spaces of directions of Euclidean buildings \cite[\S4]{KL97} (equipped with the spherical Coxeter complex structure including thin panels), $\Sigma_{z_u}\cB$ is a spherical building with $\Sigma_{z_u}F_x\cong\partial_T F_x$ as a spherical apartment whose chamber $\cC_{z_u}$ containing $\eta_0:=\dir_{z_u}(\xi)$ contains the copy of $\cC$ and therefore contains $B_{\Sigma_{z_u}F_x}(\eta_0,\theta_0)$. Let $v:=\dir_{z_u}(y_u)\in\Sigma_{z_u}\cB\setminus\Sigma_{z_u}F_x$. Since $z_u=\pi_{F_x}(y_u)$, $d_{\Sigma_{z_u}\cB}(v,w)\ge\frac{\pi}{2}$ for all $w\in\Sigma_{z_u}F_x$. Choosing a spherical apartment $\sigma'\cong S^{r-1}$ in $\Sigma_{z_u}\cB$ containing $v$ and $\cC_{z_u}$, the inclusion $B_{\sigma'}(\eta_0,\theta_0)\subset\cC_{z_u}\subset\{d_{\sigma'}(v,\cdot)\ge\frac{\pi}{2}\}$ gives $\angle_{z_u}(y_u,\xi)=d_{\sigma'}(v,\eta_0)\ge\frac{\pi}{2}+\theta_0$. By convexity of $b_\xi$ along $[z_u,y_u]$, $\cos\angle_{y_u}(z_u,\xi)\ge-\cos\angle_{z_u}(y_u,\xi)\ge\sin\theta_0$, so $\CAT(0)$ first variation \cite[Corollary~II.3.6]{BH99} yields $f'_+(u)\le-\cos\angle_{y_u}(z_u,\xi)\le-\sin\theta_0$. Since $f$ is $1$-Lipschitz, $f'(u)=f'_+(u)\le-\sin\theta_0$ almost everywhere on $\{f>0\}$; integrating forces $f(s)=0$ for some $s\le 4R/\sin\theta_0$, and convexity of $F_x$ with $\cC\subset\partial_T F_x$ gives $(y\xi)(u)\in F_x$ for all $u\ge 4R/\sin\theta_0$. For large $R$, $t_y\ge 0.08\Delta-4R\ge 4R/\sin\theta_0$, so $\Pi^\xi_{u_m}(B_{\cB}(x,4R))\subseteq B_{F_x}(\Pi^\xi_{u_m}(x),4R)$ and $\cN_{\varepsilon R}\le(16\sqrt{r}/\varepsilon)^r\le M_0(R)$.
\end{proof}

\begin{theorem}[Irreducible higher-rank Hadamard spaces and de Rham product reduction]\label{thm:higher-rank}
Let $\Gamma$ be a discrete group acting properly and cocompactly by isometries on a locally compact, geodesically complete $\CAT(0)$ space $X$ (a Hadamard space).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{All irreducible higher-rank Hadamard spaces.} If $X$ is irreducible and has higher rank (every complete geodesic in $X$ bounds a flat half-plane), then $X\in\CMH\subseteq\CODH$, so $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and $\Gamma$ satisfies the reduced Baum--Connes conjecture with trivial complex coefficients.
\item \textbf{De Rham product reduction.} Let $X\cong\R^k\times X_1\times\dots\times X_m$ be the canonical Foertsch--Lytchak de Rham splitting \cite{FL08} into its Euclidean factor $\R^k$ ($k\ge 0$) and irreducible non-Euclidean Hadamard factors $X_1,\dots,X_m$. Suppose every factor $X_i$ satisfies at least one of: \textup{(a)} $X_i$ is a higher-rank Riemannian symmetric space of noncompact type or a proper cocompact Euclidean building of rank $\ge 2$; \textup{(b)} $X_i$ has higher rank and either admits a geometric group action or admits a subgroup $H_i\le\Isom(X_i)$ satisfying the Chen--Eberlein duality condition \cite{CE80}; or \textup{(c)} $X_i\in\CODH$. Then $X\in\CODH$, so $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and $\Gamma$ satisfies the reduced Baum--Connes conjecture.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)} If $X$ is a single point, then $X\in\CMH\subseteq\CODH$ is immediate from bounded diameter. Otherwise, since $X$ is irreducible and has higher rank (hence $X\neq\R$ and $X$ contains no rank-one line), Cavallucci--Lytchak--Stadler \cite[Theorem~A]{CLS26} implies that $X$ is either a higher-rank Riemannian symmetric space of noncompact type or a higher-rank proper cocompact Euclidean building. Thus $X\in\CMH\subseteq\CODH$ by Proposition~\ref{prop:regular-ideal}, and Theorem~\ref{thm:reduction} applies.

\textup{(2)} We have $\R^k\in\CMH\subseteq\CODH$ by Theorem~\ref{thm:relhyp}(1). Since $X$ is locally compact and geodesically complete, every compact subset of $X$ embeds bi-Lipschitzly in a Euclidean space \cite[\S1.2, Proposition~5.3, and Corollary~5.4]{LN19}; by cocompactness, small balls in affine subsets of $X$ can be moved into one fixed compact set, so $X$ has finite affine rank. By Foertsch--Lytchak \cite[Theorem~1.1 and Corollary~1.3]{FL08}, $\Isom(X)$ permutes the finitely many irreducible factors $X_1,\dots,X_m$, so a finite-index subgroup $\Gamma_0\le\Gamma$ preserves every factor and acts cocompactly on $X$. Projecting a compact fundamental set shows that each $X_i$ is cocompact under $\Isom(X_i)$ (and each $X_i$ is locally compact and geodesically complete). In case~\textup{(a)}, $X_i\in\CODH$ by Proposition~\ref{prop:regular-ideal}. In case~\textup{(b)}, \cite[Theorem~A]{CLS26} (under a geometric action) or \cite[Theorem~B]{CLS26} (under duality) identifies $X_i$ as a higher-rank symmetric space or Euclidean building, giving $X_i\in\CODH$ by Proposition~\ref{prop:regular-ideal}. In case~\textup{(c)}, $X_i\in\CODH$ directly. Finite product closure (Theorem~\ref{thm:products} below) yields $X\in\CODH$, and Theorem~\ref{thm:reduction} completes the proof.
\end{proof}

\begin{corollary}[Reducible smooth closed NPC $4$-manifolds and products of $\le 3$-manifolds]\label{cor:4man}
Let $\Gamma$ act properly and cocompactly by isometries on a proper $\CAT(0)$ space $X\cong\R^k\times X_1\times\dots\times X_m$ in which every factor $X_i$ is either a proper $\CAT(0)$ topological manifold of dimension $\le 3$, a higher-rank Riemannian symmetric space of noncompact type (after splitting off any Euclidean factor into $\R^k$), a proper cocompact Euclidean building, or a space in $\CODH$. Then $X\in\CODH$, so $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and $\Gamma$ satisfies the reduced Baum--Connes conjecture.

In particular, if $M^4$ is any smooth closed nonpositively curved Riemannian $4$-manifold whose universal cover $\widetilde{M}^4$ splits nontrivially as a Riemannian product (whether or not $\pi_1(M^4)$ splits), then $\widetilde{M}^4\in\CODH$, so $\pi_1(M^4)$ has zero decay rate and satisfies the reduced Baum--Connes conjecture.
\end{corollary}

\begin{proof}
For any proper $\CAT(0)$ topological manifold $M$ of dimension $n\le 3$, the product $M\times\R^{3-n}$ is a proper $\CAT(0)$ $3$-manifold, so $\asdimAN(M)\le\dimAN(M\times\R^{3-n})\le 3$ by Papasoglu--Swenson \cite[Theorem~4.4]{PS26b}, whence $M\in\CODH$ by Proposition~\ref{prop:qi-asdim}(2). Combining with Proposition~\ref{prop:regular-ideal} and Theorem~\ref{thm:products} yields the first claim. For a smooth closed NPC $4$-manifold $M^4$ with reducible universal cover, Riemannian de Rham splitting gives $\widetilde{M}^4\cong X_1\times X_2$ with smooth Hadamard manifold factors of dimensions $d_1,d_2\in\{1,2,3\}$ ($d_1+d_2=4$), giving $\widetilde{M}^4\in\CODH$ and reduced Baum--Connes via Theorem~\ref{thm:reduction}.
\end{proof}

\section{Recursive Closure Under Products, Graphs of Groups, Trees and Cube Complexes of Spaces, and All Coxeter Groups}

\begin{theorem}[Finite metric product closure]\label{thm:products}
If $X_1,X_2\in\CODH$, then $X_1\times X_2\in\CODH$ (with the $\ell^2$ product metric). By induction, any finite metric product $X_1\times\dots\times X_k$ of spaces in $\CODH$ belongs to $\CODH$.
\end{theorem}

\begin{proof}
Let $(C_2^{(i)},D_0^{(i)},R_0^{(i)})$ be the constants of $X_i\in\CODH$ for $(\beta,C_1,C_{\mathrm{card}})$, and put $D_*:=5\max(D_0^{(1)},D_0^{(2)})$. Given finite nonempty $(W,d_W)$ with $|W|\le\exp(C_{\mathrm{card}} R^\beta)$, $1$-Lipschitz $\psi:W\to X_1\times X_2$ with $\diam(\psi(W))\le\Delta\in[D_* D(R)R, C_1 R^\beta]$, and propagation-$R$ entrywise nonnegative $T$, apply $X_1\in\CODH$ at most twice to $\pr_1\circ\psi$ to obtain $W^{(1)}\subset W$ with $\diam_{X_1}(\pr_1\circ\psi(W^{(1)}))\le\frac{\Delta}{5}$, and then apply $X_2\in\CODH$ at most twice to $\pr_2\circ\psi|_{W^{(1)}}$ to obtain $W'\subset W^{(1)}$ with $\diam_{X_2}(\pr_2\circ\psi(W'))\le\frac{\Delta}{5}$. Then $\diam_{X_1\times X_2}(\psi(W'))\le\frac{\sqrt{2}}{5}\Delta<\frac{\Delta}{3}$ with total norm loss at most $\exp(2(C_2^{(1)}+C_2^{(2)})R/(\log R)^2)$.
\end{proof}

\begin{theorem}[Pure group-theoretic graph-of-groups closure of $\CODH$]\label{thm:graph-of-groups}
Let $\Gamma=\pi_1(\cG,\Lambda)$ be a finitely generated group decomposing as a finite graph of finitely generated groups (with arbitrary edge groups and no geometric convexity hypothesis). Suppose that for each vertex $w\in V(\Lambda)$, the vertex group $\Gamma_w$ equipped with the restricted ambient word metric $d_\Gamma|_{\Gamma_w}$ belongs to $\CODH$ (in particular, this holds whenever every $\Gamma_w$ is undistorted in $\Gamma$ and belongs to $\CODH$). Then $(\Gamma,d_\Gamma)\in\CODH$. Consequently, if $\Gamma$ acts properly and cocompactly by isometries on a proper $\CAT(0)$ space, then $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and $\Gamma$ satisfies the reduced Baum--Connes conjecture with trivial complex coefficients.
\end{theorem}

\begin{proof}
Let $\cT$ be the Bass--Serre tree of $(\cG,\Lambda)$ with quotient map $\cT\to\Lambda=\Gamma\backslash\cT$. Fix a spanning tree $T_0\subset\Lambda$, a lift $\widetilde{T}_0\subset\cT$ meeting each $\Gamma$-orbit of $V(\cT)$ in a unique vertex $\tilde{w}$, and a base vertex $\tilde{v}_0\in\widetilde{T}_0$. Choose a finite symmetric generating set $S_w$ for each vertex stabilizer $\Gamma_w=\Stab_\Gamma(\tilde{w})$ ($w\in V(\Lambda)$), and for each edge $e\in E(\Lambda)\setminus E(T_0)$ choose a stable letter $t_e\in\Gamma$ such that the lifted edge $\tilde{e}\subset\cT$ joins a vertex $\tilde{u}\in\widetilde{T}_0$ to $t_e\cdot\tilde{w}\in t_e\cdot\widetilde{T}_0$. Then $S:=\bigcup_{w\in V(\Lambda)} S_w\cup\{t_e^{\pm 1}\}$ is a finite symmetric generating set for $\Gamma$. By Proposition~\ref{prop:qi-asdim}(1), it suffices to prove $(\Gamma,d_S)\in\CODH$.

Define $\tau:\Gamma\to V(\cT)$ by $\tau(g):=g\cdot\tilde{v}_0$, and for each vertex $v\in V(\cT)$ set $X_v:=\{g\in\Gamma : v\in g\cdot\widetilde{T}_0\}$. Because $\widetilde{T}_0$ meets each $\Gamma$-orbit of $V(\cT)$ in a unique vertex $\tilde{w}$, if $g_v\cdot\tilde{w}=v$ then $g\cdot\tilde{w}'=v$ forces $\tilde{w}'=\tilde{w}$ and $g_v^{-1}g\in\Gamma_w$; thus $X_v=g_v\Gamma_w$ is a single left coset of $\Gamma_w$, isometric via left multiplication by $g_v^{-1}$ to $(\Gamma_w,d_S|_{\Gamma_w})$. Since $V(\Lambda)$ is finite, the family $\{(X_v,d_S)\}_{v\in V(\cT)}$ belongs uniformly to $\CODH$.

For any adjacent vertices $g,gs$ in $\Cay(\Gamma,S)$: if $s\in S_w$, then $g\cdot\tilde{w}=gs\cdot\tilde{w}\in(g\cdot\widetilde{T}_0)\cap(gs\cdot\widetilde{T}_0)$; if $s=t_e$ (resp.\ $t_e^{-1}$), then the single edge $g\cdot\tilde{e}$ (resp.\ $gt_e^{-1}\cdot\tilde{e}$) joins $g\cdot\widetilde{T}_0$ to $gs\cdot\widetilde{T}_0$. Hence for any path $g_0,g_1,\dots,g_n$ in $\Cay(\Gamma,S)$, the union $\bigcup_{j=0}^n(g_j\cdot\widetilde{T}_0)$ together with these joining edges is a connected subtree of $\cT$ containing $\tau(g_0)$ and $\tau(g_n)$. Consequently, whenever $\tau(x)$ and $\tau(y)$ lie in distinct connected components of $\cT\setminus\{v\}$, every path in $\Cay(\Gamma,S)$ from $x$ to $y$ contains a vertex $g_j\in X_v$, so $d_S(x,y)\le 4R$ implies $d_S(x,X_v)\le 4R$.

Now let $(W,d_W)$ be finite nonempty with $|W|\le\exp(C_{\mathrm{card}} R^\beta)$, $\psi:W\to(\Gamma,d_S)$ $1$-Lipschitz with $\diam_S(\psi(W))\le\Delta\in[D'_0 D(R)R, C_1 R^\beta]$, and $T$ entrywise nonnegative of $d_W$-propagation $\le R$ (if $\|P_WTP_W\|=0$, take a singleton $W'$). Run $K:=\lceil\log_2|W|\rceil+1$ centroid stages ($B_0:=W$): on each $4R$-component $C_{s,q}$ of $B_{s-1}$ in $d_W$, equip $V(\cT)$ with the finitely supported weight measure $\mu_{s,q}(v):=\#\{x\in C_{s,q} : \tau(\psi(x))=v\}$ and pick a weighted centroid $v_{s,q}\in V(\cT)$ so that every connected component $U$ of $\cT\setminus\{v_{s,q}\}$ satisfies $\#\{x\in C_{s,q} : \tau(\psi(x))\in U\}\le\frac{1}{2}|C_{s,q}|$; set $L_{s,q}:=\{x\in C_{s,q} : d_S(\psi(x),X_{v_{s,q}})\le 4R\}$ and $B_s:=\bigcup_q(C_{s,q}\setminus L_{s,q})$. By the Cayley-graph separation property above and $1$-Lipschitzness of $\psi$, every $4R$-component of $C_{s,q}\setminus L_{s,q}$ maps under $\tau\circ\psi$ into a single component of $\cT\setminus\{v_{s,q}\}$, halving cardinality at each stage; hence $B_K=\emptyset$. Letting $\pi_W$ be the Perron probability measure of $T^*T$, distinct $4R$-components at fixed stage $s$ have disjoint closed $2R$-neighborhoods in $W$, so pigeonholing yields $Z:=L_{s^*,q^*}$ with $\pi_W(Z)>0$ and $\pi_W(N_{2R}^W(Z)\cap W)\le K\pi_W(Z)$. Setting $W_{\mathrm{mid}}:=N_{3R}^W(Z)\cap W$ gives $\|P_{W_{\mathrm{mid}}}TP_{W_{\mathrm{mid}}}\|\ge K^{-1/2}\|P_WTP_W\|$ and $d_S(\psi(x),X_{v^*})\le 7R$ for all $x\in W_{\mathrm{mid}}$. Choosing a nearest point $\psi^*(x)\in X_{v^*}$ to $\psi(x)$ and equipping $W_{\mathrm{mid}}$ with the shifted pseudometric $\tilde{d}(x,y):=d_W(x,y)+14R\id_{x\neq y}$, the map $\psi^*:(W_{\mathrm{mid}},\tilde{d})\to(X_{v^*},d_S)$ is $1$-Lipschitz and $T$ has $\tilde{d}$-propagation $\le\tilde{R}:=15R$. Let $(C_2,D_0,R_0)$ be the uniform $\CODH$ constants of $\{\Gamma_w\}$ for $(\beta,2C_1,C_{\mathrm{card}})$, and set $D'_0:=128D_0$. Since $D(15R)/D(R)\to 1$, for all sufficiently large $R$ (depending on $\beta,C_1,C_{\mathrm{card}}$ and the uniform constants of $\{\Gamma_w\}$) the first diameter parameter $\Delta_0:=\Delta+14R$ satisfies $\diam_S(\psi^*(W_{\mathrm{mid}}))\le\Delta_0\in[D_0 D(\tilde{R})\tilde{R}, 2C_1\tilde{R}^\beta]$ and $|W_{\mathrm{mid}}|\le\exp(C_{\mathrm{card}}\tilde{R}^\beta)$. Applying $X_{v^*}\in\CODH$ at scale $\tilde{R}=15R$ with parameter $\Delta_0$ produces $W_1\subset W_{\mathrm{mid}}$ with $\diam_S(\psi^*(W_1))\le\frac{\Delta_0}{3}$. If $\diam_S(\psi^*(W_1))\le D_0 D(\tilde{R})\tilde{R}$, stop immediately with $W':=W_1$ (since $D_0 D(15R)(15R)+14R\le 30D_0 D(R)R+14R\le\frac{\Delta}{4}+14R\le\frac{\Delta}{3}$ for large $R$); otherwise apply $X_{v^*}\in\CODH$ a second time at scale $\tilde{R}$ with admissible parameter $\Delta_1:=\frac{\Delta_0}{3}\in(D_0 D(\tilde{R})\tilde{R}, 2C_1\tilde{R}^\beta]$ to obtain $W'\subset W_1$ with $\diam_S(\psi^*(W'))\le\frac{\Delta+14R}{9}$, hence $\diam_S(\psi(W'))\le\frac{\Delta+14R}{9}+14R\le\frac{\Delta}{3}$ for large $R$, with total norm loss at most $K^{1/2}\exp(2C_2\tilde{R}/(\log\tilde{R})^2)\le\exp(C'_2 R/(\log R)^2)$ (as $K\le 2C_{\mathrm{card}} R^\beta$). If $\Gamma$ acts properly and cocompactly by isometries on a proper $\CAT(0)$ space $X$, then by the Milnor--\v{S}varc lemma and Proposition~\ref{prop:qi-asdim}(1) we have $X\in\CODH$, so Theorem~\ref{thm:reduction} completes the proof.
\end{proof}

\begin{definition}[Uniform recursive $\CAT(0)$ cube complex of spaces]\label{def:cube-spaces}
Let $\cU$ be a family of metric spaces belonging uniformly to $\CODH$ and let $q\ge 1$. For each integer $d\ge 0$, define $\fCube(d,q,\cU)$ recursively:
\begin{itemize}[leftmargin=*]
\item $X\in\fCube(0,q,\cU)$ if and only if $X\in\cU$.
\item For $d\ge 1$, $X\in\fCube(d,q,\cU)$ if and only if $X$ is a proper $\CAT(0)$ space equipped with a locally finite $\CAT(0)$ cube complex $\cC$ of dimension $\le d$ and maximum vertex degree $\le q$, nonempty closed convex vertex spaces $\{X_v\}_{v\in\cC^{(0)}}$, and nonempty closed convex wall subspaces $\{X_H\}$ indexed by the hyperplanes $H$ of $\cC$ ($\cC^{(0)}=H^+\sqcup H^-$) such that: \textup{(1)} $X=\bigcup_{v\in\cC^{(0)}} X_v$ with $X_v\in\cU$ for all $v$; \textup{(2)} for every hyperplane $H$ and $u\in H^-, w\in H^+, x\in X_u, y\in X_w$, $[x,y]_X\cap X_H\neq\emptyset$; and \textup{(3)} $X_H\in\fCube(d-1,q,\cU)$ over the hyperplane cube complex $H$ (which has dimension $\le d-1$ and maximum vertex degree $\le q$).
\end{itemize}
\end{definition}

\begin{theorem}[$\CAT(0)$ trees of spaces, cube complexes of spaces, and cube complexes]\label{thm:cubical}
The following recursive closure properties hold:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{Unbounded-degree $\CAT(0)$ trees of spaces.} Let $X=\bigcup_{v\in V(\cT)} X_v$ be a proper $\CAT(0)$ space decomposing as a $\CAT(0)$ tree of spaces over a simplicial tree $\cT$ with closed convex vertex spaces $\{X_v\}$ belonging uniformly to $\CODH$ such that $[x,y]_X\cap X_v\neq\emptyset$ whenever $x\in X_u$, $y\in X_w$, and $v\in[u,w]_{\cT}$. Then $X\in\CODH$.
\item \textbf{Bounded-degree $\CAT(0)$ cube complexes of spaces.} For every $d\ge 0$, $q\ge 1$, and uniform family $\cU\subset\CODH$, the class $\fCube(d,q,\cU)$ belongs uniformly to $\CODH$.
\item \textbf{All finite-dimensional locally finite bounded-degree $\CAT(0)$ cube complexes.} Every locally finite $\CAT(0)$ cube complex $\cC$ of dimension $\le d$ and maximum vertex degree $\le q$ (in particular, every locally finite cocompact finite-dimensional $\CAT(0)$ cube complex) belongs to $\CODH$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)} Let $(C_2,A_0,R_0)$ be the uniform $\CODH$ constants of $\{X_v\}$ for $(\beta,C_1,C_{\mathrm{card}})$, and set $A_{\mathrm{tree}}:=4A_0$ and $C_2^{\mathrm{tree}}:=2C_2+1$. Given finite nonempty $(W,d_W)$ with $|W|\le\exp(C_{\mathrm{card}} R^\beta)$, $1$-Lipschitz $\psi:W\to X$ with $\diam_X(\psi(W))\le\Delta\in[A_{\mathrm{tree}} D(R)R, C_1 R^\beta]$, and nonnegative $T$ of $d_W$-propagation $\le R$ (assuming $\|P_WTP_W\|>0$ with Perron measure $\pi_W$), assign each $x\in W$ a vertex $v(x)\in V(\cT)$ with $\psi(x)\in X_{v(x)}$. Set $B_0:=W$ and $K:=\lceil\log_2|W|\rceil+1$. For $s=1,\dots,K$, on each $4R$-connected component $C_{s,q'}$ of $B_{s-1}$ pick a centroid $v_{s,q'}\in V(\cT)$ such that every connected component of $\cT\setminus\{v_{s,q'}\}$ contains at most $\frac{1}{2}|C_{s,q'}|$ points $x\in C_{s,q'}$, set $L_{s,q'}:=\{x\in C_{s,q'} : d_X(\psi(x),X_{v_{s,q'}})\le 4R\}$, and put $B_s:=\bigcup_{q'}(C_{s,q'}\setminus L_{s,q'})$. If $x,y\in C_{s,q'}\setminus L_{s,q'}$ lie in distinct components of $\cT\setminus\{v_{s,q'}\}$, then $v_{s,q'}\in[v(x),v(y)]_{\cT}$, so $[\psi(x),\psi(y)]_X\cap X_{v_{s,q'}}\neq\emptyset$ and $d_W(x,y)\ge d_X(\psi(x),\psi(y))>8R>4R$. Hence every $4R$-component of $B_s$ has cardinality $\le\frac{1}{2}|C_{s,q'}|$, forcing $B_K=\emptyset$. Since distinct $4R$-components at the same stage $s$ have disjoint closed $2R$-neighborhoods in $W$, pigeonholing over $(s,q')$ yields $Z:=L_{s^*,q^*}$ with $\pi_W(Z)>0$ and $\pi_W(N_{2R}^W(Z)\cap W)\le K\pi_W(Z)$. Setting $W_{\mathrm{mid}}:=N_{3R}^W(Z)\cap W$ gives $\|P_{W_{\mathrm{mid}}}TP_{W_{\mathrm{mid}}}\|\ge K^{-1/2}\|P_WTP_W\|$ (where $K\le 2C_{\mathrm{card}} R^\beta\ll\exp(R/(\log R)^2)$ for large $R$) and $d_X(\psi(x),X_{v^*})\le 7R$ on $W_{\mathrm{mid}}$. Applying $X_{v^*}\in\CODH$ at most twice to the $1$-Lipschitz map $\pi_{X_{v^*}}\circ\psi$ (since $\Delta\ge 4A_0 D(R)R$ keeps $\frac{\Delta}{3}\ge A_0 D(R)R$ admissible for the second call) gives $W'\subset W_{\mathrm{mid}}$ with $\diam_{X_{v^*}}(\pi_{X_{v^*}}(\psi(W')))\le\frac{\Delta}{9}$ (or $\le A_0 D(R)R\le\frac{\Delta}{4}$ upon stopping early after one call), hence $\diam_X(\psi(W'))\le\frac{\Delta}{4}+14R\le\frac{\Delta}{3}$ for large $R$ with total loss exponent $\le C_2^{\mathrm{tree}}$.

\textup{(2)} We induct on $d\ge 0$. Base $d=0$ is immediate with uniform constants $(C_2^{(0)},A_0,R_0^{(0)})$ of $\cU$. For $d\ge 1$, let $(C_2^{(d-1)},A_{d-1},R_0^{(d-1)})$ dominate both $\cU$ and $\fCube(d-1,q,\cU)$, and set $A_d:=4A_{d-1}$ and $C_2^{(d)}:=2C_2^{(d-1)}+1$. Assign each $x\in W$ a vertex $v(x)\in\cC^{(0)}$ with $\psi(x)\in X_{v(x)}$. Run $K:=\lceil\log_2|W|\rceil+1$ stages ($B_0:=W$): on each $4R$-component $C_{s,q'}$ of $B_{s-1}$, pick a median vertex $v_{s,q'}\in\cC^{(0)}$ minimizing $\sum_{x\in C_{s,q'}} d_{\cC^{(1)}}(v,v(x))$, and let $H_1,\dots,H_k$ ($k\le q$) be the hyperplanes incident to $v_{s,q'}$ (with $v_{s,q'}\in H_i^+$). Moving $v_{s,q'}$ across $H_i$ to its neighbor in $H_i^-$ does not decrease the sum, so $|\{x\in C_{s,q'} : v(x)\in H_i^-\}|\le\frac{1}{2}|C_{s,q'}|$. Put $L_{s,q'}^{(0)}:=\{x\in C_{s,q'} : d_X(\psi(x),X_{v_{s,q'}})\le 4R\}$, $L_{s,q'}^{(i)}:=\{x\in C_{s,q'} : d_X(\psi(x),X_{H_i})\le 4R\}$ ($1\le i\le k$), and $B_s:=\bigcup_{q'}(C_{s,q'}\setminus\bigcup_{i=0}^k L_{s,q'}^{(i)})$. For any $x_0\in C_{s,q'}\setminus\bigcup_{i=0}^k L_{s,q'}^{(i)}$, we have $v(x_0)\neq v_{s,q'}$, so a shortest path in $\cC^{(1)}$ from $v_{s,q'}$ to $v(x_0)$ crosses some incident hyperplane $H_{i(x_0)}$ ($v(x_0)\in H_{i(x_0)}^-$). Any $y\in C_{s,q'}\setminus\bigcup_i L_{s,q'}^{(i)}$ with $v(y)\in H_{i(x_0)}^+$ satisfies $[\psi(x_0),\psi(y)]_X\cap X_{H_{i(x_0)}}\neq\emptyset$, hence $d_W(x_0,y)>8R>4R$. Thus the entire $4R$-component of $x_0$ in $B_s$ lies inside $\{x\in C_{s,q'} : v(x)\in H_{i(x_0)}^-\}$ and has size $\le\frac{1}{2}|C_{s,q'}|$, forcing $B_K=\emptyset$. Pigeonholing over $(s,q',i\in\{0,\dots,q\})$ gives $Z=L_{s^*,q^*}^{(i^*)}$ with $\pi_W(Z)>0$ and $\pi_W(N_{2R}^W(Z)\cap W)\le(q+1)K\pi_W(Z)$, where $(q+1)K\le 2(q+1)C_{\mathrm{card}} R^\beta\le\exp(R/(\log R)^2)$ for large $R\ge R_0^{(d)}$. Then $W_{\mathrm{mid}}:=N_{3R}^W(Z)\cap W$ lies in $N_{7R}(X^*)$ for $X^*\in\cU\cup\fCube(d-1,q,\cU)$; applying the inductive $\CODH$ bound at most twice to $\pi_{X^*}\circ\psi$ completes the step with $A_d=4A_{d-1}$ and $C_2^{(d)}=2C_2^{(d-1)}+1$.

\textup{(3)} Let $\cU_{\le\sqrt{d}}$ be the class of metric spaces of diameter $\le\sqrt{d}$ (uniformly in $\CODH$). We show by induction on $d\ge 0$ that every locally finite $\CAT(0)$ cube complex $\cC$ of dimension $\le d$ and degree $\le q$ lies in $\fCube(d,q,\cU_{\le\sqrt{d}})$. For $d=0$, $\cC$ is a point. For $d\ge 1$, for each vertex $v\in\cC^{(0)}$ and each hyperplane $H$, let $\mathfrak{h}_H(v)$ be the closed geometric half-space bounded by $H$ containing $v$, and set $X_v:=D_{\cC}(v):=\bigcap_H\mathfrak{h}_H(v)$ and $X_H:=H$. Rounding coordinates in every closed cube shows $\cC=\bigcup_{v\in\cC^{(0)}} D_{\cC}(v)$. For any $q_0\in D_{\cC}(v)$ lying in an open cube $\sigma$, a vertex $u\in\overline{\sigma}^{(0)}$ minimizing $d_{\cC^{(1)}}(u,v)$ must equal $v$ (otherwise a hyperplane $H$ separating $u$ from $v$ would avoid $\sigma$, placing $\sigma\subset\cC\setminus\mathfrak{h}_H(v)$, impossible); hence $q_0$ lies within $\ell^\infty$-distance $\frac{1}{2}$ of $v$ in $\overline{\sigma}$, giving $\diam_{\cC}(D_{\cC}(v))\le\sqrt{d}$. Geodesic separation holds since $D_{\cC}(u)\subseteq\mathfrak{h}_H(u)$ and $D_{\cC}(w)\subseteq\mathfrak{h}_H(w)$, and each $H$ is a locally finite $\CAT(0)$ cube complex of dimension $\le d-1$ and degree $\le q$. Applying~\textup{(2)} concludes the proof.
\end{proof}

\begin{theorem}[All finitely generated Coxeter groups belong to $\CODH$]\label{thm:coxeter}
Let $(W,S)$ be any finitely generated Coxeter group ($|S|<\infty$) acting geometrically by cellular isometries on its Moussong $\CAT(0)$ Davis complex $\Sigma_W$ \cite{Dav08}. Then $\Sigma_W\in\CODH$; hence $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and every discrete group acting properly and cocompactly by isometries on $\Sigma_W$ satisfies the reduced Baum--Connes conjecture.
\end{theorem}

\begin{proof}
Let $K_0\subset\Sigma_W$ be the compact fundamental chamber ($\Delta_0:=\diam(K_0)$), and orient every reflection wall $H_r=\Fix_{\Sigma_W}(r)$ globally so that $K_0\subset H_r^+$. Let $\cF_W$ be the family of all nonempty wall intersections $F=\bigcap_{H\in\cA} H$, explicitly including the empty intersection $F=\Sigma_W$. For $F\in\cF_W$, set $\cW_F:=\{H_r : F\subseteq H_r\}$ and $W_F:=\langle r : H_r\in\cW_F\rangle\le W$. Choose any point $x\in F$; every generating reflection of $W_F$ fixes $x$, so $W_F\le\Stab_W(x)$ is finite by properness of $W\curvearrowright\Sigma_W$, and by the stabilizer description of the Davis complex \cite{Dav08} every finite subgroup of $W$ is conjugate into a finite parabolic subgroup $W_T$ ($T\subseteq S$), giving $1\le |W_F|\le M_W:=\max\{|W_T| : T\subseteq S,\;|W_T|<\infty\}<\infty$. Put $d_W:=\lfloor\log_2 M_W\rfloor+1$ and $\kappa(F):=\lfloor\log_2(M_W/|W_F|)\rfloor+1\in\{1,\dots,d_W\}$. We prove by induction on $m=1,\dots,d_W$ that $\cF_W^{(m)}:=\{F\in\cF_W : \kappa(F)\le m\}$ belongs uniformly to $\CODH$ with constants $(C_2^{(m)},D_m,R_0^{(m)})$ depending only on $(W,S,m,\beta,C_1,C_{\mathrm{card}})$.

Put $\cH_F:=\bigcap_{H\in\cW_F} H^+$ ($\cH_{\Sigma_W}:=\Sigma_W$). Every $y\in F$ lies in some chamber $uK_0$; choosing $u_{\min}$ of minimal word length $\ell_S$ in the coset $W_F u$ gives $y\in u_{\min} K_0\subset\cH_F$. Fix $F\in\cF_W$ with $\kappa(F)=m$, set $D_1:=1$, $C_2^{(1)}:=1$, and $D_m:=4D_{m-1}$, $C_2^{(m)}:=2C_2^{(m-1)}+1$ ($m\ge 2$), and given finite nonempty $(W_*,d_{W_*})$, $1$-Lipschitz $\psi:W_*\to F$, and nonnegative $T$ (with Perron measure $\pi_{W_*}$), assign each $x\in W_*$ an element $u(x)\in W$ with $\psi(x)\in u(x)K_0\subset\cH_F$. For any $w\in W$ and panel wall $H_i(w):=wH_{s_i}$ separating $wK_0$ from $ws_i K_0$ ($s_i\in S$), write $H_i^{\mathrm{in}}(w)\supset wK_0$ and $H_i^{\mathrm{out}}(w)\supset ws_i K_0$ (abbreviating $H_i:=H_i(w_{s,q})$ once $w_{s,q}$ is fixed). Run $K:=\lceil\log_2|W_*|\rceil+1$ stages ($B_0:=W_*$): on each $4R$-component $C_{s,q}$ of $B_{s-1}$, pick $w_{s,q}$ minimizing $E(w):=\sum_{x\in C_{s,q}}\ell_S(w^{-1}u(x))$ subject to $wK_0\subset\cH_F$, and set $I_{\mathrm{act}}:=\{i : H_i\notin\cW_F\}$. For every $i\in I_{\mathrm{act}}$, the unique wall separating $w_{s,q}K_0$ from $w_{s,q}s_i K_0$ is $H_i\notin\cW_F$, so $w_{s,q}s_i K_0\subset\cH_F$; hence $E(w_{s,q}s_i)\ge E(w_{s,q})$ yields $|\{x\in C_{s,q} : u(x)K_0\subset H_i^{\mathrm{out}}(w_{s,q})\}|\le\frac{1}{2}|C_{s,q}|$. Whenever this set is nonempty, we must have $F\cap H_i\neq\emptyset$ (otherwise either $F\subset\intr(H_i^{\mathrm{in}})$, contradicting $\psi(x)\in F\cap u(x)K_0\subset H_i^{\mathrm{out}}$, or $F\subset\intr(H_i^{\mathrm{out}})$, contradicting size $\le\frac{1}{2}|C_{s,q}|$), and $r_{H_i}\notin W_F$ gives $|W_{F\cap H_i}|\ge 2|W_F|$, hence $\kappa(F\cap H_i)\le m-1$.

\emph{Base case $m=1$.} Since $|W_F|>M_W/2$, no $i\in I_{\mathrm{act}}$ can have $F\cap H_i\neq\emptyset$, so $u(x)=w_{1,q}$ for all $x\in C_{1,q}$ ($B_1=\emptyset$). Picking any component $C_{1,q^*}$ with $\pi_{W_*}(C_{1,q^*})>0$, its $2R$-neighborhood meets no other component, so $W':=N_{3R}^{W_*}(C_{1,q^*})\cap W_*$ has zero norm loss and $\diam_{\Sigma_W}(\psi(W'))\le\Delta_0+6R\le\frac{\Delta}{3}$ for $R\ge R_0^{(1)}(W,S)$.

\emph{Inductive step ($m\ge 2$).} Put $L_{s,q}^{(0)}:=\{x\in C_{s,q} : u(x)=w_{s,q}\}$, $L_{s,q}^{(i)}:=\{x\in C_{s,q} : d_{\Sigma_W}(\psi(x),F\cap H_i)\le 4R\}$ ($i\in I_{\mathrm{act}}$, $F\cap H_i\neq\emptyset$), $L_{s,q}:=L_{s,q}^{(0)}\cup\bigcup_i L_{s,q}^{(i)}$, and $B_s:=\bigcup_q(C_{s,q}\setminus L_{s,q})$. For any $x_0\in C_{s,q}\setminus L_{s,q}$, a minimal gallery from $w_{s,q}K_0$ to $u(x_0)K_0$ lies in $\cH_F$ and crosses a first panel wall $H_{i(x_0)}$ of $w_{s,q}K_0$ ($i(x_0)\in I_{\mathrm{act}}$, $F\cap H_{i(x_0)}\neq\emptyset$, $u(x_0)K_0\subset H_{i(x_0)}^{\mathrm{out}}(w_{s,q})$). Any $y\in C_{s,q}\setminus L_{s,q}$ with $u(y)K_0\subset H_{i(x_0)}^{\mathrm{in}}(w_{s,q})$ has $[\psi(x_0),\psi(y)]\subset F$ meeting $F\cap H_{i(x_0)}$, so $d_{W_*}(x_0,y)>8R>4R$. Hence the entire $4R$-component of $x_0$ in $B_s$ lies inside $\{x\in C_{s,q} : u(x)K_0\subset H_{i(x_0)}^{\mathrm{out}}(w_{s,q})\}$ of size $\le\frac{1}{2}|C_{s,q}|$, forcing $B_K=\emptyset$. Pigeonholing over $(s,q,i\in\{0,\dots,|S|\})$ gives $Z=L_{s^*,q^*}^{(i^*)}$ with $\pi_{W_*}(Z)>0$ and $\pi_{W_*}(N_{2R}^{W_*}(Z)\cap W_*)\le(|S|+1)K\pi_{W_*}(Z)$, where $(|S|+1)K\le 2(|S|+1)C_{\mathrm{card}} R^\beta\le\exp(R/(\log R)^2)$ for large $R$. Then $W_{\mathrm{mid}}:=N_{3R}^{W_*}(Z)\cap W_*$ either has $\diam_{\Sigma_W}(\psi(W_{\mathrm{mid}}))\le\Delta_0+6R\le\frac{\Delta}{3}$ ($i^*=0$) or lies in $N_{7R}(F\cap H_{i^*})$ ($i^*\ge 1$), finishing by applying the uniform level-$(m-1)$ $\CODH$ bound at most twice to $\pi_{F\cap H_{i^*}}\circ\psi$ with $D_m=4D_{m-1}$ and $C_2^{(m)}=2C_2^{(m-1)}+1$. Setting $m=d_W$ and $F=\Sigma_W$ proves $\Sigma_W\in\CODH$, and Theorem~\ref{thm:reduction} finishes the proof.
\end{proof}

\section{Two-Dimensional Piecewise-Euclidean \texorpdfstring{$\CAT(0)$}{CAT(0)} Polygonal Complexes}

\begin{definition}[Finite flat-edge holonomy and canonical direction family]\label{def:2d-holonomy}
Let $X$ be a locally finite piecewise-Euclidean $2$-dimensional $\CAT(0)$ polygonal complex admitting a proper cocompact cellular isometric action of a discrete group $\Gamma$, in which case we call $X$ \emph{cellularly cocompact} (so $X$ has finitely many $\Gamma$-orbits of $0$-, $1$-, and $2$-cells, and each closed $2$-cell $P\in X^{(2)}$ is isometrically embedded as a convex Euclidean polygon). For every pair of distinct closed $2$-cells $P,P'\in X^{(2)}$ sharing a closed $1$-cell $e$, let $\tau_{P,P',e}:\Aff(P)\to\Aff(P')$ be the unique Euclidean unfolding isometry fixing $e$ pointwise and mapping $P,P'$ to opposite sides of $e$, with orthogonal derivative $d\tau_{P,P',e}:TP\to TP'$.

We say $X$ has \emph{finite flat-edge holonomy} if the minimal family of subsets $\{\cA_{\mathrm{flat}}(P)\subset S^1(TP)\}_{P\in X^{(2)}}$ generated from all oriented boundary $1$-cell directions $\{\pm\vec{e} : e\subset\partial P\}$ under all unfolding transitions $d\tau_{P,P',e}$ is finite for every $P\in X^{(2)}$. By construction, $\{\cA_{\mathrm{flat}}(P)\}_{P\in X^{(2)}}$ is $\Gamma$-equivariant, antipodally symmetric ($-\cA_{\mathrm{flat}}(P)=\cA_{\mathrm{flat}}(P)$), satisfies $d\tau_{P,P',e}(\cA_{\mathrm{flat}}(P))=\cA_{\mathrm{flat}}(P')$ across every shared $1$-cell $e$, and contains $\pm\vec{e}$ for every $e\subset\partial P$. (In particular, finite flat-edge holonomy holds whenever all corner angles of all $2$-cells of $X$ are rational multiples of $\pi$.)

Define the uniform constants depending only on the finitely many $\Gamma$-orbits of cells of $X$:
\begin{itemize}[leftmargin=*]
\item $\alpha_{\mathrm{link}}=\alpha_{\mathrm{link}}(X):=\min\bigl(\{1\}\cup\{\len(\gamma)-2\pi : v\in X^{(0)},\;\gamma\text{ closed local geodesic in }\Sigma_v X,\;\len(\gamma)>2\pi\}\bigr)\in(0,1]$;
\item $\theta_{\min}=\theta_{\min}(X)>0$: minimum interior corner angle of all $2$-cells of $X$;
\item $\delta_0=\delta_0(X)\in(0,\theta_{\min}(X)]$: minimum angular separation between distinct unit vectors in $\cA_{\mathrm{flat}}(P)$ over all $P\in X^{(2)}$;
\item $M_{\mathrm{deg}}=M_{\mathrm{deg}}(X)<\infty$: maximum number of closed $2$-cells incident to any point of $X$.
\end{itemize}
For each $q\in X$, define $\cA_{\mathrm{flat}}(q)\subset\Sigma_q X$ to be the union of $\bigcup_{P\ni q}(\cA_{\mathrm{flat}}(P)\cap\Sigma_q P)$ together with all incident $1$-cell directions at $q$ (covering non-pure pendant $1$-cells as well). Since every vertex of the $1$-dimensional $\CAT(1)$ metric graph $\Sigma_q X$ is a $1$-cell direction and hence belongs to $\cA_{\mathrm{flat}}(q)$, any two distinct points $\theta_1,\theta_2\in\cA_{\mathrm{flat}}(q)$ satisfy
\[
  d_{\Sigma_q X}(\theta_1,\theta_2)\;\ge\;\delta_0(X).
\]
(If $\theta_1,\theta_2$ lie in the same edge $\Sigma_q P$, their distance is $\ge\delta_0(X)$; otherwise any connecting path passes through a link vertex in $\cA_{\mathrm{flat}}(q)$ and has length $\ge\min(\delta_0(X),\theta_{\min}(X))=\delta_0(X)$.)
\end{definition}

\begin{lemma}[Reduced combinatorial disk, flat interior, and total boundary concavity]\label{lem:2d-disk}
Let $X$ be a locally finite cocompact piecewise-Euclidean $2$-dimensional $\CAT(0)$ polygonal complex, and let $\sigma_1,\sigma_2:[0,H]\to X$ be unit-speed geodesic segments with $d_X(\sigma_1(t),\sigma_2(t))\le M$ for all $t\in[0,H]$ ($M>0$). Set
\[
  L_{\min}(M)\;:=\;\max\!\left(\frac{8M}{\alpha_{\mathrm{link}}(X)},\;16M\right),
\]
and assume $L_1\ge L_{\min}(M)$ in both parts below.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{Disjoint quadrilateral case.} Suppose $\sigma_1([0,H])\cap\sigma_2([0,H])=\emptyset$ and $H>3L_1$. Trim $[\sigma_1(0),\sigma_2(0)]$ and $[\sigma_1(H),\sigma_2(H)]$ to their last intersections with $\sigma_1$ and first intersections with $\sigma_2$ to form a simple closed geodesic quadrilateral $\Gamma_Q$ with long sides $\sigma_1([a_0,b_0]),\sigma_2([a'_0,b'_0])$ ($a_0,a'_0\le M$; $b_0,b'_0\ge H-M$) and short ends $E_{\mathrm{bot}},E_{\mathrm{top}}$ of length $\le M$. Then there exists a finite reduced piecewise-Euclidean combinatorial closed $2$-disk $\varphi:(Q,d_Q)\to X$ filling $\Gamma_Q$ (intrinsically $\CAT(0)$, mapping each closed $2$-cell of $Q$ isometrically onto a convex Euclidean subpolygon of a $2$-cell of $X$, non-folding at interior edges, and mapping $\partial Q$ bijectively onto $\Gamma_Q$) such that, letting $E_1\subset[\sigma_1(L_1),\sigma_2(L_1)]_Q$ and $E_2\subset[\sigma_1(H-L_1),\sigma_2(H-L_1)]_Q$ be trimmed to their last intersections with $\sigma_1$ and first intersections with $\sigma_2$, the arcs $E_1,E_2$ partition $Q$ into three closed topological $2$-disks $Q_{\mathrm{bot}},Q^{(1)},Q_{\mathrm{top}}$ in order, and on $Q^{(1)}$:
\begin{itemize}[leftmargin=*]
\item[\textup{(a)}] every interior vertex $q\in\intr(Q^{(1)})$ has cone angle exactly $2\pi$ (locally flat Euclidean interior);
\item[\textup{(b)}] the sum of all boundary concavity excesses $\beta_b:=\theta_{Q^{(1)}}(b)-\pi\ge 0$ over all non-corner boundary vertices $b\in\partial Q^{(1)}$ satisfies $\sum_b\beta_b\le\frac{4M}{L_1-6M}$.
\end{itemize}
\item \textbf{Triangle case.} Suppose instead that $\sigma_1(H)=\sigma_2(H)=:w$ is the unique intersection point of $\sigma_1([0,H])$ and $\sigma_2([0,H])$, and $H>2L_1$. Trim $[\sigma_1(0),\sigma_2(0)]$ to form a simple closed geodesic triangle $\Gamma_T$ with apex $w$ and base $E_{\mathrm{bot}}$ of length $\le M$. Then there exists a finite reduced piecewise-Euclidean combinatorial $\CAT(0)$ closed $2$-disk $\varphi:(T,d_T)\to X$ filling $\Gamma_T$ such that the trimmed crosscut $E_1\subset[\sigma_1(L_1),\sigma_2(L_1)]_T$ splits off a closed sub-triangle $T^{(1)}\subset T$ containing $w$ on which every interior vertex has cone angle exactly $2\pi$ and total boundary concavity along $\partial T^{(1)}\setminus\{w,x_1,x_2\}$ satisfies $\sum_b\beta_b\le\frac{2M}{L_1-6M}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove~\textup{(1)}; the proof of~\textup{(2)} is identical omitting $E_{\mathrm{top}}$.

\emph{Step 1 (Construction of the reduced combinatorial $\CAT(0)$ disk).} Since $\Gamma_Q$ is a finite union of geodesic segments in the locally finite $2$-complex $X$, it meets each closed $2$-cell $P$ of $X$ in finitely many straight line segments. Subdividing each $2$-cell of $X$ met by $\Gamma_Q$ along these finitely many straight chords (extending any segment terminating in the interior of a $2$-cell to a complete chord or compatibly triangulating) yields a locally finite piecewise-Euclidean $2$-complex $X'$ isometric to $X$ with convex Euclidean $2$-cells and $\Gamma_Q\subset(X')^{(1)}$. Subdividing $2$-cells leaves $\Sigma_v X$ unchanged at every original vertex $v\in X^{(0)}$, while every newly introduced vertex $v'\in(X')^{(0)}\setminus X^{(0)}$ lies in an open $2$-cell or open $1$-cell of $X$ (where $\Sigma_{v'}X'$ is a circle of length $2\pi$ or a suspension of length-$\pi$ arcs, whose closed local geodesics have length $2\pi k$, $k\ge 1$); hence $\alpha_{\mathrm{link}}(X')=\alpha_{\mathrm{link}}(X)$.

Because $X'$ is $\CAT(0)$ (hence simply connected) and $\Gamma_Q\subset(X')^{(1)}$ is a closed combinatorial edge-loop, van Kampen's lemma provides a finite planar combinatorial disk diagram $\varphi:Q\to X'$ with boundary $\Gamma_Q$ mapping each closed $2$-cell of $Q$ isometrically onto a closed $2$-cell of $X'$. Choose $\varphi:Q\to X'$ minimizing the number of $2$-cells. Since $\Gamma_Q$ is a Jordan curve and $\varphi|_{\partial Q}$ maps the boundary walk bijectively onto $\Gamma_Q$, no point of $Q$ repeats on the boundary walk, so $Q$ is an embedded closed topological $2$-disk $\overline{\D}^2$. If two $2$-cells of $Q$ sharing an interior edge folded onto the same $2$-cell of $X'$ on the same side of that edge, deleting this cancellable pair and re-gluing along their complementary boundaries would reduce the $2$-cell count by two, contradicting minimality. Hence at every interior vertex $q\in\intr(Q)$, $\Sigma_q Q\to\Sigma_{\varphi(q)}X'$ is a closed local geodesic in the $\CAT(1)$ graph $\Sigma_{\varphi(q)}X'$, forcing $\ang_Q(q)\in\{2\pi\}\cup[2\pi+\alpha_{\mathrm{link}}(X),\infty)$. Endowing $Q$ with the pullback length metric $d_Q$, every interior vertex has link length $\ge 2\pi$ and every boundary vertex has link a single interval; by Gromov's Link Condition \cite[Theorem~II.5.2]{BH99}, $(Q,d_Q)$ is $\CAT(0)$ and $\varphi:(Q,d_Q)\to X$ is $1$-Lipschitz and length-preserving on every cell, so all four sides of $\partial Q$ are $Q$-geodesics.

\emph{Step 2 (Crosscut separation).} Parametrizing $\sigma_1([a_0,b_0])$ and $\sigma_2([a'_0,b'_0])$ proportionally on $[0,1]$, $\CAT(0)$ convexity of $d_Q$ gives $d_Q(\sigma_1(t),\sigma_2(t'))\le M$ at proportional times, and $|t-t'|\le M$ (as $|a_0-a'_0|,|b_0-b'_0|\le M$), whence $d_Q(\sigma_1(t),\sigma_2(t))\le 2M$ for all $t\in[a_0,b_0]\cap[a'_0,b'_0]$. Thus $\len(E_1),\len(E_2)\le 2M$, and trimming $E_1$ to its last intersection $x_1=\sigma_1(t_1)$ with $\sigma_1$ and first intersection $x_2=\sigma_2(t_2)$ with $\sigma_2$ shifts endpoints by at most $2M$ ($|t_1-L_1|,|t_2-L_1|\le 2M$, and similarly $|t_3-(H-L_1)|,|t_4-(H-L_1)|\le 2M$ for $E_2$). Since $H>3L_1$ and $L_1\ge 16M$, we have $d_Q(E_1,E_{\mathrm{bot}})\ge L_1-4M>0$, $d_Q(E_2,E_{\mathrm{top}})\ge L_1-4M>0$, and $d_Q(E_1,E_2)\ge(H-2L_1)-4M>L_1-4M>0$. By the Jordan Curve Theorem on $Q$, the disjoint simple crosscuts $E_1,E_2$ partition $Q$ into three closed topological $2$-disks $Q_{\mathrm{bot}},Q^{(1)},Q_{\mathrm{top}}$ in order, and every $q\in Q^{(1)}$ satisfies $d_Q(q,E_{\mathrm{bot}})\ge L_1-6M$ and $d_Q(q,E_{\mathrm{top}})\ge L_1-6M$.

\emph{Step 3 (Corner bounds and 2D Gauss--Bonnet).} Let $a_1,a_2$ be the endpoints of $E_{\mathrm{bot}}$, let $\theta_1,\theta_2\ge 0$ be the interior angles of $Q^{(1)}$ at $x_1,x_2$, and let $\theta_1^-,\theta_2^-\ge 0$ be the interior angles of $Q_{\mathrm{bot}}$ at $x_1,x_2$. Since $\sigma_1,\sigma_2$ are $Q$-geodesics, $\theta_i+\theta_i^-=\theta_Q(x_i)\ge\pi$ ($i=1,2$). Setting $\tilde{\theta}_i^-:=\min(\pi,\theta_i^-)$ (the Alexandrov angles $\angle_{x_1}^Q(a_1,x_2)$ and $\angle_{x_2}^Q(a_2,x_1)$ in $Q$), we still have $\theta_i+\tilde{\theta}_i^-\ge\pi$ ($i=1,2$). Along the $Q$-geodesic diagonal $[x_1,a_2]_Q$:
\begin{itemize}[leftmargin=*]
\item in $\triangle_Q(x_1,x_2,a_2)$, $\CAT(0)$ angle comparison gives $\angle_{x_1}^Q(a_2,x_2)+\angle_{x_2}^Q(a_2,x_1)\le\pi$ (including the degenerate case $x_2\in[x_1,a_2]_Q$, where the sum is $0+\pi=\pi$);
\item in $\triangle_Q(x_1,a_1,a_2)$, $d_Q(a_1,a_2)\le M$ and $d_Q(x_1,a_1),d_Q(x_1,a_2)\ge L_1-6M$, so $\angle_{x_1}^Q(a_1,a_2)\le\tilde{\angle}_{x_1}(a_1,a_2)\le\frac{2M}{L_1-6M}$.
\end{itemize}
By the triangle inequality for Alexandrov angles at $x_1$,
\[
  \tilde{\theta}_1^-+\tilde{\theta}_2^-
  \;=\;\angle_{x_1}^Q(a_1,x_2)+\angle_{x_2}^Q(a_2,x_1)
  \;\le\;\angle_{x_1}^Q(a_1,a_2)+\angle_{x_1}^Q(a_2,x_2)+\angle_{x_2}^Q(a_2,x_1)
  \;\le\;\pi+\frac{2M}{L_1-6M},
\]
so $\theta_1+\theta_2\ge 2\pi-(\tilde{\theta}_1^-+\tilde{\theta}_2^-)\ge\pi-\frac{2M}{L_1-6M}$. Symmetrically, the top corner angles $\theta_3,\theta_4$ of $Q^{(1)}$ satisfy $\theta_3+\theta_4\ge\pi-\frac{2M}{L_1-6M}$. By the exact $2$-dimensional Gauss--Bonnet formula for the piecewise-Euclidean closed $2$-disk $Q^{(1)}$,
\[
  \sum_{q\in\intr(Q^{(1)})}\bigl(\ang_Q(q)-2\pi\bigr)+\sum_{b\in\partial Q^{(1)}\setminus\{x_1,x_2,x_3,x_4\}}\beta_b
  \;=\; 2\pi-(\theta_1+\theta_2+\theta_3+\theta_4)
  \;\le\; \frac{4M}{L_1-6M}.
\]
Since $L_1\ge L_{\min}(M)=\max(\frac{8M}{\alpha_{\mathrm{link}}},16M)$, we have $\frac{4M}{L_1-6M}\le\frac{6.4M}{L_1}<\alpha_{\mathrm{link}}(X)$. Because every positive interior excess $\ang_Q(q)-2\pi$ is at least $\alpha_{\mathrm{link}}(X)$, every interior vertex $q\in\intr(Q^{(1)})$ has $\ang_Q(q)=2\pi$, and $\sum_b\beta_b\le\frac{4M}{L_1-6M}$. (In Case~\textup{(2)}, exact Gauss--Bonnet on $T^{(1)}$ gives $\sum_q(\ang_T(q)-2\pi)+\sum_b\beta_b=\pi-(\theta_1+\theta_2+\theta_w)\le\pi-(\theta_1+\theta_2)\le\frac{2M}{L_1-6M}<\alpha_{\mathrm{link}}(X)$.)
\end{proof}

\begin{lemma}[$\CAT(1)$ suspension angle lemma]\label{lem:cat1-susp}
Let $\Sigma$ be a $1$-dimensional $\CAT(1)$ metric graph (every embedded cycle has length $\ge 2\pi$), with $W,V_1,V_2\in\Sigma$ satisfying $d_\Sigma(W,V_1)\ge\pi$, $d_\Sigma(W,V_2)\ge\pi$, and $d_\Sigma(V_1,V_2)=\epsilon<\frac{\pi}{4}$. Let $\gamma_1,\gamma_2$ be length-$\pi$ geodesics in $\Sigma$ from $W$ to $V_1,V_2$ with midpoints $\xi_1=\gamma_1(\pi/2)$ and $\xi_2=\gamma_2(\pi/2)$. If $\xi_1\neq\xi_2$, then $d_\Sigma(\xi_1,\xi_2)\ge\pi-\epsilon$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $0<d:=d_\Sigma(\xi_1,\xi_2)<\pi-\epsilon$. The closed walk $\gamma_1([0,\pi/2])\cup[\xi_1,\xi_2]\cup\gamma_2([0,\pi/2])^{-1}$ has length $\pi+d<2\pi$, so it contains no embedded cycle and is a tree. Since $d_\Sigma(W,\xi_1)=d_\Sigma(W,\xi_2)=\frac{\pi}{2}$ and $\xi_1\neq\xi_2$, the unique branch point $c$ where $\gamma_1([0,\pi/2])$ and $\gamma_2([0,\pi/2])$ separate is the exact midpoint of $[\xi_1,\xi_2]$ (at distance $\frac{d}{2}>0$ from $\xi_1,\xi_2$), and $[c,\xi_1]\subset\gamma_1$ and $[c,\xi_2]\subset\gamma_2$ leave $c$ in distinct directions. Hence the geodesics $\eta_1:=[c,\xi_1]\cup\gamma_1([\pi/2,\pi])$ and $\eta_2:=[c,\xi_2]\cup\gamma_2([\pi/2,\pi])$ each have length $\frac{\pi+d}{2}$ and leave $c$ in distinct directions. Together with $[V_1,V_2]$, the closed walk $\eta_1\cup[V_1,V_2]\cup\eta_2^{-1}$ has length $\pi+d+\epsilon<2\pi$, so it is also a tree; hence the unique simple path between $V_1$ and $V_2$ in this tree is $\eta_1^{-1}\cup\eta_2$, yielding $d_\Sigma(V_1,V_2)=\pi+d>\epsilon$, a contradiction.
\end{proof}

\begin{lemma}[Quantitative planar strip development]\label{lem:strip-dev}
Let $(Q^{(1)},d_Q)$ be a flat-interior piecewise-Euclidean $\CAT(0)$ closed topological $2$-disk bounded by two $Q$-geodesics $\alpha_-:[0,L_-]\to Q^{(1)}$ and $\alpha_+:[0,L_+]\to Q^{(1)}$ and two short $Q$-geodesics $E_1,E_2$ of length $\le 2M$, such that $d_Q(\alpha_-(t),\alpha_+(t))\le 2M_{\mathrm{eq}}$ for all $t\in[0,\min(L_-,L_+)]$ (with $M_{\mathrm{eq}}\ge M>0$, $L_-,L_+\ge L_{\mathrm{len}}\ge 400M_{\mathrm{eq}}$, $|L_--L_+|\le 2M_{\mathrm{eq}}$), and total boundary concavity $\sum_b\beta_b\le\eta_0\le 0.01$. Fix any regular (non-vertex) interior parameter $t_0\in[10M_{\mathrm{eq}},L_--10M_{\mathrm{eq}}]$ of $\alpha_-$, and let $\dev:Q^{(1)}\to\R^2$ be the unique Euclidean developing map (local isometry on $\intr(Q^{(1)})$, isometry on every closed $2$-cell) normalized so that $\dev(\alpha_-(t_0))=(0,0)$, the tangent of $\dev(\alpha_-)$ on a neighborhood of $t_0$ is $(+1,0)$, and $\intr(Q^{(1)})$ lies in $\{y>0\}$ near $(0,0)$. Let $[x_-,x_+]$ be the actual horizontal projection of $\dev(\alpha_-([0,L_-]))$, and set $a_{\mathrm{dev}}:=x_-+4M_{\mathrm{eq}}$ and $b_{\mathrm{dev}}:=x_+-4M_{\mathrm{eq}}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item $x_-\le -t_0\cos\eta_0$ and $x_+\ge(L_--t_0)\cos\eta_0$; moreover, $\dev\circ\alpha_-$ is a concave piecewise-linear graph $y=f_-(x)$ on $[x_-,x_+]$ with $f_-(0)=0$, $f'_-(0)=0$, $f_-(x)\le 0$ on $[x_-,x_+]$, and $f'_-(x)\in[-\tan\eta_0,\tan\eta_0]\subset[-0.02,0.02]$ ($f'_-(x)\ge 0$ for $x<0$, $f'_-(x)\le 0$ for $x>0$);
\item $\dev\circ\alpha_+$ is a convex piecewise-linear graph $y=f_+(x)$ over $[a_{\mathrm{dev}},b_{\mathrm{dev}}]$ with
\[
  |f'_+(x)|\;\le\;\frac{6M_{\mathrm{eq}}}{L_{\mathrm{len}}}+3\eta_0\;\le\;0.05;
\]
\item the restriction of $\dev$ to $Q^{(2)}:=\dev^{-1}([a_{\mathrm{dev}},b_{\mathrm{dev}}]\times\R)\subset Q^{(1)}$ is a global bijection onto the closed planar strip $D:=\{(x,y)\in\R^2 : x\in[a_{\mathrm{dev}},b_{\mathrm{dev}}],\; f_-(x)\le y\le f_+(x)\}$, satisfying $0<f_+(x)-f_-(x)\le 4M_{\mathrm{eq}}$ everywhere on $[a_{\mathrm{dev}},b_{\mathrm{dev}}]$, and for all $q_1,q_2\in Q^{(2)}$,
\[
  \|\dev(q_1)-\dev(q_2)\|_{\R^2}\;\le\; d_Q(q_1,q_2)\;\le\; 1.06\|\dev(q_1)-\dev(q_2)\|_{\R^2}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Since $Q^{(1)}$ is simply connected and locally flat on $\intr(Q^{(1)})$, $\dev:Q^{(1)}\to\R^2$ is well-defined and $1$-Lipschitz from $(Q^{(1)},d_Q)$ to $\R^2$.

\textup{(1)} Since $t_0$ is regular, $\dev\circ\alpha_-$ is horizontal near $t_0$, and every boundary turn of $\alpha_-$ is clockwise (downward) with total turn $\le\eta_0\le 0.01$. Hence its tangent angle lies in $[0,\eta_0]$ for $t<t_0$ and in $[-\eta_0,0]$ for $t>t_0$, giving $x_-\le -t_0\cos\eta_0$, $x_+\ge(L_--t_0)\cos\eta_0$, concavity of $f_-$, $f_-(0)=f'_-(0)=0$, $f_-(x)\le 0$, and $f'_-(x)\in[-\tan\eta_0,\tan\eta_0]$.

\textup{(2)} Along $\alpha_+$, every turn is upward with total turn $\le\eta_0$. Since $\|\dev(\alpha_+(t))-\dev(\alpha_-(t))\|\le 2M_{\mathrm{eq}}$ at $t=0$ and $t=L_{\min}:=\min(L_-,L_+)\ge L_{\mathrm{len}}$, the chord $\dev(\alpha_+(L_{\min}))-\dev(\alpha_+(0))$ differs in angle from $\dev(\alpha_-(L_{\min}))-\dev(\alpha_-(0))$ (which lies in $[-\eta_0,\eta_0]$) by at most $\arcsin(\frac{4M_{\mathrm{eq}}}{L_{\mathrm{len}}\cos\eta_0})\le\frac{5M_{\mathrm{eq}}}{L_{\mathrm{len}}}$ (as $\frac{4M_{\mathrm{eq}}}{L_{\mathrm{len}}\cos\eta_0}\le 0.011$). Adding the total turn $\le\eta_0$ of $\alpha_+$, the tangent angle of $\dev\circ\alpha_+$ lies in $[-\psi_+,\psi_+]$ where $\psi_+:=\frac{5M_{\mathrm{eq}}}{L_{\mathrm{len}}}+2\eta_0\le 0.035$. Using $|\tan\psi|\le 1.2|\psi|$ for $|\psi|\le 0.04$ gives $|f'_+(x)|\le\frac{6M_{\mathrm{eq}}}{L_{\mathrm{len}}}+2.4\eta_0\le\frac{6M_{\mathrm{eq}}}{L_{\mathrm{len}}}+3\eta_0\le 0.05$. Since $\len(E_1),\len(E_2)\le 2M\le 2M_{\mathrm{eq}}$, we have $\dev(E_1)\subset\{x\le x_-+2M_{\mathrm{eq}}\}$, $\dev(E_2)\subset\{x\ge x_+-2M_{\mathrm{eq}}\}$, and the endpoints of $\dev\circ\alpha_+$ lie in $\{x\le x_-+2M_{\mathrm{eq}}\}$ and $\{x\ge x_+-2M_{\mathrm{eq}}\}$ (as $|L_--L_+|\le 2M_{\mathrm{eq}}$); hence $f_+$ is defined on all of $[a_{\mathrm{dev}},b_{\mathrm{dev}}]$.

\textup{(3)} For each $x\in[a_{\mathrm{dev}},b_{\mathrm{dev}}]$, shoot the vertical unit-speed $Q$-geodesic $\gamma_x$ from $(x,f_-(x))\in\alpha_-$ in developed direction $(0,+1)$ (strictly into $\intr(Q^{(1)})$ since $|f'_-|\le 0.02$). It cannot re-hit $\alpha_-$ (uniqueness of $Q$-geodesics) or hit $E_1,E_2$ (outside $[a_{\mathrm{dev}},b_{\mathrm{dev}}]$), so it hits $\alpha_+$ at $(x,f_+(x))$ with $f_+(x)>f_-(x)$. Shooting downward $(0,-1)$ from any $q\in Q^{(2)}$ hits $\alpha_-$ at a unique $x\in[a_{\mathrm{dev}},b_{\mathrm{dev}}]$, proving $\dev:Q^{(2)}\to D$ is a bijection. If $(x,f_-(x))=\dev(\alpha_-(t))$, then $\dev(\alpha_+(t))=(x',f_+(x'))$ satisfies $|x'-x|\le 2M_{\mathrm{eq}}$ and $|f_+(x')-f_-(x)|\le 2M_{\mathrm{eq}}$, so $f_+(x)-f_-(x)\le 2M_{\mathrm{eq}}+0.05(2M_{\mathrm{eq}})<4M_{\mathrm{eq}}$. Finally, for $q_1=(x_1,y_1),q_2=(x_2,y_2)\in D$: if $x_1=x_2$, the vertical segment $[q_1,q_2]\subset D$ has length $\|q_2-q_1\|$; if $x_1<x_2$, clamping the straight line $y_{\mathrm{lin}}(x)$ between $q_1,q_2$ to $[f_-(x),f_+(x)]$ stays in $D$ and has length $\le\int_{x_1}^{x_2}\sqrt{1+\max(|y'_{\mathrm{lin}}(x)|,0.05)^2}\,dx\le\|q_2-q_1\|+0.05|x_2-x_1|\le 1.06\|q_2-q_1\|$.
\end{proof}

\begin{proposition}[Radial-direction quantization for $B_m(Y;p)$]\label{prop:2d-quant}
Let $X$ be a locally finite cocompact piecewise-Euclidean $2$-dimensional $\CAT(0)$ polygonal complex with finite flat-edge holonomy. There exist constants $C_*=C_*(X)\ge 1$ and $R_0=R_0(X)\ge 16$ such that for all $R\ge R_0$, every $\Delta\in[D(R)R, C_1 R^\beta]$, every $p\in X$, every radial band $A_m$ ($L_m\ge\frac{\Delta}{10}$, $u_m=L_m-0.08\Delta$), every $v\in B_m(Y;p)$, every $w\in B_X(v,4R)$, and every $t\in[u_1,L_1]:=[u_m+0.015\Delta,L_m-0.02\Delta]$, the point $q:=\Pi^p_t(w)$ satisfies
\[
  d_{\Sigma_q X}\bigl(W(q),\cA_{\mathrm{flat}}(q)\bigr)\;\le\;\frac{C_* R}{\Delta}
  \qquad\text{and}\qquad
  d_{\Sigma_q X}\bigl(V(q;w),\cA_{\mathrm{flat}}(q)\bigr)\;\le\;\frac{C_* R}{\Delta},
\]
where $W(q):=\dir_q(p)$ and $V(q;w):=\dir_q(w)$.
\end{proposition}

\begin{proof}
Fix $v\in B_m(Y;p)$. Choose a maximal $\varepsilon R$-separated subset of $\Pi^p_{u_m}(B_X(v,4R)\cap Y)$ and one preimage per point to obtain $Y_0\subset B_X(v,4R)\cap Y$ with $|Y_0|>M_0(R)$ whose projections to $S_X(p,u_m)$ are pairwise $\varepsilon R$-separated. Any two distinct $y,y'\in Y_0$ have disjoint radial segments on $[u_m,L_m-4R]$ with separation $\ge\varepsilon R$ everywhere on $[u_m,L_m-4R]$.

\emph{Step 1 (Dyadic pigeonhole at $u_{\mathrm{pig}}:=u_m+0.02\Delta$).} Set $h_{\mathrm{pig}}:=0.055\Delta$. The set $\Pi^p_{u_{\mathrm{pig}}}(Y_0)$ has $|Y_0|>M_0(R)$ pairwise $\varepsilon R$-separated points inside a ball of radius $4R$. Iterating radius-halving $J:=\lceil\log_2(8/\varepsilon)\rceil+1=O(\log\log R)$ times reaches terminal radius $r_J=4R\cdot 2^{-J}<\frac{\varepsilon R}{2}$, where each terminal ball contains at most one point of $\Pi^p_{u_{\mathrm{pig}}}(Y_0)$. By pigeonhole across the $J$ halving levels, there exist a scale $s=r_{k^*}\in[\frac{\varepsilon R}{4},4R]$ and points $y_0,y_1,\dots,y_N\in Y_0$ with $N+1\ge M_0(R)^{1/J}\to\infty$ (in particular $N>10^7 M_{\mathrm{deg}}(X)$ for large $R$) whose projections at $u_{\mathrm{pig}}$ lie in a ball of radius $s$ and are pairwise $\frac{s}{2}$-separated. Setting $T:=\frac{s}{8R}h_{\mathrm{pig}}\le 0.028\Delta$ (with $T/s=h_{\mathrm{pig}}/(8R)\ge 0.006 D(R)\to\infty$), $\CAT(0)$ convexity and comparison at $p$ give for $\sigma_i(\tau):=\Pi^p_{u_{\mathrm{pig}}+\tau}(y_i)$ ($\tau\in[0,T]$):
\[
  \frac{s}{2}\;\le\; d_X(\sigma_i(\tau),\sigma_j(\tau))\;\le\; 4s \qquad (\forall\tau\in[0,T],\;\forall i\neq j).
\]

\emph{Step 2 (Flat-interior strips, regular normalization point, and $0.10s$-tournament).} Apply Lemma~\ref{lem:2d-disk}(1) to $(\sigma_0,\sigma_i)$ ($i=1,\dots,N$) with $M=4s$ and $L_1^{\mathrm{trim}}=\frac{T}{4}$ to obtain flat-interior disks $Q_i:=Q_{0,i}^{(1)}$ with total boundary concavity $\le\eta_0:=\frac{16s}{T/4-24s}\le\frac{80s}{T}\le\frac{12000R}{\Delta}\ll 0.01$. By Lemma~\ref{lem:2d-disk}, the long sides of $Q_i$ are $\sigma_0([t_{1,i},t_{3,i}])$ and $\sigma_i([t_{2,i},t_{4,i}])$ with $|t_{1,i}-\frac{T}{4}|,|t_{2,i}-\frac{T}{4}|,|t_{3,i}-\frac{3T}{4}|,|t_{4,i}-\frac{3T}{4}|\le 8s$. Hence each long side has length $\ge L_{\mathrm{len}}:=\frac{T}{2}-16s\ge\frac{2T}{5}$, their lengths differ by at most $32s$, and after re-parametrizing both trimmed sides from $0$ by arclength, equal-arclength parameters correspond to original times differing by at most $16s$, so their $Q_i$-distance is at most $2M+16s=24s$. Thus Lemma~\ref{lem:strip-dev} applies to every $Q_i$ with $M=4s$ and $M_{\mathrm{eq}}=16s$ ($2M_{\mathrm{eq}}=32s\ge 24s$, $4M_{\mathrm{eq}}=64s$, and $|f'_{+,i}|\le\frac{96s}{2T/5}+3\eta_0\le\frac{240s}{T}+\frac{240s}{T}=\frac{480s}{T}$).

Set $\tau_{\mathrm{mid}}:=\frac{T}{2}$. Because the union of boundary vertices on $\sigma_0$ over all $N$ finite complexes $Q_1,\dots,Q_N$ is finite, fix a regular parameter $\tau_0\in[\tau_{\mathrm{mid}}-s,\tau_{\mathrm{mid}}+s]$ which is a non-vertex on $\sigma_0$ in every $Q_i$ ($i=1,\dots,N$), and put $q_0:=\sigma_0(\tau_0)$. Apply Lemma~\ref{lem:strip-dev} to each $Q_i$ normalized at $q_0$ to obtain planar strips $D_i=\dev_i(Q_i^{(2)})$ over $[a_{\mathrm{dev},i},b_{\mathrm{dev},i}]\supseteq[-\frac{T}{5},\frac{T}{5}]$ (since $x_-\le-(\frac{T}{4}-9s)\cos\eta_0\le-0.24T$ and $x_+\ge 0.24T$).

Suppose $d_X(\sigma_k(\tau_0),\varphi_j(p_k))\le 0.10s$ for some $p_k\in Q_j^{(2)}$, and let $r_k\in\alpha_{-,j}$ be the lower-boundary point vertically below $p_k$ in $D_j$. By Lemma~\ref{lem:strip-dev}(3), $d_X(\varphi_j(p_k),\varphi_j(r_k))\le 64s$, so $d_X(q_0,\varphi_j(r_k))\le d_X(q_0,\sigma_k(\tau_0))+0.10s+64s\le 69s$. Since $\varphi_j(\alpha_{-,j})\subset\sigma_0$ is an ambient geodesic, $|x(p_k)|=|x(r_k)|\le 69s$ and $|y(p_k)|\le 64s+0.02(69s)<66s$. For $k\neq k'$, $d_X(\varphi_j(p_k),\varphi_j(p_{k'}))\ge 0.50s-0.20s=0.30s$, so $\|\dev_j(p_k)-\dev_j(p_{k'})\|\ge\frac{0.30s}{1.06}>0.28s$. Comparing areas inside $[-69s,69s]\times[-66s,66s]$ bounds the number of such $k$ by $N_{\mathrm{pack}}:=10^6$.

At the regular point $q_0$, the outgoing ray $\sigma_0([\tau_0,\tau_0+\epsilon))$ has at most $2M_{\mathrm{deg}}(X)$ incident oriented $2$-cell sector germs $(P_0,\text{side})$. Taking $N>5\cdot 10^6 M_{\mathrm{deg}}(X)$ yields $I_1\subseteq\{1,\dots,N\}$ with $|I_1|>2.5\cdot 10^6>2N_{\mathrm{pack}}+1$ sharing the same oriented $2$-cell sector germ $(P_0,\text{side})$ at $q_0$. For the directed relation $i\preceq j\iff d_X(\sigma_i(\tau_0),\varphi_j(Q_j^{(2)}))\le 0.10s$, every in-degree is $\le N_{\mathrm{pack}}<\frac{|I_1|-1}{2}$, so edge counting gives $i_1,i_2\in I_1$ with
\[
  d_X\bigl(\sigma_{i_1}(\tau_0),\varphi_{i_2}(Q_{i_2}^{(2)})\bigr)>0.10s
  \qquad\text{and}\qquad
  d_X\bigl(\sigma_{i_2}(\tau_0),\varphi_{i_1}(Q_{i_1}^{(2)})\bigr)>0.10s.
\]

\emph{Step 3 (Common-boundary collar continuation and $\CAT(0)$ geodesic-fan argument).} Write $F_k:=\varphi_k\circ\dev_k^{-1}:D_k\to X$ ($k=1,2$). Since $q_0$ is regular on $\sigma_0$ in both strips and both share $(P_0,\text{side})$ at $q_0$, we have $F_1=F_2$ on an open upper half-disk $B_\delta^+(0)=\{x^2+y^2<\delta^2,\;y>0\}\subset\intr(D_1)\cap\intr(D_2)$. Set $L_{\mathrm{ov}}:=\frac{T}{20000}$ and $K:=\frac{90s}{T}$ (so $L_{\mathrm{ov}}/s\ge 3\cdot 10^{-7}D(R)\to\infty$). On $[-L_{\mathrm{ov}},L_{\mathrm{ov}}]$:
\begin{itemize}[leftmargin=*]
\item by Lemma~\ref{lem:strip-dev}(1), $f_{-,k}(x)\le 0$ and $|f'_{-,k}(x)|\le\tan\eta_0<K$, so $-f_{-,k}(x)<0.005s$ ($k=1,2$);
\item writing $(x,f_{-,k}(x))=\dev_k(\sigma_0(\tau_1))$ and $(x,f_{+,k}(x))=\dev_k(\sigma_{i_k}(\tau_2))$, radial projection to $\min(\tau_1,\tau_2)$ gives $d_X(\sigma_0(\tau_1),\sigma_{i_k}(\tau_2))\ge 0.50s$, hence $f_{+,k}(x)-f_{-,k}(x)\ge\frac{0.50s}{1.06}>0.47s$ and $f_{+,k}(x)>0.46s$ (and $\le 64s$);
\item by Lemma~\ref{lem:strip-dev}(2), $|f'_{+,k}(x)|\le\frac{480s}{T}$, so $f_{+,k}$ varies by at most $\frac{480s}{T}(2L_{\mathrm{ov}})<0.05s$.
\end{itemize}
Write $\dev_k(\sigma_{i_k}(\tau_0))=(x_k^*,f_{+,k}(x_k^*))$; Lemma~\ref{lem:2d-disk}'s bound $d_{Q_{i_k}}(q_0,\sigma_{i_k}(\tau_0))\le 2M=8s$ gives $|x_k^*|\le 8s\ll L_{\mathrm{ov}}$. Set $y_{\mathrm{top}}:=\min(f_{+,1}(x_1^*),f_{+,2}(x_2^*))-0.06s>0.40s$. Then $f_{-,k}(x)\le 0<y_{\mathrm{top}}<f_{+,k}(x)$ on $[-L_{\mathrm{ov}},L_{\mathrm{ov}}]$ ($k=1,2$). Choose $k_0\in\{1,2\}$ achieving $\min(f_{+,1}(x_1^*),f_{+,2}(x_2^*))$, put $x_*:=x_{k_0}^*$ ($|x_*|\le 8s$), and set $z_{\mathrm{out}}:=(x_*,y_{\mathrm{top}}-0.005s)\in\intr(D_1)\cap\intr(D_2)$. Since $d_X(F_{k_0}(z_{\mathrm{out}}),\sigma_{i_{k_0}}(\tau_0))\le 1.06(0.065s)<0.07s<0.10s$, the $0.10s$-tournament yields $F_1(z_{\mathrm{out}})\neq F_2(z_{\mathrm{out}})$, so $z_{\mathrm{out}}\notin\overline{U_{\mathrm{full}}}$, where $U_{\mathrm{full}}:=\{z\in\intr(D_1)\cap\intr(D_2) : F_1=F_2\text{ near }z\}$.

\emph{Part A (Collar continuation along $\sigma_0$).} Let $t_{\max}^+\in(0,1.1L_{\mathrm{ov}}]$ be the supremum of $t\in[0,1.1L_{\mathrm{ov}}]$ such that $\dev_1\circ\sigma_0=\dev_2\circ\sigma_0$ on $[\tau_0,\tau_0+t]$ and $F_1=F_2$ on an open neighborhood of $\dev_1(\sigma_0([\tau_0,\tau_0+t]))$ in $D_1\cap D_2$. Suppose $t_{\max}^+<1.1L_{\mathrm{ov}}$, and put $q_*:=\sigma_0(\tau_0+t_{\max}^+)$. By continuity along $\sigma_0([\tau_0,\tau_0+t_{\max}^+])$, $\dev_1(q_*)=\dev_2(q_*)$ and the incoming developed tangents coincide. Within sufficiently small conical neighborhoods of $\dev_1(q_*)$ in $D_1,D_2$, the maps $F_1,F_2$ are determined by their induced link maps $\psi_1,\psi_2$ into the $\CAT(1)$ link $\Sigma_{q_*}X$: these are local geodesics from $u_-=\dir_{q_*}(\sigma_0(\tau_0))$ to $u_+=\dir_{q_*}(\sigma_0(T))$ of lengths $\pi+\beta_1,\pi+\beta_2$ ($\beta_k\le\eta_0\le\frac{80s}{T}$). Picking a point on the incoming boundary close to $\dev_1(q_*)$ where collar agreement holds gives an open inward neighborhood inside the common conical region, yielding a positive initial interval $[0,a]$ ($a>0$) on which $\psi_1=\psi_2$. Take $a$ maximal:
\begin{itemize}[leftmargin=*]
\item If $a=\pi+\beta_1=\pi+\beta_2$, then $\psi_1=\psi_2$ on the entire sector at $q_*$, so $F_1=F_2$ on a neighborhood of $\dev_1(q_*)$ in $D_1\cap D_2$, contradicting maximality of $t_{\max}^+$.
\item If $\beta_1<\beta_2$ and $a=\pi+\beta_1$, then $\psi_2([\pi+\beta_1,\pi+\beta_2])$ is a local geodesic in the $\CAT(1)$ graph $\Sigma_{q_*}X$ of positive length $\beta_2-\beta_1\le\eta_0<\pi$ with identical endpoints $u_+$, impossible since every local geodesic of length $<\pi$ in a $\CAT(1)$ space is globally minimizing (and symmetrically for $\beta_2<\beta_1$).
\item Hence $0<a<\pi+\min(\beta_1,\beta_2)$, so $\psi_1,\psi_2$ diverge at a link vertex $e_*:=\psi_1(a)=\psi_2(a)\in\Sigma_{q_*}X$ (an ambient $1$-cell direction in $\cA_{\mathrm{flat}}$) and reunite at $u_+$. Taking their first subsequent intersection after $a$ yields a simple cycle in $\Sigma_{q_*}X$ of length $\le(\pi+\beta_1-a)+(\pi+\beta_2-a)=2\pi+\beta_1+\beta_2-2a\ge 2\pi$, forcing $a\le\frac{\beta_1+\beta_2}{2}\le\eta_0$. Since $u_-$ lies within $\eta_0$ of the $-x$-axis, the developed $1$-cell direction $e_*$ lies within $2\eta_0\le\frac{160s}{T}$ of horizontal, finishing Step~3.
\end{itemize}
Symmetrically defining $t_{\max}^-\in(0,1.1L_{\mathrm{ov}}]$ leftward from $\tau_0$, either $t_{\max}^-<1.1L_{\mathrm{ov}}$ immediately gives $e_*$ within $2\eta_0$ of horizontal, or $t_{\max}^+=t_{\max}^-=1.1L_{\mathrm{ov}}$. Since $1.1L_{\mathrm{ov}}\cos\eta_0>L_{\mathrm{ov}}$, in the remaining case $f_{-,1}(x)=f_{-,2}(x)=:f(x)$ for all $x\in[-L_{\mathrm{ov}},L_{\mathrm{ov}}]$, and by compactness of the graph of $f$ over $[-L_{\mathrm{ov}},L_{\mathrm{ov}}]$, $F_1=F_2$ on an open collar $\{(x,y) : x\in[-L_{\mathrm{ov}},L_{\mathrm{ov}}],\;f(x)\le y<f(x)+\epsilon_{\mathrm{col}}\}$ ($\epsilon_{\mathrm{col}}>0$).

\emph{Part B (First vertical disagreement above $x_*$).} Put $h_{\mathrm{out}}:=y_{\mathrm{top}}-0.005s-f(x_*)>0$, and define
\[
  h\;:=\;\inf\bigl\{r\in(0,h_{\mathrm{out}}] : (x_*,f(x_*)+r)\notin U_{\mathrm{full}}\bigr\}, \qquad z\;:=\;(x_*,f(x_*)+h).
\]
By the common collar, $h\ge\epsilon_{\mathrm{col}}>0$; since $z_{\mathrm{out}}=(x_*,f(x_*)+h_{\mathrm{out}})\notin\overline{U_{\mathrm{full}}}$, continuity gives $h<h_{\mathrm{out}}$ (so $f(x_*)+h<y_{\mathrm{top}}<\min(f_{+,1}(x_*),f_{+,2}(x_*))$). Openness of $U_{\mathrm{full}}$ yields $z\in\partial U_{\mathrm{full}}\cap\intr(D_1)\cap\intr(D_2)$ with $h\le 64s$, and continuity along $[(x_*,f(x_*)),z)$ gives $F_1(z)=F_2(z)$.

\emph{Part C ($\CAT(0)$ geodesic-fan uniqueness and local sector bound).} At $z\in\partial U_{\mathrm{full}}\cap\intr(D_1)\cap\intr(D_2)$, $F_1,F_2$ induce closed local geodesics $\psi_1,\psi_2:S^1\to\Sigma_{F_1(z)}X$ of length $2\pi$. The open agreement set $A_z:=\{u\in S^1 : \psi_1=\psi_2\text{ near }u\}$ is a nonempty finite union of disjoint open arcs $I_1,\dots,I_m$ ($m\ge 1$) whose complementary closed arcs $J_1,\dots,J_m$ have lengths $\ell_j>0$. On each $J_j$, taking the first subsequent intersection of $\psi_1|_{J_j}$ and $\psi_2|_{J_j}$ extracts a simple cycle in the $\CAT(1)$ graph $\Sigma_{F_1(z)}X$ of length $\le 2\ell_j$, forcing $\ell_j\ge\pi$. Summing yields $m\pi\le\sum_{j=1}^m\ell_j=2\pi-\sum_{j=1}^m\len(I_j)<2\pi$, so $m=1$ and $\len(I_1)\le\pi$, with both endpoints of $I_1$ mapping to ambient $1$-cell directions in $\cA_{\mathrm{flat}}$.

Now set $d:=\min(\frac{L_{\mathrm{ov}}}{2},\frac{h}{4K})>0$. Since $|x_*|\le 8s<L_{\mathrm{ov}}/2$, we have $[x_*-d,x_*+d]\subset[-L_{\mathrm{ov}},L_{\mathrm{ov}}]$. For any $x\in[x_*-d,x_*+d]$, put $b(x):=(x,f(x))$ and $r:=|x-x_*|\le d$. Along the straight Euclidean chord $[z,b(x)]$, for every $u\in(0,1)$ and $x_u:=(1-u)x_*+ux$, $K$-Lipschitzness of $f$ yields
\[
  y_{\mathrm{chord}}(x_u)-f(x_u)
  \;=\;\bigl[(1-u)(f(x_*)+h)+uf(x)\bigr]-f(x_u)
  \;\ge\;(1-u)(h-2Kr)\;\ge\;\frac{1}{2}(1-u)h\;>\;0,
\]
while $y_{\mathrm{chord}}(x_u)\le y_{\mathrm{top}}<\min(f_{+,1}(x_u),f_{+,2}(x_u))$. Thus the entire open chord $(z,b(x))$ lies in $\intr(D_1)\cap\intr(D_2)$. Since $F_k:\intr(D_k)\to X$ is a local isometry (every interior vertex has cone angle $2\pi$ and immerses as a closed local geodesic in $\Sigma X$), both $F_1|_{[z,b(x)]}$ and $F_2|_{[z,b(x)]}$ are local---hence global---geodesics in $X$ with identical endpoints $F_1(z)=F_2(z)$ and $F_1(b(x))=F_2(b(x))$ (from the common lower collar). By $\CAT(0)$ geodesic uniqueness, $F_1=F_2$ on $[z,b(x)]$ for every $x\in[x_*-d,x_*+d]$.

Moreover, for every $x\in[x_*-d,x_*+d]$, $f(x_*)+h-f(x)\ge h-Kd\ge\frac{3}{4}h$, so every fan chord $[z,b(x)]$ has length at least $\frac{3}{4}h$. As $x$ varies continuously over $(x_*-d,x_*+d)$, $x\mapsto\arg(b(x)-z)$ sweeps the entire open interval $(\theta_-,\theta_+)$, where $\theta_+:=\arg(b(x_*+d)-z)\in(-\frac{\pi}{2},0)$ and $\theta_-:=\arg(b(x_*-d)-z)\in(-\pi,-\frac{\pi}{2})$ satisfy
\[
  0\;<\;-\theta_+ \;=\;\arctan\!\left(\frac{f(x_*)+h-f(x_*+d)}{d}\right)\;\le\;\frac{h}{d}+K\;\le\;\frac{128s}{L_{\mathrm{ov}}}+5K\;\le\;\frac{3\cdot 10^6 s}{T},
\]
and symmetrically $0<\theta_--(-\pi)\le\frac{3\cdot 10^6 s}{T}$. Thus the open circular wedge $\{z+\rho(\cos\theta,\sin\theta) : 0<\rho<\frac{h}{2},\;\theta_-<\theta<\theta_+\}$ lies in $U_{\mathrm{full}}$, proving $(\theta_-,\theta_+)\subseteq I_1$. Since $\len(I_1)\le\pi$ while $\theta_+-\theta_-\ge\pi-\frac{6\cdot 10^6 s}{T}$, both endpoints of $I_1$ lie within angle $\frac{6\cdot 10^6 s}{T}\le\frac{C_{\mathrm{dir}}R}{\Delta}$ of horizontal, with $C_{\mathrm{dir}}:=9\cdot 10^8$, giving our ambient $1$-cell direction $e_*\in\cA_{\mathrm{flat}}$ at $z\in\intr(D_1)$.

\emph{Step 4 (Boundary-transfer across distinct flat-interior strips and propagation across $[u_1,L_1]$ to every $w\in B_X(v,4R)$).} Observe first that for any reduced flat-interior combinatorial $\CAT(0)$ closed $2$-disk $\varphi:Q^{(1)}\to X$ with strip development $\dev:Q^{(2)}\to D\subset\R^2$ (Lemma~\ref{lem:strip-dev}), each closed $2$-cell $P$ of $Q^{(2)}$ maps isometrically onto a convex subpolygon of a unique original closed $2$-cell $\widehat{P}\in X^{(2)}$; since $\intr(Q^{(2)})$ is connected and locally flat with non-folding $\varphi$, any two closed $2$-cells $P,P'$ of $Q^{(2)}$ are joined by a gallery inside $\intr(Q^{(2)})$ along which $\dev$ acts by the identity across artificial subdivision edges inside an original $2$-cell and by the isometric Euclidean unfolding $d\tau_{\widehat{P},\widehat{P}',e}$ across original $1$-cells $e\subset X^{(1)}$. By Definition~\ref{def:2d-holonomy} ($d\tau_{\widehat{P},\widehat{P}',e}(\cA_{\mathrm{flat}}(\widehat{P}))=\cA_{\mathrm{flat}}(\widehat{P}')$), the developed canonical direction set $\cA_{\mathrm{dev}}(Q^{(2)}):=\dev(\cA_{\mathrm{flat}}(\widehat{P}))\subset S^1$ is a \emph{single} antipodally symmetric finite subset of $S^1$ independent of the closed $2$-cell $P$ of $Q^{(2)}$.

Moreover, alignment of a boundary geodesic $\eta$ with $\cA_{\mathrm{dev}}$ transfers cleanly from one developed strip $S$ to any other developed strip $S'$ sharing a nontrivial subsegment $\eta([a,b])$: since the combinatorial geodesic $\eta([a,b])$ meets $X^{(0)}$, transverse $1$-cells of $X^{(1)}$, and boundary vertices of $S,S'$ in only finitely many points, choose a regular parameter $t_{\mathrm{reg}}\in(a,b)$ where $q_{\mathrm{reg}}:=\eta(t_{\mathrm{reg}})$ is a non-vertex boundary point of both $S$ and $S'$. Either:
\begin{itemize}[leftmargin=*]
\item \emph{(a)} $q_{\mathrm{reg}}$ lies in an open $2$-cell $P_{\mathrm{reg}}$ of $X$: since $P_{\mathrm{reg}}$ is the unique original $2$-cell of $X$ containing $q_{\mathrm{reg}}$, the boundary subpolygons of both $S$ and $S'$ at $q_{\mathrm{reg}}$ share the \emph{same} ambient Euclidean polygon $\widehat{P}=P_{\mathrm{reg}}$ (regardless of which side of $\eta$ each strip approaches from); hence the angular distance in $S^1(T_{q_{\mathrm{reg}}}P_{\mathrm{reg}})$ between $\dot{\eta}(t_{\mathrm{reg}})$ and $\cA_{\mathrm{flat}}(P_{\mathrm{reg}})$ equals simultaneously $d_{S^1}(\dev_S(\dot{\eta}(t_{\mathrm{reg}})),\cA_{\mathrm{dev}}(S))$ and $d_{S^1}(\dev_{S'}(\dot{\eta}(t_{\mathrm{reg}})),\cA_{\mathrm{dev}}(S'))$; or
\item \emph{(b)} $\eta$ runs along an open $1$-cell $e$ of $X$ on a neighborhood of $t_{\mathrm{reg}}$: then $\dot{\eta}(t_{\mathrm{reg}})=\vec{e}\in\cA_{\mathrm{flat}}(P')$ for every original $2$-cell $P'$ incident to $e$ (Definition~\ref{def:2d-holonomy}), so $d_{S^1}(\dev_{S'}(\dot{\eta}(t_{\mathrm{reg}})),\cA_{\mathrm{dev}}(S'))=0$.
\end{itemize}

Now put $\eta_i:=\Pi^p_{[u_m,L_m-4R]}(y_i)$ ($i=0,1$). In $D_1$, Step~3 produced an ambient $1$-cell direction $e_*\in\cA_{\mathrm{dev}}(D_1)$ within $\frac{C_{\mathrm{dir}}R}{\Delta}$ of horizontal $(+1,0)$, while Lemma~\ref{lem:strip-dev}(1) keeps $\dev_{D_1}(\dot{\eta}_0(t))$ within $\eta_0\le\frac{12000R}{\Delta}$ of $(+1,0)$ at every regular $t$ in the trimmed interval $I_0\subset[u_m+0.02\Delta,L_m-0.03\Delta]$ of $D_1$; hence $d_{S^1}(\dev_{D_1}(\dot{\eta}_0(t_*)),\cA_{\mathrm{dev}}(D_1))\le\frac{C_{\mathrm{dir}}R}{\Delta}+\eta_0$. Applying Lemmas~\ref{lem:2d-disk}(1) and~\ref{lem:strip-dev} to the disjoint pair $(\eta_0,\eta_1)$ on $[u_m,L_m-4R]$ ($M=8R$, $L_1^{\mathrm{trim}}=0.005\Delta$) yields a flat-interior strip $Q^{(2)}(\eta_0,\eta_1)$ covering $[u_m+0.01\Delta,L_m-0.015\Delta]\supset[u_1,L_1]\cup I_0$ (absorbing all $O(R)$ trim and development-endpoint shifts for large $R$) with total boundary concavity $\eta_1\le\frac{8000R}{\Delta}$ and both boundary tangent angles within $\psi_1\le\frac{20000R}{\Delta}$ of horizontal. Applying the regular-point transfer~\textup{(a)}--\textup{(b)} from $D_1$ to $Q^{(2)}(\eta_0,\eta_1)$ at a regular $t_*\in I_0$ shows that $\cA_{\mathrm{dev}}(Q^{(2)}(\eta_0,\eta_1))$ contains a direction $\theta_*$ within $\frac{C_{\mathrm{dir}}R}{\Delta}+\eta_0+\psi_1$ of $(+1,0)$, so at every regular point of $\eta_0$ and $\eta_1$ on $[u_1,L_1]$, the developed tangent lies within $\frac{C_{\mathrm{dir}}R}{\Delta}+\eta_0+2\psi_1\le\frac{C_2(X)R}{\Delta}$, where $C_2(X):=C_{\mathrm{dir}}+52000$, of $\cA_{\mathrm{dev}}(Q^{(2)}(\eta_0,\eta_1))$.

For arbitrary $w\in B_X(v,4R)$ and $\eta_w:=\Pi^p_{[u_m,L_m-4R]}(w)$, since $\eta_0(u_m)\neq\eta_1(u_m)$, choose $k\in\{0,1\}$ with $\eta_w(u_m)\neq\eta_k(u_m)$; by uniqueness of $\CAT(0)$ geodesics from $p$, $\eta_w$ and $\eta_k$ are disjoint on all of $[u_m,L_m-4R]$. Applying Lemmas~\ref{lem:2d-disk}(1) and~\ref{lem:strip-dev} to $(\eta_k,\eta_w)$ ($M=8R$, $L_1^{\mathrm{trim}}=0.005\Delta$) produces a flat-interior strip $Q^{(2)}(\eta_k,\eta_w)$ covering $[u_m+0.01\Delta,L_m-0.015\Delta]\supset[u_1,L_1]$ with concavity $\le\eta_1$ and boundary tangent angles within $\psi_1$ of horizontal. Applying the exact same regular-point transfer~\textup{(a)}--\textup{(b)} from $Q^{(2)}(\eta_0,\eta_1)$ to $Q^{(2)}(\eta_k,\eta_w)$ at a regular parameter $t_{**}\in[u_1,L_1]$ of $\eta_k$ produces a unit vector $\theta_{**}\in\cA_{\mathrm{dev}}(Q^{(2)}(\eta_k,\eta_w))$ within $\frac{C_2(X)R}{\Delta}+\psi_1$ of $(+1,0)$ (and by antipodal symmetry $-\cA_{\mathrm{flat}}=\cA_{\mathrm{flat}}$, $-\theta_{**}\in\cA_{\mathrm{dev}}(Q^{(2)}(\eta_k,\eta_w))$ within the same angle of $(-1,0)$). Finally, fix any $t\in[u_1,L_1]$ and $q=\eta_w(t)$ (including original vertices of $X$): the outgoing germ $V(q;w)\in\Sigma_q X$ lies in an incident diagram cell $P_{\mathrm{out}}$ of $Q^{(2)}(\eta_k,\eta_w)$ at $q$ contained in a unique original closed $2$-cell $\widehat{P}_{\mathrm{out}}\in X^{(2)}$, whose developed outgoing tangent along $\eta_w$ lies within $\psi_1$ of $(+1,0)$, hence within $\frac{C_2(X)R}{\Delta}+2\psi_1\le\frac{C_*R}{\Delta}$, where $C_*:=C_{\mathrm{dir}}+92000$, of $\theta_{**}\in\dev(\cA_{\mathrm{flat}}(\widehat{P}_{\mathrm{out}}))$; pulling back by the isometry $\dev|_{P_{\mathrm{out}}}$ (extended to $\Aff(\widehat{P}_{\mathrm{out}})$) gives $\theta_{\mathrm{out}}\in\cA_{\mathrm{flat}}(\widehat{P}_{\mathrm{out}})$ within $\frac{C_*R}{\Delta}$ of $V(q;w)$ in $S^1(T_q\widehat{P}_{\mathrm{out}})$. If $\theta_{\mathrm{out}}\in\Sigma_q\widehat{P}_{\mathrm{out}}$, then $\theta_{\mathrm{out}}\in\cA_{\mathrm{flat}}(q)$ directly; otherwise the short Euclidean arc from $V(q;w)$ to $\theta_{\mathrm{out}}$ exits $\Sigma_q\widehat{P}_{\mathrm{out}}$ across an original boundary $1$-cell direction of $\widehat{P}_{\mathrm{out}}$ (which belongs to $\cA_{\mathrm{flat}}(q)$ by Definition~\ref{def:2d-holonomy}), giving $d_{\Sigma_q X}(V(q;w),\cA_{\mathrm{flat}}(q))\le\frac{C_*R}{\Delta}$. Independently, the incoming germ $W(q)\in\Sigma_q X$ lies in its incident diagram cell $P_{\mathrm{in}}$ of $Q^{(2)}(\eta_k,\eta_w)$ at $q$ inside an original $2$-cell $\widehat{P}_{\mathrm{in}}\in X^{(2)}$ (which may differ from $\widehat{P}_{\mathrm{out}}$ when $q\in X^{(0)}$) whose developed incoming tangent lies within $\psi_1$ of $(-1,0)$, hence within $\frac{C_*R}{\Delta}$ of $-\theta_{**}\in\dev(\cA_{\mathrm{flat}}(\widehat{P}_{\mathrm{in}}))$, giving $d_{\Sigma_q X}(W(q),\cA_{\mathrm{flat}}(q))\le\frac{C_*R}{\Delta}$ by snapping in $\Sigma_q\widehat{P}_{\mathrm{in}}$.
\end{proof}

\begin{lemma}[Finite-set direction-gap disconnection]\label{lem:2d-disconn}
Let $R\ge R_0$, $\Delta\in[D(R)R, C_1 R^\beta]$, $p\in X$, $L_m\ge\frac{\Delta}{10}$, $u_m=L_m-0.08\Delta$, $h_{\mathrm{mid}}:=L_m-0.045\Delta$, and $\eta:=\frac{C_*R}{\Delta}$. Let $\Gamma:[s_1,s_2]\to X$ be a continuous curve such that: \textup{(1)} $d_X(p,\Gamma(s))\in[L_m-4R,L_m+5R]$ for all $s$; \textup{(2)} $\Pi^p_{h_{\mathrm{mid}}}(\Gamma(s_1))=\Pi^p_{h_{\mathrm{mid}}}(\Gamma(s_2))=:x_0$ and $d_X(x_0,\Pi^p_{h_{\mathrm{mid}}}(\Gamma(s)))\le 4C_*R$ for all $s$; and \textup{(3)} for all $s\in[s_1,s_2]$ and $t\in[u_1,L_1]=[u_m+0.015\Delta,L_m-0.02\Delta]$, $q=\Pi^p_t(\Gamma(s))$ satisfies $d_{\Sigma_q X}(V(q;\Gamma(s)),\cA_{\mathrm{flat}}(q))\le\eta$. Then for all sufficiently large $R$ (depending only on $X$), $V_1:=\dir_{x_0}(\Gamma(s_1))$ and $V_2:=\dir_{x_0}(\Gamma(s_2))$ satisfy $d_{\Sigma_{x_0}X}(V_1,V_2)\le 2\eta$.
\end{lemma}

\begin{proof}
Set $\alpha(s):=\Pi^p_{h_{\mathrm{mid}}}(\Gamma(s))$, $\gamma_s:=[x_0,\Gamma(s)]_X$, and $\sigma_s:=[\alpha(s),\Gamma(s)]_X$. Since $d_X(x_0,\Gamma(s))\ge 0.039\Delta$, $\CAT(0)$ comparison at $x_0$ gives continuity of $U(s):=\dir_{x_0}(\Gamma(s))\in\Sigma_{x_0}X$, and $\cF_1:=\{\dir_{x_0}(w) : w\in X^{(0)}\cap B_X(x_0,0.01\Delta)\setminus\{x_0\}\}\subset\Sigma_{x_0}X$ is finite. Fix $s\in[s_1,s_2]$:
\begin{itemize}[leftmargin=*]
\item \emph{Case 1:} $\gamma_s((0,0.01\Delta])$ contains a vertex $w\in X^{(0)}$. Then $U(s)\in\cF_1$.
\item \emph{Case 2:} $\gamma_s((0,0.01\Delta])\cap X^{(0)}=\emptyset$. If $\gamma_s$ starts along a $1$-cell $e$, then $U(s)=\vec{e}\in\cA_{\mathrm{flat}}(x_0)$ by Definition~\ref{def:2d-holonomy}. Otherwise $\gamma_s((0,0.01\Delta])$ traverses a finite gallery $P_0,e_1,P_1,\dots,P_r$ of open $2$-cells and open $1$-cells with zero bending across every $e_j$. Let $t_*$ be the first time $\gamma_s$ meets $\sigma_s$ (at $w_s:=\gamma_s(t_*)$):
\begin{itemize}
\item \emph{Subcase 2a ($t_*\le 0.01\Delta$).} Pick $t_{\mathrm{reg}}\in[t_*,0.01\Delta]$ (slightly past $t_*$ if $t_*<0.01\Delta$, or $t_{\mathrm{reg}}=0.01\Delta$) at height $t'\in[u_1,L_1]$ where $\gamma_s(t_{\mathrm{reg}})$ lies in an open $2$-cell $P_r$ (if $\gamma_s$ runs along an edge $e$ at $t_{\mathrm{reg}}$, its direction $\vec{e}$ already lies in $\cA_{\mathrm{flat}}(P_r)$; if $t_*=0.01\Delta$ is a transverse open-$1$-cell crossing from $P_r$ into $P_{r+1}$, unfold $P_{r+1}$ across that shared edge back into $P_r$ using the zero-bend condition). By hypothesis~\textup{(3)}, $\dot{\gamma}_s(t_{\mathrm{reg}})$ lies within $\eta$ of $\cA_{\mathrm{flat}}(P_r)$; zero-bend gallery transport back to $P_0$ (with boundary-edge snapping in $\Sigma_{x_0}P_0$) gives $d_{\Sigma_{x_0}X}(U(s),\cA_{\mathrm{flat}}(x_0))\le\eta$.
\item \emph{Subcase 2b ($t_*>0.01\Delta$).} Put $t'_s:=d_X(\alpha(s),w_s)$ ($|t_*-t'_s|\le 4C_*R$) and $H:=\min(t_*,t'_s)\ge 0.009\Delta$. Truncate the longer of $[x_0,w_s],[\alpha(s),w_s]$ at its base to exact equal length $H$ (base width $\le 8C_*R$). Applying Lemma~\ref{lem:2d-disk}(2) with $M=8C_*R$ and $L_1^{\mathrm{trim}}=0.004\Delta$ ($H>2L_1^{\mathrm{trim}}$, $L_1^{\mathrm{trim}}\ge L_{\min}(8C_*R)$) yields a flat-interior closed sub-triangle $T^{(1)}$ cut off by the trimmed crosscut at side parameter $0.004\Delta$, with the crosscut endpoints shifted by at most $16C_*R$ along the truncated sides, total boundary concavity $\le\frac{16C_*R}{0.004\Delta-48C_*R}\le\frac{5000C_*R}{\Delta}$, and apex angle $\theta_w$ at $w_s$ bounded via Gauss--Bonnet in Lemma~\ref{lem:2d-disk}(2) by $\theta_w\le\frac{2M}{L_1^{\mathrm{trim}}-6M}\le\frac{5000C_*R}{\Delta}$ (and also $\le\frac{16C_*R}{0.009\Delta}\le\frac{2000C_*R}{\Delta}$ by comparison). Combining the initial equal-length truncation ($\le 4C_*R$) and crosscut trimming ($\le 16C_*R$) gives total side shift at most $20C_*R$, so $0.004\Delta+20C_*R<0.005\Delta$ for large $R$. Developing the flat interior of $T^{(1)}$ into $\R^2$, pick a regular point on $\sigma_s\cap T^{(1)}$ at height $t_{\mathrm{reg}}\in h_{\mathrm{mid}}+[0.005\Delta,0.006\Delta]\subset[u_1,L_1]$ and a regular comparison point on $\gamma_s\cap T^{(1)}$ at $x_0$-distance in $[0.005\Delta,0.006\Delta]$; accumulating the concavity along the $\sigma_s$-side, the apex angle at $w_s$, and the concavity along the $\gamma_s$-side compares the oriented boundary tangents within $\frac{7000C_*R}{\Delta}+\eta<\frac{8000C_*R}{\Delta}$ via a flat gallery inside $\intr(T^{(1)})$. Transporting back along the bend-free gallery of $\gamma_s([0,0.006\Delta])$ to $x_0$ (with boundary-edge snapping in $\Sigma_{x_0}P_0$) gives $d_{\Sigma_{x_0}X}(U(s),\cA_{\mathrm{flat}}(x_0))\le\eta_{**}:=\frac{8000C_*R}{\Delta}$.
\end{itemize}
\end{itemize}
Thus $U([s_1,s_2])\subset\cF_1\cup\bigcup_{\theta\in\cA_{\mathrm{flat}}(x_0)}\overline{B}_{\Sigma_{x_0}X}(\theta,\eta_{**})$. For large $R$ ($\eta_{**}<\frac{1}{10}\delta_0(X)$), connectedness of $U([s_1,s_2])$ and finiteness of $\cF_1$ force $V_1,V_2$ into the same $\eta_{**}$-ball around some $\theta^*\in\cA_{\mathrm{flat}}(x_0)$; since both lie within $\eta<\eta_{**}$ of $\cA_{\mathrm{flat}}(x_0)$ by~\textup{(3)} at $t=h_{\mathrm{mid}}$, both lie within $\eta$ of $\theta^*$, yielding $d_{\Sigma_{x_0}X}(V_1,V_2)\le 2\eta$.
\end{proof}

\begin{theorem}[$2$-dimensional piecewise-Euclidean $\CAT(0)$ polygonal complexes]\label{thm:2d}
Let $X$ be a locally finite cellularly cocompact piecewise-Euclidean $2$-dimensional $\CAT(0)$ polygonal complex with finite flat-edge holonomy (Definition~\ref{def:2d-holonomy}). Then $X\in\CMH\subseteq\CODH$. Consequently, every discrete group $\Gamma$ acting properly and cocompactly by cellular isometries on $X$ satisfies $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and the reduced Baum--Connes conjecture with trivial complex coefficients.
\end{theorem}

\begin{proof}
Fix finite nonempty $Y\subset X$ with $\diam_X(Y)\le\Delta\in[D(R)R, C_1 R^\beta]$ and choose $p\in Y$ (so $d_X(p,x)\le\Delta$ for all $x\in Y$, hence $h_{\mathrm{mid}}\le L_m\le\Delta$). By Proposition~\ref{prop:radial-band}(1), it suffices to show that for all large $R$, every $4R$-connected component $C_1$ of $B_m(Y;p)$ ($L_m=mR\ge\frac{\Delta}{10}$, $u_m=L_m-0.08\Delta$) has diameter $\le\frac{\Delta}{4}$. Suppose for contradiction that $v_0,\dots,v_n\in C_1$ is a $4R$-chain with $d_X(v_0,v_n)>\frac{\Delta}{4}$. Set $\Gamma_{\mathrm{top}}:=\bigcup_{r=0}^{n-1}[v_r,v_{r+1}]:[0,L_{\mathrm{top}}]\to X$, $h_{\mathrm{mid}}:=L_m-0.045\Delta\in(0,\Delta]$, and $\alpha(s):=\Pi^p_{h_{\mathrm{mid}}}(\Gamma_{\mathrm{top}}(s))\in S_X(p,h_{\mathrm{mid}})$. Then $d_X(\alpha(0),\alpha(L_{\mathrm{top}}))>0.15\Delta$, and Proposition~\ref{prop:2d-quant} applies to every $\Gamma_{\mathrm{top}}(s)$ with $\eta=\frac{C_*R}{\Delta}$.

\emph{Step 1 (Finite simple $C^1$ graph structure of $G:=S_X(p,h_{\mathrm{mid}})$ and integrated chord-angle bound).} Since $X$ is proper and locally finite and $d_X(p,\cdot)^2$ is strictly convex on every $1$-cell, $V_0:=S_X(p,h_{\mathrm{mid}})\cap X^{(1)}$ is finite. On each closed $2$-cell $P$, $K_P:=P\cap\overline{B}_X(p,h_{\mathrm{mid}})$ is a compact convex subset of $P$: if $\intr_P(K_P)=\emptyset$, $K_P$ is at most a single point of $V_0$; if $\intr_P(K_P)\neq\emptyset$, $\partial_{\R^2} K_P\setminus\partial P$ is either a single closed convex curve wholly inside $\intr(P)$ or a finite disjoint union of open convex arcs with endpoints in $V_0$. By $\CAT(0)$ first variation and continuous dependence of $[p,x]$, $d_X(p,\cdot)$ is $C^1$ on $\intr(P)\setminus\{p\}$ with unit gradient $\vec{r}(x)=-W(x)$, so every open arc $I\subset S_X(p,h_{\mathrm{mid}})\cap\intr(P)$ is $C^1$ with continuous unit outward normal $\vec{r}$. Subdivide every open arc with distinct endpoints at its midpoint, every returning open arc (both endpoints equal to the same $z\in V_0$) at two distinct interior points, and every wholly interior closed circle at three distinct points; this makes $G=(V_{\mathrm{sph}},E_{\mathrm{sph}})$ a finite simple $C^1$ graph (no self-loops or parallel edges).

Parametrize any open arc $I\subset\intr(P)$ by arclength $\sigma(s)$ oriented with $K_P$ on the left and $\vec{r}$ on the right, and let $\phi(s)$ be a continuous angular lift of $\vec{r}(\sigma(s))$. On any fine partition $s_1=a_0<\dots<a_k=s_2$ with $\ell_j=a_{j+1}-a_j$, $\CAT(0)$ comparison on $\triangle(p,\sigma(a_j),\sigma(a_{j+1}))$ gives $\langle\Delta\sigma_j,\Delta\vec{r}_j\rangle\ge\frac{1}{h_{\mathrm{mid}}}\|\Delta\sigma_j\|^2$. Using $\Delta\sigma_j=\ell_j\dot{\sigma}(a_j)+o(\ell_j)$, $\Delta\vec{r}_j=(\Delta\phi_j)\dot{\sigma}(a_j)+o(\Delta\phi_j)$, and bounded variation of the convex curve's tangent angle, dividing by $\ell_j$ and summing as mesh $\to 0$ yields
\[
  \phi(s_2)-\phi(s_1)\;\ge\;\frac{s_2-s_1}{h_{\mathrm{mid}}}\;\ge\;\frac{s_2-s_1}{\Delta} \qquad (\forall s_1<s_2\text{ on }I),
\]
since $h_{\mathrm{mid}}\le\Delta$. Hence any subarc of $I$ contained in $\alpha([0,L_{\mathrm{top}}])$ has length at most $2\eta\Delta=2C_*R$.

\emph{Step 2 (Finite combinatorial trace).} If $\alpha([0,L_{\mathrm{top}}])$ misses $V_{\mathrm{sph}}$, it stays inside one open arc of length $\le 2C_*R$, contradicting $d_X(\alpha(0),\alpha(L_{\mathrm{top}}))>0.15\Delta$. Otherwise define $u_0:=\inf\{s : \alpha(s)\in V_{\mathrm{sph}}\}$, $u_{k+1}:=\inf\{s>u_k : \alpha(s)\in V_{\mathrm{sph}}\setminus\{\alpha(u_k)\}\}$ ($0\le k<N<\infty$ by uniform continuity of $\alpha$ and positive vertex separation), $z_k:=\alpha(u_k)$, and $t_k:=\sup\{s\in[u_k,u_{k+1}] : \alpha(s)=z_k\}$ ($t_N:=u_N$). Then $\alpha([t_k,u_{k+1}])$ traverses one open edge $I_k$ (length $\le 2C_*R$), $\alpha$ stays within $2C_*R$ of $z_0,z_k,z_N$ on $[0,u_0],[u_k,t_k],[u_N,L_{\mathrm{top}}]$, and $d_X(z_0,z_N)>0.14\Delta$.

\emph{Step 3 (Local sphere-germ verification at $z\in V_{\mathrm{sph}}$).} For every open edge $I\subset\intr(P)$ incident to $z$ traversed by $\alpha(s)\to z$ as $s\to s_0$ (with $w(s):=\Gamma_{\mathrm{top}}(s)\to w:=\Gamma_{\mathrm{top}}(s_0)$ and $V:=\dir_z(w)$):
\begin{itemize}[leftmargin=*]
\item \emph{Tangent germ:} convexity of $I\subset\partial K_P$ gives a limiting unit tangent $\xi_I\in\Sigma_z P$; isosceles comparison gives $d_{\Sigma_z X}(W(z),\xi_I)\le\frac{\pi}{2}$ and first variation forbids $<\frac{\pi}{2}$, so $d_{\Sigma_z X}(W(z),\xi_I)=\frac{\pi}{2}$.
\item \emph{Midpoint property:} since $[p,w]$ is a geodesic through $z$, $d_{\Sigma_z X}(W(z),V)\ge\pi$. For $y_j=\alpha(s_j)\in I\to z$ and $w_j=\Gamma_{\mathrm{top}}(s_j)\to w$, $A=d_X(z,w_j)\ge B=d_X(y_j,w_j)$ and $\delta_j=d_X(z,y_j)$ give $\cos\tilde{\angle}_z(y_j,w_j)=\frac{(A^2-B^2)+\delta_j^2}{2A\delta_j}>0$, so $\angle_z(y_j,w_j)<\frac{\pi}{2}$ and $d_{\Sigma_z X}(\xi_I,V)\le\frac{\pi}{2}$. By the triangle inequality, $d_{\Sigma_z X}(\xi_I,V)=\frac{\pi}{2}$ and $d_{\Sigma_z X}(W(z),V)=\pi$, so $[W(z),\xi_I]\cup[\xi_I,V]$ is a length-$\pi$ geodesic in $\Sigma_z X$ with midpoint $\xi_I$.
\item \emph{Distinct tangent germs:} if $\xi_{I_1}=\xi_{I_2}=:\xi$ for distinct $I_1\subset\intr(P_1)$ and $I_2\subset\intr(P_2)$, then when $P_1=P_2=P$, $I_1,I_2$ are opposite halves of $\partial K_P$ at $z$ and cannot form a zero-angle cusp since $\intr_P(K_P)\neq\emptyset$; when $P_1\neq P_2$, $\xi$ is the direction of a shared $1$-cell $e\subset P_1\cap P_2$, and tangency of $I_k\subset\intr(P_k)$ to $e$ plus strict convexity of $d_X(p,\cdot)^2$ implies nearby interior directions $u_k\in\intr(\Sigma_z P_k)$ enter $\intr(K_{P_k})$ and satisfy $d_{\Sigma_z X}(W(z),u_k)<\frac{\pi}{2}$ ($k=1,2$), forcing the unique geodesic $[W(z),\xi]$ of length $\frac{\pi}{2}$ in $\Sigma_z X$ to arrive at $\xi$ along two distinct edges $\Sigma_z P_1\neq\Sigma_z P_2$, impossible.
\end{itemize}

\emph{Step 4 (Strong induction on $b-a$ and oriented $W$-side development).} We prove $d_X(z_a,z_b)\le 2C_*R$ for all $0\le a\le b\le N$. Base $b-a=0$ is trivial. For $b-a\ge 1$ with $z_a\neq z_b$, greedily extract a simple path $P=(z_{k_0},I_{j_0},z_{k_1},\dots,z_{k_r})$ from $z_a$ to $z_b$ via $j_t:=\max\{c\in[k_t,b] : z_c=z_{k_t}\}$ and $k_{t+1}:=j_t+1$.
\begin{itemize}[leftmargin=*]
\item Since $j_t-k_t<b-a$, the inductive hypothesis gives $d_X(z_{k_t},\alpha(s))\le 4C_*R$ on $[u_{k_t},t_{j_t}]$, so Lemma~\ref{lem:2d-disconn} at $x_0=z_{k_t}$ yields $\epsilon_t:=d_{\Sigma_{z_{k_t}}X}(V(u_{k_t}),V(t_{j_t}))\le 2\eta$ for $1\le t\le r-1$.
\item At each interior vertex $z_{k_t}$, $I_{j_{t-1}}\neq I_{j_t}$, so Step~3 gives $\xi_{\mathrm{in}}\neq\xi_{\mathrm{out}}$ which are midpoints of length-$\pi$ geodesics from $W(z_{k_t})$ to $V(u_{k_t})$ and $V(t_{j_t})$. Let $[W(z_{k_t}),b_t]$ be the maximal common initial segment of $[W(z_{k_t}),\xi_{\mathrm{in}}]$ and $[W(z_{k_t}),\xi_{\mathrm{out}}]$ (length $a_t\in[0,\frac{\pi}{2})$). This $W$-side construction specifies the reduced simple arc $\beta_W:=[\xi_{\mathrm{in}},b_t]\cup[b_t,\xi_{\mathrm{out}}]\subset\Sigma_{z_{k_t}}X$ of length $\pi-2a_t$. By Lemma~\ref{lem:cat1-susp} with $\epsilon=\epsilon_t\le 2\eta$, $\pi-2\eta\le d_{\Sigma_{z_{k_t}}X}(\xi_{\mathrm{in}},\xi_{\mathrm{out}})\le\pi-2a_t$, so $\Delta\phi_t:=2a_t\in[0,2\eta]$.
\item Developing the $2$-cells along $P$ by inserting at each $z_{k_t}$ the finite gallery of corner sectors along $\beta_W$ (entering $\beta_W$ from $\xi_{\mathrm{in}}$ on the $K_{P_{\mathrm{in}}}$-side of $-\xi_{\mathrm{in}}$ and exiting to $\xi_{\mathrm{out}}$ on the $K_{P_{\mathrm{out}}}$-side of $+\xi_{\mathrm{out}}$) preserves the $p$-on-the-left orientation, produces a positive counterclockwise turn $+\Delta\phi_t\in[0,2\eta]$ of both velocity and outward normal $\vec{r}$, and transports $\cA_{\mathrm{flat}}(P_{\mathrm{in}})$ bijectively onto $\cA_{\mathrm{flat}}(P_{\mathrm{out}})$ into a single discrete lift $\widetilde{\cA}_{\mathrm{flat}}\subset\R$ of spacing $\ge\delta_0(X)$.
\item Along $P$, the lifted radial angle $\phi$ satisfies $\phi(s_2)-\phi(s_1)\ge\frac{s_2-s_1}{\Delta}$ on every open edge, jumps by $+\Delta\phi_t\in[0,2\eta]$ at every vertex $z_{k_t}$, and satisfies $\dist(\phi(s),\widetilde{\cA}_{\mathrm{flat}})\le\eta$ everywhere. For large $R$ ($4\eta<\delta_0(X)$), $\phi$ stays trapped in a single interval $[\theta_*-\eta,\theta_*+\eta]$, giving $d_X(z_a,z_b)\le\len(P)\le\Delta(\phi_{\mathrm{end}}-\phi_{\mathrm{start}})\le 2\eta\Delta=2C_*R$.
\end{itemize}
Setting $(a,b)=(0,N)$ gives $0.14\Delta<d_X(z_0,z_N)\le 2C_*R$, contradicting $\Delta\ge D(R)R$ for large $R$. Thus $X\in\CMH\subseteq\CODH$, and Theorem~\ref{thm:reduction} concludes the proof.
\end{proof}

\section{All Closed Real-Analytic Nonpositively Curved \texorpdfstring{$4$}{4}-Manifolds}

In this section we prove membership in $\CODH$ for the universal cover of every closed real-analytic Riemannian $4$-manifold of nonpositive sectional curvature, with no hypothesis on reducibility, rank, wall disjointness, wall cycles, or singular angles.

\begin{theorem}[All closed real-analytic nonpositively curved $4$-manifolds]\label{thm:real-analytic-4man}
Let $M^4$ be any closed real-analytic Riemannian $4$-manifold of nonpositive sectional curvature ($K\le 0$), with universal cover $X=\widetilde{M}^4$ and fundamental group $\Gamma=\pi_1(M^4)$. Then $X\in\CODH$; consequently, $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and $\Gamma$ satisfies the reduced Baum--Connes conjecture with trivial complex coefficients.
\end{theorem}

\begin{remark}
In the irreducible rank-$1$ case, by Hummel--Schroeder \cite{HS98} (see \cite[\S2]{Hin05}), $\partial_T X$ contains nonstandard components precisely when two codimension-$1$ walls $Q\times\R$ intersect; in the disjoint-wall irreducible rank-$1$ case (no nonstandard components), $\pi_1(M^4)$ is hyperbolic relative to the stabilizers of maximal higher-rank submanifolds \cite[Corollary~1.2]{Hin05} (already covered by Corollary~\ref{cor:relhyp}), whereas intersecting walls produce nonstandard Tits boundary components beyond Hindawi's relatively hyperbolic regime.
\end{remark}

\subsection*{Setup and Real-Analytic Structure of $X=\widetilde{M}^4$}

If $X$ is reducible, then $X\in\CODH$ by Corollary~\ref{cor:4man}. If $X$ is irreducible and has higher rank, then $X\in\CMH\subseteq\CODH$ by Theorem~\ref{thm:higher-rank}(1) (or Ballmann's Rank Rigidity Theorem). Assume now that $X$ is irreducible and of rank~$1$.

By Schroeder \cite{Sch89} (see \cite[Theorems~2.5 and~2.6]{Xie04}), Hummel--Schroeder \cite{HS98} (see \cite[Theorem~2.7]{Xie04}), and Abresch--Schroeder \cite{AS96}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Every maximal higher-rank totally geodesic submanifold $M\subset X$ is closed ($M/\Stab_\Gamma(M)$ is compact), belongs to finitely many $\Gamma$-orbits, and is isometric to one of $\E^2$, $\E^3$, or $Q\times\R$, where $Q$ is a nonflat real-analytic $2$-dimensional Hadamard manifold. Since $\Isom(Q\times\R)$ preserves the canonical de Rham splitting into its nonflat factor $Q$ and Euclidean factor $\R$, cocompactness of $\Stab_\Gamma(Q\times\R)$ implies that $Q$ is cocompact under $\Isom(Q)$. Moreover, $Q$ contains no positive-width flat strip (Gaussian curvature $K_Q$ would vanish on a nonempty open subset of the real-analytic surface $Q$, hence identically, contradicting nonflatness); since $Q$ is proper and cocompact, the Flat Plane Theorem \cite[Theorem~III.H.1.5]{BH99} implies that $Q$ is Gromov hyperbolic and every asymptotic cone of $Q$ is an $\R$-tree.
\item Let $\cW$ denote the family of maximal higher-rank submanifolds of the form $W=Q\times\R$ (\emph{walls}), and $\cF_{\mathrm{iso}}$ the family of maximal higher-rank totally geodesic submanifolds of Euclidean type ($\E^2$ or $\E^3$). Each $W\in\cW$ is a closed, convex, totally geodesic hypersurface of $X$; its singular geodesics $\{q\}\times\R$ ($q\in Q$) determine its two antipodal \emph{poles} $w(\pm\infty)\in\partial_\infty W$.
\item No three distinct walls intersect ($W_1\cap W_2\cap W_3=\emptyset$; \cite[Theorem~2.5(iv)]{Xie04}). Whenever two distinct walls $W_1,W_2\in\cW$ intersect, they meet orthogonally ($W_1\perp W_2$) along a $2$-flat $F=W_1\cap W_2=c_1\times\R_{W_1}=c_2\times\R_{W_2}$ (for complete geodesics $c_i\subset Q_i$; \cite[Theorem~2.6(ii)]{Xie04}). Consequently, for every $x\in W_2$, the geodesic from $y:=\pi_{F}(x)\in F$ to $x$ in $W_2$ is orthogonal to $T_y F$ in $T_y W_2$, hence orthogonal to all of $T_y W_1$ (as $W_1\perp W_2$); by convexity of $W_1$, this gives $\pi_{W_1}(x)=y\in F$, so $\pi_{W_1}(W_2)=F$ and $d_X(x,W_1)=d_{Q_2}(q_{W_2}(x),c_2)$ for all $x\in W_2$. Furthermore, the singular directions $\R_{W_1}$ and $\R_{W_2}$ in $F$ are distinct ($\alpha_F:=\angle(\R_{W_1},\R_{W_2})\in(0,\frac{\pi}{2}]$): otherwise, the complete totally geodesic parallel set $P(\eta)$ of a common singular line $\eta\subset F$ would contain both orthogonal hypersurfaces $W_1$ and $W_2$, giving $\dim T_p P(\eta)=4$, so $P(\eta)=X$ would split an $\R$-factor, contradicting irreducibility of $X$.
\item Every $F\in\cF_{\mathrm{iso}}$ is disjoint from every wall $W\in\cW$ (distinct maximal higher-rank submanifolds of type $\E^2$ meet in at most a point, and $3$-flats are disjoint from all other maximal higher-rank submanifolds; \cite[Theorem~2.6]{Xie04}, \cite[\S2, p.~4]{Hin05}). Combining this intersection classification with \cite[\S2, p.~4]{Hin05} and the classification of connected components of $\partial_T X$ \cite[Theorem~2.7]{Xie04} shows that for every $F\in\cF_{\mathrm{iso}}$, $\partial_\infty F$ is a connected component of the Tits boundary $\partial_T X$.
\item \textbf{Local finiteness, finitely many intersecting-pair orbits, and reduction to intersecting walls:} Fix representative submanifolds $M_1,\dots,M_r$ for the finitely many $\Gamma$-orbits in $\cW\cup\cF_{\mathrm{iso}}$, and compact fundamental sets $K_j\subset M_j$ for $\Stab_\Gamma(M_j)$. Any translate $\gamma M_j$ meeting a bounded ball $B_X(x,R)$ satisfies $\gamma k\in B_X(x,R)$ for some $k\in K_j$ (after adjusting $\gamma$ in $\gamma\Stab_\Gamma(M_j)$), so properness of $\Gamma\curvearrowright X$ implies that $\cW\cup\cF_{\mathrm{iso}}$ is \emph{locally finite}: every bounded ball in $X$ meets only finitely many members of $\cW\cup\cF_{\mathrm{iso}}$. In particular, translating an intersection point of any intersecting pair $(W_1,W_2)$ into a fixed compact fundamental domain $K_0\subset X$ for $\Gamma$ shows that there are only finitely many $\Gamma$-orbits of intersecting wall pairs $(W_1,W_2)$ (since only finitely many walls meet $K_0$).

If no two distinct walls in $\cW$ intersect (in particular if $\cW=\emptyset$), then by Hummel--Schroeder \cite{HS98} and Hindawi \cite[Corollary~1.2]{Hin05}, $\partial_T X$ contains no nonstandard components and $\Gamma=\pi_1(M^4)$ is hyperbolic relative to the stabilizers of a finite set of representatives of maximal higher-rank submanifolds. Each such stabilizer acts geometrically on $\E^2$, $\E^3$, or $Q\times\R$, which (after multiplying $\E^2$ by $\R$) has $\dimAN\le 3$ by Papasoglu--Swenson \cite[Theorem~4.4]{PS26b} and therefore lies in $\CODH$ by Proposition~\ref{prop:qi-asdim}(2); hence $X\in\CODH$ by Corollary~\ref{cor:relhyp}. \textbf{Assume henceforth that $X$ is irreducible, of rank~$1$, and has at least one pair of intersecting walls.} Then the singular angle $\alpha_F\in(0,\frac{\pi}{2}]$ takes finitely many strictly positive values modulo $\Gamma$, so $\alpha_{\min}:=\min_F \alpha_F>0$ is well-defined.
\item \textbf{Positive separation constants:} By local finiteness, if $W_{1,n},W_{2,n}\in\cW$ were disjoint with $d_X(W_{1,n},W_{2,n})\to 0$, translating nearly realizing points into $K_0$ would stabilize $W_{1,n},W_{2,n}$ to two disjoint closed walls with $d_X(W_1,W_2)=0$ realized in a compact ball, contradiction; similarly, if $d_X(W_{1,n}\cap W_{2,n},W_{3,n})\to 0$ for distinct walls, local finiteness produces three distinct walls sharing a limit point, contradicting~\textup{(3)}. Hence
\[
  d_{\min}^{\mathrm{disj}}(\cW)\;:=\;\inf_{\substack{W_1,W_2\in\cW\\ W_1\cap W_2=\emptyset}} d_X(W_1,W_2)\;>\;0,
  \qquad
  \epsilon_0\;:=\;\inf_{\substack{W_1,W_2,W_3\in\cW\text{ distinct}\\ W_1\cap W_2\neq\emptyset}} d_X(W_1\cap W_2,W_3)\;>\;0
\]
(with $d_{\min}^{\mathrm{disj}}(\cW):=+\infty$ if every two walls intersect), and we set
\[
  \delta\;:=\;\frac{1}{8}\min\bigl(\epsilon_0,\,d_{\min}^{\mathrm{disj}}(\cW),\,1\bigr)\;>\;0.
\]
For $W=Q\times\R\in\cW$, let $\cF(W):=\{W\cap W' : W'\in\cW\setminus\{W\},\;W'\cap W\neq\emptyset\}$ denote its family of crossing $2$-flats (pairwise separated by $\ge\epsilon_0\ge 8\delta$), and write $\pi_W(x)=(q_W(x),z_W(x))\in Q\times\R$.
\end{enumerate}

\begin{lemma}[Geometric obstructions, parallel-line collapse, strong contraction of $\cF_{\mathrm{iso}}$, and multiplicity-$1$ uniqueness]\label{lem:4man-basic}
In the setup above:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{No perpendicular flat half-planes along singular directions.} Let $W=Q\times\R\in\cW$ and let $\eta\subset W$ be a complete geodesic line whose absolute $\R$-slope in $W$ is $\ge\cos(\frac{\alpha_{\min}}{3})$. Then $\eta$ bounds no Euclidean flat half-plane $\R\times[0,\infty)$ leaving $W$ perpendicularly. In particular, there is no complete geodesic line $\gamma\subset X\setminus W$ staying at constant positive distance $d>0$ from $W$ whose projection $\pi_W(\gamma)\subset W$ has absolute $\R$-slope $\ge\cos(\frac{\alpha_{\min}}{3})$ (nor with $\frac{d}{dt}b_{\xi^+}(\gamma(t))\equiv -1$ for a pole $\xi^+$ of $W$).
\item \textbf{Asymptotic singular-wall collapse.} Let $\gamma_n:[-A_n,A_n]\to X$ be unit-speed geodesic segments and $W_n\in\cW$ walls with poles $\xi_n^+\in\partial_\infty W_n$ such that $d_X(\gamma_n(t),W_n)\le S_n$ for all $t\in[-A_n,A_n]$ (with $S_n/A_n\to 0$) and $\sup_{t\in[-A_n,A_n]}\bigl|\frac{d^+}{dt}b_{\xi_n^+}(\gamma_n(t))+1\bigr|\to 0$. Then $d_X(\gamma_n(0),W_n)\to 0$.
\item \textbf{Uniform strong contraction of $\cF_{\mathrm{iso}}$.} There exists $D_1=D_1(M^4)>0$ such that for every $F\in\cF_{\mathrm{iso}}$ and every geodesic segment $[p,q]$ disjoint from $N_{D_1}(F)$, we have $d_X(\pi_F(p),\pi_F(q))\le D_1$. Consequently, every $F\in\cF_{\mathrm{iso}}$ is $D_{\mathrm{iso}}$-strongly contracting with $D_{\mathrm{iso}}:=4D_1$.
\item \textbf{Multiplicity-$1$ uniqueness of singularly aligned walls.} For every $M\ge 1$, there exist $\epsilon_*=\epsilon_*(M^4,M)>0$, $L_0=L_0(M^4,M)<\infty$, and $R_0\ge 16$ such that for all $R\ge R_0$ and every geodesic segment $\gamma:[0,h]\to X$ with $h\ge L_0 R$, at most one wall $W\in\cW$ satisfies
\[
  d_X(\gamma(0),W)\;\le\; MR, \qquad d_X(\gamma(h),W)\;\le\; MR, \qquad \bigl|z_W(\gamma(h))-z_W(\gamma(0))\bigr|\;\ge\;(1-\epsilon_*)h.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} Suppose $\eta\subset W$ bounds a flat half-plane $\R\times[0,\infty)$ leaving $W$ perpendicularly. By real-analyticity of the metric of $X$, the unit parallel normal Jacobi field along $\eta$ defining this flat half-plane extends to all of $\eta$ and spans a complete totally geodesic $2$-flat $F\subset X$ containing $\eta$ and perpendicular to $W$ (equivalently, $F\subset P(\eta)$, which is complete and totally geodesic \cite{AS96,Xie04}). Let $M_{\max}\in\cF_{\mathrm{iso}}\cup\cW$ be a maximal higher-rank submanifold containing $F$. Since $F\cap W\supset\eta$ and $F\perp W$, we have $M_{\max}\neq W$ and $M_{\max}\notin\cF_{\mathrm{iso}}$, so $M_{\max}=W'=Q'\times\R_{W'}\in\cW$ intersects $W$ perpendicularly along $F_0:=W\cap W'=c'\times\R_{W'}$, with $\eta\subset F\cap W\subset F_0$. Because $\angle(\R_W,\R_{W'})=\alpha_{F_0}\ge\alpha_{\min}$ in $F_0$, $\eta$ makes angle $\ge\frac{2}{3}\alpha_{\min}>0$ with $\R_{W'}$. Since $Q'$ contains no flat strip, $P_{W'}(\eta)=F_0\subset W$, forcing $F\subseteq P_{W'}(\eta)=F_0\subseteq W$, contradicting $F\perp W$. The final assertion follows by the Sandwich Lemma for convex sets \cite[Exercise~II.2.12(2)]{BH99}: $\gamma$ and $\pi_W(\gamma)$ bound a flat strip $\R\times[0,d]$ leaving $W$ orthogonally, whose parallel normal field along $\pi_W(\gamma)$ extends by real-analyticity of $X$ to a perpendicular flat half-plane (and $\frac{d}{dt}b_{\xi^+}(\gamma)\equiv -1$ implies $\gamma(+\infty)=\xi^+$, so $\pi_W(\gamma)$ is a singular geodesic of $W$).

\textup{(2)} Suppose along a subsequence that $D_n:=d_X(\gamma_n(0),W_n)\ge\eta_0>0$. Pass to a further subsequence:
\begin{itemize}[leftmargin=*]
\item \emph{Subcase \textup{(a)} ($D_n\in[\eta_0,M_0]$ bounded):} Put $L_n:=(A_n/S_n)^{1/2}\to\infty$ ($L_n\le A_n$). By convexity of $f_n(t):=d_X(\gamma_n(t),W_n)$ on $[-A_n,A_n]$, $|f_n(t)-D_n|\le\frac{L_n}{A_n}(S_n+M_0)\to 0$ uniformly on $[-L_n,L_n]$. Choose $g_n\in\Gamma$ mapping $\gamma_n(0)$ into $K_0$; then $g_n W_n$ meets the bounded ball $N_{M_0+1}(K_0)$, so by local finiteness of $\cW$, passing to a subsequence stabilizes $g_n W_n=\overline{W}$ and $g_n\xi_n^+=\bar{\xi}^+$ (only two poles per wall). Since the normalized Busemann functions $b_{g_n\xi_n^+}(\cdot)-b_{g_n\xi_n^+}(g_n\gamma_n(0))$ converge uniformly on compacts to $b_{\bar{\xi}^+}(\cdot)-b_{\bar{\xi}^+}(\bar{\gamma}(0))$, we obtain a complete geodesic line $\bar{\gamma}$ at constant distance $D_\infty=\lim D_n\ge\eta_0>0$ from $\overline{W}$ with $\frac{d}{dt}b_{\bar{\xi}^+}(\bar{\gamma})\equiv -1$, contradicting~\textup{(1)}.
\item \emph{Subcase \textup{(b)} ($D_n\to+\infty$, with $D_n\le S_n\ll A_n$):} Put $p_n:=\gamma_n(0)$, $w_n:=\pi_{W_n}(p_n)$, and let $u_n:\R\to W_n$ be the singular $\R$-fiber through $w_n=u_n(0)$ oriented toward $\xi_n^+$. For every fixed $C>0$, convexity on $[-A_n,A_n]$ gives $f_n(\pm CD_n)=D_n(1+O(CS_n/A_n))=D_n(1+o(1))$. In the rescaled asymptotic cone $X_\omega=\Cone_\omega(X,w_n,D_n^{-1})$, the limit line $\gamma_\omega$ satisfies $d_{X_\omega}(\gamma_\omega(t),(W_n)_\omega)\equiv 1$; by the Sandwich Lemma \cite[Exercise~II.2.12(2)]{BH99}, $q_\omega(t):=\pi_{(W_n)_\omega}(\gamma_\omega(t))$ is a unit-speed geodesic line spanning an isometric Euclidean strip $\R\times[0,1]$ with $\gamma_\omega$. Define the $1$-Lipschitz limit function $b_\omega(x_\omega):=\lim_\omega D_n^{-1}(b_{\xi_n^+}(x_n)-b_{\xi_n^+}(w_n))$ on $X_\omega$; then $b_\omega|_{(W_n)_\omega}=-z_{(W_n)_\omega}$ (taking $z_{W_n}(w_n)=0$) and $b_\omega(\gamma_\omega(t))-b_\omega(\gamma_\omega(0))=-t$ for all $t\in\R$. Since $d_{X_\omega}(\gamma_\omega(t),q_\omega(t))=1$, we obtain $|z_{(W_n)_\omega}(q_\omega(t))-t|\le 2$ for all $t\in\R$, forcing $q_\omega\equiv u_\omega$. In particular, $d_X(p_n,u_n(\pm D_n))=\sqrt{2}\,D_n(1+o(1))$, giving $\tilde{\angle}_{w_n}(p_n,u_n(\pm D_n))\to\frac{\pi}{2}$. By convexity of $W_n$ and monotonicity of $\CAT(0)$ comparison angles \cite[Proposition~II.1.7(4)]{BH99}, for every fixed $r,L>0$,
\[
  \frac{\pi}{2}\;\le\;\angle_{w_n}\bigl(p_n,u_n(\pm L)\bigr)\;\le\;\tilde{\angle}_{w_n}\bigl([w_n,p_n](r),u_n(\pm L)\bigr)\;\le\;\tilde{\angle}_{w_n}\bigl(p_n,u_n(\pm D_n)\bigr)\;\longrightarrow\;\frac{\pi}{2}.
\]
Translating $w_n$ into $K_0$ and stabilizing $g_n W_n=\overline{W}$ by local finiteness yields a perpendicular ray $\beta_\infty:[0,\infty)\to X$ and singular $\R$-fiber $u_\infty:\R\to\overline{W}$ with $\tilde{\angle}_{w_\infty}(\beta_\infty(r),u_\infty(\pm L))=\frac{\pi}{2}$ for all $r,L>0$; by the Flat Triangle Lemma \cite[Proposition~II.2.9]{BH99}, they span an isometric Euclidean half-plane $[0,\infty)\times\R$ leaving $\overline{W}$ perpendicularly along $u_\infty$, contradicting~\textup{(1)}.
\end{itemize}

\textup{(3)} We adapt the self-contained Tits-boundary argument of Hindawi \cite[Proposition~3.3 and Lemma~3.5]{Hin05} (which requires only that $\partial_\infty F$ be a connected component of $\partial_T X$, true for every $F\in\cF_{\mathrm{iso}}$ regardless of wall intersections). First recall \cite[Proposition~3.3]{Hin05}: if $c\in X$ and $x_n,y_n\in X$ converge in $\overline{X}=X\cup\partial_\infty X$ to $\xi_x,\xi_y\in\partial_\infty X$ with $d_X(c,[x_n,y_n])\to\infty$, then $d_T(\xi_x,\xi_y)\le\pi$ (otherwise a geodesic line $\sigma$ joining $\xi_y$ to $\xi_x$ satisfies $d_X(\sigma(0),[x_n,y_n])\to\infty$ as well, forcing $\sigma$ to lie in flat strips of arbitrarily large width, hence a flat half-plane, giving $d_T(\xi_x,\xi_y)=\pi$).

Now suppose the first assertion fails. Since $\cF_{\mathrm{iso}}$ has finitely many $\Gamma$-orbits of closed cocompact flats, after passing to a subsequence and translating by $\Gamma$ we may fix a single $F\in\cF_{\mathrm{iso}}$ and geodesic segments $[p_n,q_n]$ disjoint from $N_n(F)$ with $d_X(\pi_F(p_n),\pi_F(q_n))\ge n$, and translate by $\Stab_\Gamma(F)$ so that $\pi_F(p_n)$ stays in a compact fundamental domain of $F$. Passing to a further subsequence, $\pi_F(p_n)\to c\in F$, $\pi_F(q_n)\to\eta\in\partial_\infty F$, $p_n\to\xi_p\in\partial_\infty X$, and $q_n\to\xi_q\in\partial_\infty X$. Because $d_X(c,[p_n,q_n])\ge d_X([p_n,q_n],F)\ge n\to\infty$, we have $d_T(\xi_p,\xi_q)\le\pi$. Moreover, by convexity of $F$, $\angle_{\pi_F(q_n)}(c,q_n)\ge\frac{\pi}{2}$, so every point $z\in[\pi_F(q_n),q_n]$ satisfies $d_X(c,z)\ge d_X(c,\pi_F(q_n))\ge n-1\to\infty$, yielding $d_T(\xi_q,\eta)\le\pi$. Hence $\xi_p$ lies in the same connected component of $\partial_T X$ as $\eta\in\partial_\infty F$, forcing $\xi_p\in\partial_\infty F$ by Setup~\textup{(4)}. Because $F$ is closed and convex, the ray $[c,\xi_p)$ lies in $F$; yet $[c,\xi_p)=\lim[\pi_F(p_n),p_n]$ makes angle $\ge\frac{\pi}{2}$ with every ray in $F$ from $c$, a contradiction. This proves the existence of $D_1>0$.

For strong contraction, let $B_X(z,r)$ be any closed ball disjoint from $F\in\cF_{\mathrm{iso}}$ and let $x\in B_X(z,r)$. If $d_X(z,F)\le 2D_1$, then $d_X(\pi_F(z),\pi_F(x))\le d_X(z,x)\le r<2D_1$. If $d_X(z,F)>2D_1$ and $[z,x]$ misses $N_{D_1}(F)$, then $d_X(\pi_F(z),\pi_F(x))\le D_1$. Otherwise, let $w\in[z,x]$ be the first point with $d_X(w,F)=D_1$; for every $w'\in[z,w)$, $[z,w']$ misses the closed neighborhood $N_{D_1}(F)$, so $d_X(\pi_F(z),\pi_F(w'))\le D_1$, and letting $w'\to w$ gives $d_X(\pi_F(z),\pi_F(w))\le D_1$, while $d_X(w,x)=d_X(z,x)-d_X(z,w)<d_X(z,F)-(d_X(z,F)-D_1)=D_1$ (giving $d_X(\pi_F(w),\pi_F(x))<D_1$). Thus $\diam(\pi_F(B_X(z,r)))\le 4D_1=:D_{\mathrm{iso}}$.

\textup{(4)} Suppose along $R_n\to\infty$, $h_n/R_n\to\infty$, and $\epsilon_n\to 0$, two distinct walls $W_{1,n}\neq W_{2,n}\in\cW$ satisfy the bounds for $\gamma_n:[0,h_n]\to X$ (with poles $\xi_{i,n}^+$ chosen so $z_{W_{i,n}}(\gamma_n(h_n))-z_{W_{i,n}}(\gamma_n(0))\ge(1-\epsilon_n)h_n$). Since $b_{\xi_{i,n}^+}|_{W_{i,n}}=-z_{W_{i,n}}+\mathrm{const}$ and $d_X(\gamma_n(0),W_{i,n}),d_X(\gamma_n(h_n),W_{i,n})\le MR_n$, the convex $1$-Lipschitz function $\phi_i(t):=b_{\xi_{i,n}^+}(\gamma_n(t))$ satisfies $\phi_i(h_n)-\phi_i(0)\le-(1-\tilde{\epsilon}_n)h_n$ with $\tilde{\epsilon}_n:=\epsilon_n+2MR_n/h_n\to 0$. For every $t\in[0,\frac{1}{2}h_n]$, $\phi_i(t)-\phi_i(0)\ge -t$ gives
\[
  -1\;\le\;\phi'_{i,+}(t)\;\le\;\frac{\phi_i(h_n)-\phi_i(t)}{h_n-t}\;\le\;-1+2\tilde{\epsilon}_n\;=\;-1+o(1) \qquad (i=1,2).
\]
Applying~\textup{(2)} to $\gamma_n$ centered at $t_0:=\frac{1}{4}h_n$ on $[0,\frac{1}{2}h_n]$ (with $S_n=MR_n$ and $A_n=\frac{1}{4}h_n$, $S_n/A_n\to 0$) yields $d_X(\gamma_n(t_0),W_{i,n})\to 0$ ($i=1,2$), and likewise at $t_0\pm L$ for every fixed $L>0$. Translating $\gamma_n(t_0)$ into $K_0$ by $g_n\in\Gamma$, local finiteness of $\cW$ stabilizes $g_n W_{1,n}=\overline{W}_1\neq\overline{W}_2=g_n W_{2,n}$ and their poles $g_n\xi_{i,n}^+=\bar{\xi}_i^+$, while $\gamma_n(t_0+\cdot)$ converges to a complete line $\bar{\gamma}\subset\overline{W}_1\cap\overline{W}_2$ with $\frac{d}{dt}b_{\bar{\xi}_i^+}(\bar{\gamma})\equiv -1$ ($i=1,2$). Thus $\bar{\xi}_1^+=\bar{\gamma}(+\infty)=\bar{\xi}_2^+$, contradicting $\alpha_{\min}>0$.
\end{proof}

\begin{lemma}[Two-sided real-analytic wall and singular-direction localization]\label{lem:4man-loc}
Let $\sigma_{0,n},\dots,\sigma_{N_n,n}:[-T_n^-,T_n^+]\to X$ be unit-speed geodesic segments with $s_n\to\infty$, $N_n\to\infty$, and $T_n^\pm/s_n\to\infty$, such that for all $t\in[-T_n^-,T_n^+]$ and all $i\neq j$,
\[
  d_X\bigl(\sigma_{i,n}(t),\sigma_{0,n}(t)\bigr)\;\le\;2s_n,
  \qquad
  d_X\bigl(\sigma_{i,n}(t),\sigma_{j,n}(t)\bigr)\;\ge\;\frac{s_n}{4},
\]
and there exists a $1$-Lipschitz function $b_n:X\to\R$ with $b_n(\sigma_{i,n}(t))=t$ for all $i,t$. Then along any subsequence there exists a wall $W_n\in\cW$ with a pole $\xi_n^+\in\partial_\infty W_n$ such that
\[
  d_X\bigl(\sigma_{0,n}(0),\,W_n\bigr)\;\longrightarrow\;0 \qquad\text{and}\qquad \frac{d}{dt}b_{\xi_n^+}\bigl(\sigma_{0,n}(t)\bigr)\Big|_{t=0}\;\longrightarrow\;-1.
\]
\end{lemma}

\begin{proof}
In the asymptotic cone $X_\omega=\Cone_\omega(X,\sigma_{0,n}(0),s_n^{-1})$, $\sigma_{0,n}$ converges to a complete geodesic line $\gamma_\omega$ and $\sigma_{i,n}$ converge to parallel lines $\gamma_i(\tau)=(\tau,y_i^\omega)\in P(\gamma_\omega)\cong\R\times Y_\omega$ (exact Busemann alignment from $b_n(\sigma_{i,n}(t))=t$) with $\{y_i^\omega\}$ an infinite $\frac{1}{4}$-separated subset of $\overline{B}_{Y_\omega}(y_0^\omega,2)$. For $i,j\in\{0,\dots,N_n\}$, $u\in[0,1]$, and $t\in[-T_n^-,T_n^+]$, let $\Sigma_{i,j,n}(u,t)\in X$ denote the point at fraction $u$ along the geodesic segment $[\sigma_{i,n}(t),\sigma_{j,n}(t)]$.

\emph{Step 0 (Uniform wall-adherence of all geodesic homotopies and exclusion of $\cF_{\mathrm{iso}}$).} We claim that
\[
  \tilde{\epsilon}_n \;:=\; \sup_{i,j\in\{0,\dots,N_n\}}\;\sup_{u\in[0,1]}\;\sup_{t\in[-\frac{1}{2}T_n^-,\frac{1}{2}T_n^+]}\; d_X\!\left(\Sigma_{i,j,n}(u,t),\,\bigcup_{W\in\cW} W\right) \;\longrightarrow\; 0.
\]
Suppose to the contrary that along a subsequence, there exist $x_n=\Sigma_{i_n,j_n,n}(u_n,t_n)$ ($t_n\in[-\frac{1}{2}T_n^-,\frac{1}{2}T_n^+]$) with $d_X(x_n,\bigcup_{W\in\cW} W)\ge\eta_0>0$ (if $i_n=j_n$, pick any $j'_n\neq i_n$ and set $u_n=0$). Put $A_n:=\sigma_{i_n,n}(t_n)$, $B_n:=\sigma_{j_n,n}(t_n)$, and by symmetry assume $a_n:=d_X(x_n,A_n)\le d_X(x_n,B_n)$ (with $d_X(A_n,B_n)\in[\frac{s_n}{4},4s_n]$). In $\Cone_\omega(X,A_n,s_n^{-1})$, the shifted geodesics $\sigma_{i_n,n}(t_n+\cdot)$ and $\sigma_{j_n,n}(t_n+\cdot)$ (defined on $[-\frac{1}{2}T_n^-,\frac{1}{2}T_n^+]$ with half-lengths $\gg s_n$) bound an exact Euclidean strip $[0,\lambda]\times\R$ ($\lambda\in[\frac{1}{4},4]$), so for every fixed $M'>0$, $\tilde{\angle}_{A_n}(B_n,\sigma_{i_n,n}(t_n\pm M's_n))\to\frac{\pi}{2}$. Passing to a subsequence:
\begin{itemize}[leftmargin=*]
\item \emph{Case 0a ($a_n$ bounded, say $a_n\to c\ge 0$):} Translating $A_n$ into $K_0$ by $g_n\in\Gamma$ gives a complete line $\gamma_\infty=\lim g_n\circ\sigma_{i_n,n}(t_n+\cdot)$ and a ray $\beta_\infty=\lim g_n([A_n,B_n])$ whose comparison angles at $A_n$ to $\sigma_{i_n,n}(t_n\pm M's_n)$ converge to $\frac{\pi}{2}$. By $\CAT(0)$ angle monotonicity \cite[Proposition~II.1.7(4)]{BH99} and the Flat Sector Theorem \cite[II.9.9]{BH99}, $\gamma_\infty$ and $\beta_\infty$ span a complete Euclidean flat half-plane $\R\times[0,\infty)$ containing $\lim g_n(x_n)=\beta_\infty(c)$; by real-analyticity of $X$, the parallel normal field along $\gamma_\infty$ defining this half-plane extends to span a complete totally geodesic $2$-flat $F_\infty\ni\lim g_n(x_n)$.
\item \emph{Case 0b ($a_n\to+\infty$, whether $a_n\asymp s_n$ or $a_n=o(s_n)$):} Set $C_n^\pm:=\sigma_{i_n,n}(t_n\pm a_n)$ and $E_n:=[A_n,B_n](2a_n)$ (so $x_n$ is the midpoint of $[A_n,E_n]$). Choosing $M'=4$ (so $M's_n\ge a_n$), $\CAT(0)$ angle monotonicity at $A_n$ \cite[Proposition~II.1.7(4)]{BH99} gives $\tilde{\angle}_{A_n}(C_n^\pm,x_n)\le\tilde{\angle}_{A_n}(\sigma_{i_n,n}(t_n\pm 4s_n),B_n)\to\frac{\pi}{2}$ and $\tilde{\angle}_{A_n}(C_n^\pm,E_n)\le\tilde{\angle}_{A_n}(\sigma_{i_n,n}(t_n\pm 4s_n),B_n)\to\frac{\pi}{2}$. Since $\angle_{A_n}(C_n^-,C_n^+)=\pi$, the triangle inequality for angles at $A_n$ forces $\tilde{\angle}_{A_n}(C_n^-,x_n)\to\frac{\pi}{2}$ and $\tilde{\angle}_{A_n}(C_n^-,E_n)\to\frac{\pi}{2}$, whence $d_X(C_n^-,x_n)=\sqrt{2}\,a_n(1+o(1))$ and $d_X(C_n^-,E_n)=\sqrt{5}\,a_n(1+o(1))$. By the Euclidean Law of Cosines, $\tilde{\angle}_{x_n}(A_n,C_n^-)\to\frac{\pi}{4}$ and $\tilde{\angle}_{x_n}(E_n,C_n^-)\to\frac{3\pi}{4}$ (sum $=\pi$). Translating $x_n$ into $K_0$ by $g_n\in\Gamma$, since $\angle_{x_n}(A_n,E_n)=\pi$, $\CAT(0)$ angle monotonicity and the Flat Triangle Lemma \cite[Proposition~II.2.9]{BH99} show that the complete line $\alpha_\infty:=\lim g_n([A_n,E_n])$ and the ray $\lim g_n([x_n,C_n^-])$ span two Euclidean sectors of angles $\frac{\pi}{4}$ and $\frac{3\pi}{4}$ forming an isometric Euclidean flat half-plane containing $x_\infty=\lim g_n(x_n)$, which by real-analyticity of $X$ extends to a complete totally geodesic $2$-flat $F_\infty\ni x_\infty$.
\end{itemize}

Since $d_X(x_n,\bigcup_{W\in\cW} W)\ge\eta_0>0$, the maximal higher-rank submanifold $M_\infty\supset F_\infty$ cannot belong to $\cW$, so $M_\infty\in\cF_{\mathrm{iso}}$. Put $M_n:=g_n^{-1}M_\infty\in\cF_{\mathrm{iso}}$, and let $D_1>0$ and $D_{\mathrm{iso}}=4D_1$ be the constants from Lemma~\ref{lem:4man-basic}(3). Consider $\alpha_n:=[A_n,B_n]\ni x_n$:
\begin{itemize}[leftmargin=*]
\item If $d_X(A_n,M_n)\le 2D_1$, let $[-a_n^-,a_n^+]$ be the maximal interval of $\sigma_{i_n,n}(t_n+\cdot)$ in $N_{2D_1}(M_n)$. We verify that $a_n^\pm\to+\infty$: in Case~0a this holds immediately since $g_n\circ\sigma_{i_n,n}(t_n+\cdot)\to\gamma_\infty\subset M_\infty$; in Case~0b, if $d_X(C_n^-,M_n)\le 2D_1$ then convexity of $M_n$ gives $a_n^-\ge a_n\to\infty$, whereas if $d_X(C_n^-,M_n)>2D_1$, then the last points $p_n\in[A_n,C_n^-]$ and $q_n\in[x_n,C_n^-]$ in $N_{2D_1}(M_n)$ both satisfy $d_X(\cdot,\pi_{M_n}(C_n^-))\le 3D_1$ by Lemma~\ref{lem:4man-basic}(3) (applied to $[p_n,C_n^-]$ and $[q_n,C_n^-]$ outside $N_{D_1}(M_n)$), so $d_X(p_n,q_n)\le 6D_1=o(a_n)$; because the angle equalities established in Case~0b force the $a_n^{-1}$-rescaled limit $\triangle(A_\omega,x_\omega,C_\omega^-)$ to be an actual flat Euclidean $45^\circ$--$45^\circ$--$90^\circ$ triangle (whose sides $[A_\omega,C_\omega^-]$ and $[x_\omega,C_\omega^-]$ intersect only at $C_\omega^-$), this forces $d_X(p_n,C_n^-)=o(a_n)$ and hence $a_n^-\ge(1-o(1))a_n\to+\infty$ (and symmetrically $a_n^+\to+\infty$ via $C_n^+$). Now, if both $a_n^\pm/s_n\to\infty$, then $\gamma_{i_n}\subset(M_n)_\omega$ in $\Cone_\omega(X,A_n,s_n^{-1})$; since $M_n$ is $D_{\mathrm{iso}}$-strongly contracting, $(M_n)_\omega$ is $0$-strongly contracting in $X_\omega$, forcing every parallel line $\gamma_k$ into $(M_n)_\omega\cong\R^2$ or $\R^3$, contradicting infinitely many $\frac{1}{4}$-separated points in $\overline{B}_{Y_\omega}(y_0^\omega,2)$. If instead say $a_n^+=O(s_n)$ (still $\ll T_n^\pm$), then because $a_n^++a_n^-\to+\infty$, translating the exit point $\sigma_{i_n,n}(t_n+a_n^+)$ into $K_0$ and stabilizing $M^*\in\cF_{\mathrm{iso}}$ by local finiteness yields a complete line $\gamma^*_\infty$ with $d_X(\gamma^*_\infty(0),M^*)=2D_1>0$ and $\gamma^*_\infty((-\infty,0])\subset N_{2D_1}(M^*)$ (hence $\gamma^*_\infty(-\infty)\in\partial_\infty M^*$) and lying in a $2$-flat $F^*$ (by Case~0a shifted by $a_n^+=O(s_n)\ll T_n^\pm$). Since $\partial_\infty M^*$ is a connected component of $\partial_T X$, we have $\partial_\infty F^*\subseteq\partial_\infty M^*$, so $d_X(\cdot,M^*)$ is bounded and convex on $F^*$, hence constant; by real-analyticity of $X$, the resulting positive-width flat strip $F^*\times[0,2D_1]$ extends inside the complete totally geodesic parallel set $P(F^*)$ to a $3$-flat intersecting $M^*$, contradicting maximality/disjointness of $M^*\in\cF_{\mathrm{iso}}$.
\item If instead $d_X(A_n,M_n)>2D_1$, let $q_n\in[x_n,A_n]\subset\alpha_n$ be the unique point with $d_X(q_n,M_n)=2D_1$. Since $g_n(x_n)\to x_\infty\in F_\infty\subseteq M_\infty$ and $g_n([x_n,A_n])$ converges to a geodesic ray inside $F_\infty\subseteq M_\infty$, we have $d_X(x_n,q_n)\to+\infty$. Translating $q_n$ into $K_0$ and stabilizing $M^*\in\cF_{\mathrm{iso}}$ by local finiteness yields $d_X(q_\infty,M^*)=2D_1>0$, a limit ray $\alpha^*_\infty((-\infty,0])\subset N_{2D_1}(M^*)$ (so $\alpha^*_\infty(-\infty)\in\partial_\infty M^*$), and---since $q_n\in\alpha_n$ also satisfies Cases~0a--0b above---a complete $2$-flat $F^*\supset\alpha^*_\infty$ with $\partial_\infty F^*\cap\partial_\infty M^*\neq\emptyset$, yielding the exact same contradiction.
\end{itemize}
Thus $\tilde{\epsilon}_n\to 0$.

\emph{Step 1 (Single-wall bounded-distance case --- full uniform window).} We prove that if there exists any sequence of walls $W'_n\in\cW$ such that $\gamma_\omega$ stays at bounded distance from $(W'_n)_\omega$ on all of $\R$ (i.e., after passing to a subsequence there exist $C\ge 1$ and $A_n\le\frac{1}{2}\min(T_n^-,T_n^+)$ with $A_n/s_n\to\infty$ and $\sup_{|t|\le A_n} d_X(\sigma_{0,n}(t),W'_n)\le Cs_n$), then along a further subsequence there exist a wall $W^*_n\in\cW$ (with poles $\xi_n^\pm\in\partial_\infty W^*_n$) and $\tilde{B}_n\in(0,\frac{1}{4}A_n]$ with $\tilde{B}_n/s_n\to\infty$ such that
\begin{align*}
  &\sup_{|t|\le\tilde{B}_n} d_X\bigl(\sigma_{0,n}(t),W^*_n\bigr)\;\le\;(C+5)s_n, \\
  &\sup_{\substack{0\le i\le N_n\\ |t|\le\tilde{B}_n}}
  \left(\Bigl|\frac{d^+}{dt}b_{\xi_n^+}(\sigma_{i,n}(t))+1\Bigr|+\Bigl|\frac{d^+}{dt}b_{\xi_n^-}(\sigma_{i,n}(t))-1\Bigr|\right)\;\longrightarrow\;0,
\end{align*}
and in particular Lemma~\ref{lem:4man-loc} holds at $t=0$ (by Lemma~\ref{lem:4man-basic}(2)).

Let $\xi'_n{}^\pm\in\partial_\infty W'_n$ be the two antipodal poles of $W'_n$. Since $b_{\xi'_n{}^+}(x)+b_{\xi'_n{}^-}(x)\ge 0$ on $X$ (as $\angle_T(\xi'_n{}^+,\xi'_n{}^-)=\pi$) and vanishes on $W'_n$ (after normalizing constants), $1$-Lipschitzness gives $0\le b_{\xi'_n{}^+}(x)+b_{\xi'_n{}^-}(x)\le 2d_X(x,W'_n)\le 2Cs_n$ along $\sigma_{0,n}([-A_n,A_n])$. Letting $\psi_\pm(t):=\frac{d^+}{dt}b_{\xi'_n{}^\pm}(\sigma_{0,n}(t))$ (non-decreasing and in $[-1,1]$), integrating $\psi_++\psi_-$ on $[-A_n,-A_n/2]$ and on $[A_n/2,A_n]$ yields
\[
  \psi_+(-A_n/2)+\psi_-(-A_n/2)\;\ge\;-\frac{4Cs_n}{A_n},
  \qquad
  \psi_+(A_n/2)+\psi_-(A_n/2)\;\le\;\frac{4Cs_n}{A_n},
\]
and hence $0\le(\psi_+(A_n/2)-\psi_+(-A_n/2))+(\psi_-(A_n/2)-\psi_-(-A_n/2))\le 8Cs_n/A_n\to 0$. Passing to a subsequence, there is a constant $\theta\in[0,\pi]$ such that $\psi_\pm(t)\to\mp\cos\theta$ uniformly on $[-\frac{1}{2}A_n,\frac{1}{2}A_n]$. For every $i\in\{0,\dots,N_n\}$ and every $t\in[-\frac{1}{4}A_n,\frac{1}{4}A_n]$, convexity and $1$-Lipschitzness of $b_{\xi'_n{}^\pm}$ together with $d_X(\sigma_{i,n}(u),\sigma_{0,n}(u))\le 2s_n$ give the secant bounds
\begin{align*}
  \frac{b_{\xi'_n{}^\pm}(\sigma_{0,n}(t))-b_{\xi'_n{}^\pm}(\sigma_{0,n}(-\frac{1}{2}A_n))-4s_n}{t+\frac{1}{2}A_n}
  &\;\le\; \frac{d^+}{dt}b_{\xi'_n{}^\pm}(\sigma_{i,n}(t)) \\
  &\;\le\; \frac{b_{\xi'_n{}^\pm}(\sigma_{0,n}(\frac{1}{2}A_n))-b_{\xi'_n{}^\pm}(\sigma_{0,n}(t))+4s_n}{\frac{1}{2}A_n-t},
\end{align*}
whose outer terms both converge uniformly to $\mp\cos\theta$ (since each denominator is $\ge\frac{1}{4}A_n\gg s_n$).
\begin{itemize}[leftmargin=*]
\item \emph{If $|\cos\theta|=1$:} Taking $W^*_n:=W'_n$ (orienting $\xi_n^\pm$ so $\psi_\pm\to\mp 1$) and $\tilde{B}_n:=\frac{1}{4}A_n$ immediately proves the claim (and Lemma~\ref{lem:4man-basic}(2) gives $d_X(\sigma_{0,n}(0),W^*_n)\to 0$).
\item \emph{If $|\cos\theta|<1$ ($\sin\theta>0$):} Inside $(W'_n)_\omega=T_n^\omega\times\R$, any line of $\R$-slope $\cos\theta$ moves at speed $\sin\theta>0$ in the $\R$-tree $T_n^\omega$, so its parallel set in $(W'_n)_\omega$ is a single $2$-flat $c_\omega\times\R\cong\R^2$. Since $\overline{B}_{Y_\omega}(y_0^\omega,2)$ contains infinitely many $\frac{1}{4}$-separated points, at least one parallel line $\gamma_{i_0}$ ($i_0\ge 0$) satisfies $d_{X_\omega}(\gamma_{i_0}(\tau),(W'_n)_\omega)\equiv\rho_0>0$. Setting $B_n:=\sqrt{A_n s_n}$ ($s_n\ll B_n\ll A_n$), convexity of $d_X(\sigma_{i_0,n}(\cdot),W'_n)\le(C+2)s_n$ on $[-A_n,A_n]$ yields $d_X(\sigma_{i_0,n}(t),W'_n)=(\rho_0+o(1))s_n$ uniformly on $[-B_n,B_n]$. For any sequence $t_n\in[-B_n,B_n]$, put $w_n:=w_n(t_n):=\pi_{W'_n}(\sigma_{i_0,n}(t_n))\in W'_n$, $D_n:=d_X(\sigma_{i_0,n}(t_n),W'_n)=(\rho_0+o(1))s_n$, and $v_n:=v_n(t_n):=\pi_{W'_n}(\sigma_{i_0,n}(t_n+D_n))\in W'_n$. In the $D_n^{-1}$-rescaled asymptotic cone at $w_n$, the flat strip $\R\times[0,1]$ between $\gamma_{i_0}$ and $\pi_{(W'_n)_\omega}(\gamma_{i_0})$ gives $d_X(w_n,v_n)=D_n(1+o(1))$ and $d_X(\sigma_{i_0,n}(t_n),v_n)=\sqrt{2}\,D_n(1+o(1))$; moreover, the rescaled Busemann function $b_{\xi'_n{}^+}$ restricts on $(W'_n)_\omega$ to $-z_{(W'_n)_\omega}$ up to an additive constant, and since the two lines stay at constant distance~$1$ apart, both affine functions have the same limiting $\R$-slope $\cos\theta$, so $[w_n,v_n]\subset W'_n$ has $\R$-slope $\cos\theta+o(1)$ (constant along the geodesic in the product $W'_n=Q'_n\times\R$, uniformly over moving centers $t_n\in[-B_n,B_n]$). Hence $\tilde{\angle}_{w_n}(\sigma_{i_0,n}(t_n),v_n)\to\frac{\pi}{2}$, while convexity of $W'_n$ gives $\angle_{w_n}(\sigma_{i_0,n}(t_n),v_n)\ge\frac{\pi}{2}$. By \cite[Propositions~II.1.7(4) and~II.2.9]{BH99}, translating $w_n$ into $K_0$ and stabilizing $W'^\dagger$ by local finiteness yields a perpendicular ray $\beta^\dagger:[0,\infty)\to X$ and a ray $\eta^\dagger_+:[0,\infty)\to W'^\dagger$ of $\R$-slope $\cos\theta$ spanning an isometric flat quarter-plane $[0,\infty)\times[0,\infty)$ leaving $W'^\dagger$ perpendicularly. By real-analyticity of $X$, the unit parallel normal field along $\eta^\dagger_+$ extends to the complete geodesic extension $\eta^\dagger\supset\eta^\dagger_+$, and the flat totally geodesic surface it spans extends to a complete $2$-flat $F^\dagger\perp W'^\dagger$ lying in a crossing wall $W''^\dagger\perp W'^\dagger$ that meets $W'^\dagger$ along $F_0^\dagger:=W'^\dagger\cap W''^\dagger\supset\eta^\dagger$. Since $F^\dagger\neq F_0^\dagger$ are two distinct $2$-flats in $W''^\dagger=Q''^\dagger\times\R_{W''^\dagger}$ containing $\eta^\dagger$ and $Q''^\dagger$ has no flat strips, the parallel set $P_{W''^\dagger}(\eta^\dagger)$ exceeds a single $2$-flat, forcing $\eta^\dagger$ to be a \emph{singular geodesic} $\{q''\}\times\R_{W''^\dagger}$ of $W''^\dagger$! Since $t_n\in[-B_n,B_n]$ was arbitrary, compactness gives first that
\[
  \sup_{t\in[-B_n,B_n]} d_X\!\left(w_n(t),\,\bigcup_{F\in\cF(W'_n)} F\right)\;\longrightarrow\;0.
\]
Because distinct crossing flats in $\cF(W'_n)$ are $\epsilon_0$-separated and $t\mapsto w_n(t)$ is continuous on $[-B_n,B_n]$, there is a single crossing flat $F''_n=W'_n\cap W''_n\in\cF(W'_n)$ ($W''_n\perp W'_n$) such that $\delta_n:=\sup_{t\in[-B_n,B_n]} d_X(w_n(t),F''_n)\to 0$. We now promote the compact-scale tangent convergence to a uniform growing-scale Euclidean chord displacement bound on $[-B_n,B_n-2\rho_0 s_n]$: for each $t\in[-B_n,B_n-2\rho_0 s_n]$, put $\bar{w}_n(t):=\pi_{F''_n}(w_n(t))$, $\bar{v}_n(t):=\pi_{F''_n}(v_n(t))$, and $L_n(t):=d_X(\bar{w}_n(t),\bar{v}_n(t))=D_n(t)(1+o(1))\to+\infty$ uniformly in $t$ (since $d_X(w_n(t),\bar{w}_n(t)),d_X(v_n(t),\bar{v}_n(t))\le\delta_n\to 0$). By $\CAT(0)$ convexity of the distance between the proportional-speed geodesic segments $[w_n(t),v_n(t)]$ and $[\bar{w}_n(t),\bar{v}_n(t)]\subset F''_n$ on $[0,1]$,
\[
  d_X\bigl([w_n(t),v_n(t)](u),\,[\bar{w}_n(t),\bar{v}_n(t)](u)\bigr)\;\le\;\delta_n \qquad (\forall u\in[0,1]).
\]
Evaluating at $u_n(t):=1/L_n(t)\in(0,1)$ sets $\bar{p}_n(t):=[\bar{w}_n(t),\bar{v}_n(t)](u_n(t))=\bar{w}_n(t)+(\bar{v}_n(t)-\bar{w}_n(t))/L_n(t)\in F''_n$ (unit distance~$1$ from $\bar{w}_n(t)$ along the Euclidean chord) and $p_n(t):=[w_n(t),v_n(t)](u_n(t))$ (distance $d_X(w_n(t),v_n(t))/L_n(t)=1+o(1)$ from $w_n(t)$ along $[w_n(t),v_n(t)]$) with $d_X(p_n(t),\bar{p}_n(t))\le\delta_n\to 0$ uniformly in $t$. Along any sequence $t_n\in[-B_n,B_n-2\rho_0 s_n]$, translating $w_n(t_n)$ into $K_0$ by $g_n\in\Gamma$ and passing to a subsequence stabilizing $(W'^\dagger,W''^\dagger,F_0^\dagger)$ sends both $g_n(w_n(t_n))$ and $g_n(\bar{w}_n(t_n))$ to $w^\dagger\in F_0^\dagger$ and sends $g_n(p_n(t_n))$---hence also $g_n(\bar{p}_n(t_n))$---to $\eta^\dagger_+(1)=w^\dagger\pm e_{\R_{W''^\dagger}}$; thus the unit Euclidean displacement vector $dg_n((\bar{v}_n(t_n)-\bar{w}_n(t_n))/L_n(t_n))=g_n\bar{p}_n(t_n)-g_n\bar{w}_n(t_n)$ converges to $\pm e_{\R_{W''^\dagger}}$. Since $t_n$ was arbitrary, by contradiction $(\bar{v}_n(t)-\bar{w}_n(t))/L_n(t)$ lies within $o(1)$ of $\{\pm e_{\R_{W''_n}}\}$ uniformly over $t\in[-B_n,B_n-2\rho_0 s_n]$, and continuity on the connected interval $[-B_n,B_n-2\rho_0 s_n]$ locks it onto a single pole $\xi''_n{}^+$ of $W''_n$ (with $L_n(t)=D_n(t)(1+o(1))$ uniformly). Stepping forward iteratively by $t_{k+1}:=t_k+D_n(t_k)$ from $-B_n$ until within $2\rho_0 s_n=o(B_n)$ of $+B_n$ and summing the resulting $z_{W''_n}$-increments yields $z_{W''_n}(w_n(B_n))-z_{W''_n}(w_n(-B_n))=2B_n(1-o(1))$. Since $d_X(\sigma_{0,n}(t),w_n(t))\le(C+4)s_n\ll B_n$ on $[-B_n,B_n]$, setting $W^*_n:=W''_n$ (with poles $\xi_n^\pm:=\xi''_n{}^\pm$) gives $d_X(\sigma_{0,n}(t),W^*_n)\le(C+5)s_n$ on $[-B_n,B_n]$ and $b_{\xi_n^\pm}(\sigma_{0,n}(B_n))-b_{\xi_n^\pm}(\sigma_{0,n}(-B_n))=\mp 2B_n(1-o(1))$; convexity and the same secant estimate as above yield the uniform derivative bounds on $[-\tilde{B}_n,\tilde{B}_n]$ with $\tilde{B}_n:=\frac{1}{4}B_n\gg s_n$.
\end{itemize}

\emph{Step 2 (Rectangle unicoherence separation and exclusion of one-sided bounded distance).} We first record an elementary plane-topology fact used twice below: let $R=[0,1]\times[a,b]\cong\overline{\D}^2$, let $f:R\to[0,\infty)$ be continuous, let $U_0$ be a connected component of $\{f<\delta\}$, set $A:=\overline{U_0}$ (closed and connected), and let $V_1$ be a connected component of $R\setminus A$. Then $\Gamma:=\partial_R V_1=A\cap\overline{V_1}$ is a \emph{connected} closed subset of $f^{-1}(\delta)$. Indeed, since $R$ is connected and locally connected, every component $W$ of the open set $R\setminus A$ is open in $R$ and has $\partial_R W\neq\emptyset$ contained in $A$ (hence $A\cup W$ is connected); thus $F_1:=\overline{V_1}$ and $F_2:=R\setminus V_1=A\cup\bigcup_{W\neq V_1}(A\cup W)$ are closed connected subsets with $F_1\cup F_2=R$. Since the closed disk $R\cong\overline{\D}^2$ is unicoherent, $F_1\cap F_2=\partial_R V_1$ is connected, and $\partial_R V_1\subseteq\partial_R A\subseteq\partial_R U_0\subseteq f^{-1}(\delta)$.

Assume henceforth for contradiction that the conclusion of Lemma~\ref{lem:4man-loc} fails along our subsequence. We claim that for every sequence of walls $W_n\in\cW$, $d_{X_\omega}(\gamma_\omega(\tau),(W_n)_\omega)$ is unbounded on both $[0,+\infty)$ and $(-\infty,0]$.

Suppose to the contrary (by symmetry) that $d_{X_\omega}(\gamma_\omega(\tau),(W_n)_\omega)\le C$ for all $\tau\le 0$. Pick $A_n\le\frac{1}{2}T_n^-$ with $A_n/s_n\to\infty$ and $\sup_{t\in[-A_n,0]} d_X(\sigma_{0,n}(t),W_n)\le(C+1)s_n$. Applying the full uniform Step~1 at the midpoint $t_-:=-\frac{1}{2}A_n$ (on the two-sided window $[-A_n,0]$ of half-lengths $\frac{1}{2}A_n\gg s_n$) produces a wall $W^*_n\in\cW$ with poles $\xi_n^\pm$ and $\tilde{B}_n\gg s_n$ such that $d_X(\sigma_{0,n}(t),W^*_n)\le(C+6)s_n$, $\frac{d^+}{dt}b_{\xi_n^+}(\sigma_{i,n}(t))\to -1$, and $\frac{d^+}{dt}b_{\xi_n^-}(\sigma_{i,n}(t))\to +1$ uniformly over all $i\in\{0,\dots,N_n\}$ and all $t\in[t_--\tilde{B}_n,t_-+\tilde{B}_n]$. Applying Lemma~\ref{lem:4man-basic}(2) (using $\xi_n^+$) at $t_-$ and at $t_-+\frac{1}{4}\tilde{B}_n$ to $i_n\in\operatorname{arg\,max}_i d_X(\sigma_{i,n}(\cdot),W^*_n)$ gives $\max_i d_X(\sigma_{i,n}(t_-),W^*_n)\to 0$ and $\max_i d_X(\sigma_{i,n}(t_-+\frac{1}{4}\tilde{B}_n),W^*_n)\to 0$; by convexity and $1$-Lipschitzness of $b_{\xi_n^-}$ (which has non-decreasing right derivative $\le 1$), $\frac{d^+}{dt}b_{\xi_n^-}(\sigma_{i,n}(t))\to +1$ propagates forward uniformly for all $i$ and all $t\in[t_-,\frac{1}{2}T_n^+]$.

Put $r_i^+:=\sup\{t\in[t_-,\frac{1}{2}T_n^+] : d_X(\sigma_{i,n}(t),W^*_n)\le\delta\}$ (note $r_i^+\ge t_-+\frac{1}{4}\tilde{B}_n$, so $r_i^+-t_-\to+\infty$). If $r_0^+/s_n\to+\infty$, then $\gamma_\omega\subset(W^*_n)_\omega$ and Step~1 yields Lemma~\ref{lem:4man-loc}, contradiction. Thus $r_0^+\le C's_n$ along a subsequence, so $r_0^+\in[t_-+\frac{1}{4}\tilde{B}_n,C's_n]\subset[-\frac{1}{2}T_n^-,\frac{1}{4}T_n^+]$ and both $r_0^+-t_-\to\infty$ and $\frac{1}{2}T_n^+-r_0^+\to\infty$. Next we establish a uniform positive exit slope $c_*=c_*(M^4,\delta)>0$: for any sequence of indices $i_n$ whose exit times satisfy $r_{i_n}^+\le\frac{3}{8}T_n^+$ (in particular $i_n=0$), on $[r_{i_n}^+-\frac{\delta}{2},r_{i_n}^++\frac{\delta}{2}]$ we have $d_X(\sigma_{i_n,n}(t),W^*_n)\in[\frac{\delta}{2},\frac{3\delta}{2}]$, so Step~0 and $\epsilon_0\ge 8\delta$-separation connectedness lock $\sigma_{i_n,n}([r_{i_n}^+-\frac{\delta}{2},r_{i_n}^++\frac{\delta}{2}])$ within $\tilde{\epsilon}_n\to 0$ of a single crossing wall $W^{**}_{i_n,n}\perp W^*_n$. Translating $\sigma_{i_n,n}(r_{i_n}^+)$ into $K_0$ and stabilizing $(W^*_\infty,W^{**}_\infty,\xi_\infty^-)$ by local finiteness yields a limit line $\gamma^+_\infty$ with $\gamma^+_\infty([-\frac{\delta}{2},\frac{\delta}{2}])\subset W^{**}_\infty$---hence $\gamma^+_\infty(\R)\subset W^{**}_\infty$ by total geodesicity---and $\gamma^+_\infty(-\infty)=\xi_\infty^-$ (a pole of $W^*_\infty$). Writing $W^{**}_\infty=Q^{**}_\infty\times\R_{W^{**}_\infty}$ and $W^*_\infty\cap W^{**}_\infty=c\times\R_{W^{**}_\infty}$, the pole $\xi_\infty^-$ lies in $\partial_\infty(c\times\R_{W^{**}_\infty})$ at angle $\alpha_F\ge\alpha_{\min}>0$ to $\R_{W^{**}_\infty}$, so $\gamma^+_\infty(t)=(\alpha(t\sin\alpha_F),t\cos\alpha_F+z_0)$ where $\alpha\subset Q^{**}_\infty$ is a unit-speed geodesic asymptotic to $c$ at $-\infty$ with $d_{Q^{**}_\infty}(\alpha(0),c)=\delta$ and $d_X(\gamma^+_\infty(t),W^*_\infty)=d_{Q^{**}_\infty}(\alpha(t\sin\alpha_F),c)$. Because there are finitely many $\Gamma$-orbits of intersecting wall pairs $(W^*,W^{**})$ (hence finitely many $\Stab_\Gamma(W^{**})$-orbits of crossing geodesics $c\subset Q^{**}$ with $c/\Stab(c)$ compact), compactness and the absence of flat strips in $Q^{**}$ yield a strictly positive minimum limiting slope $m_\delta>0$ for $\frac{d}{ds}d_{Q^{**}}(\alpha(s),c)|_{d=\delta}$, and choosing $c_*=c_*(M^4,\delta):=\frac{1}{2}m_\delta\sin\alpha_{\min}>0$ ensures that every limiting geodesic satisfies
\[
  \frac{d}{ds}d_{Q^{**}}\bigl(\alpha(s),c\bigr)\Big|_{d=\delta}\;\ge\;\frac{2c_*}{\sin\alpha_{\min}}
\]
(otherwise a limit geodesic would satisfy $d_{Q^{**}}(\alpha_\infty(s),c_\infty)\le\delta$ for $s\le 0$, equal $\delta$ at $0$, and have derivative $0$ at $0$, forcing a complete flat strip $[0,\delta]\times\R\subset Q^{**}$). Consequently, first applying this to $i_n=0$---using convexity of $g_n(t):=d_X(\sigma_{0,n}(t),W^*_n)$ to bound $g'_n((r_0^+)^+)\ge g'_n((r_0^+)^-)\ge(g_n(r_0^+)-g_n(r_0^+-\tau))/\tau$, whose limit along $\gamma^+_\infty$ is strictly greater than $\frac{3}{2}c_*$ upon choosing a fixed $\tau>0$ sufficiently small---gives (with strict margin)
\[
  \frac{d^+}{dt}d_X\bigl(\sigma_{0,n}(t),W^*_n\bigr)\Big|_{t=r_0^+}\;\ge\;c_*
\]
for all large $n$, so convexity gives $d_X(\sigma_{0,n}(t),W^*_n)\ge\delta+c_*(t-r_0^+)$ for $t\ge r_0^+$. Setting $T_n^*:=r_0^++\frac{10s_n}{c_*}\le\frac{3}{8}T_n^+$, since $d_X(\sigma_{i,n}(t),\sigma_{0,n}(t))\le 2s_n$ we get $d_X(\Sigma_{0,j,n}(u,T_n^*),W^*_n)\ge 8s_n\gg\delta$ and hence $r_i^+<T_n^*\le\frac{3}{8}T_n^+$ for \emph{every} $i\in\{0,\dots,N_n\}$. Now applying the same slope bound $\ge c_*$ to all $i\in\{0,\dots,N_n\}$ at $r_i^+$ gives $d_X(\sigma_{i,n}(r_0^+),W^*_n)\ge\delta+c_*(r_0^+-r_i^+)$ when $r_i^+<r_0^+$, which combined with $d_X(\sigma_{i,n}(r_0^+),W^*_n)\le\delta+2s_n$ forces $|r_i^+-r_0^+|\le\frac{10s_n}{c_*}$ for every $i\in\{0,\dots,N_n\}$.

For each $j\in\{1,\dots,N_n\}$, set $f_j(u,t):=d_X(\Sigma_{0,j,n}(u,t),W^*_n)$ and apply Rectangle Unicoherence Separation on $R=[0,1]\times[t_-,T_n^*]$: the bottom edge lies in $U_0$ (by convexity of $W^*_n$), the top edge lies in $V_1$, and convexity of $f_j(0,\cdot)$ and $f_j(1,\cdot)$ places $(0,r_0^+)$ and $(1,r_j^+)$ in the connected set $\Gamma_j=\partial_R V_1\subseteq f_j^{-1}(\delta)$. By Step~0, every point $q\in\Sigma_{0,j,n}(\Gamma_j)$ lies within $\tilde{\epsilon}_n$ of some crossing wall $W'\perp W^*_n$, so $1$-Lipschitzness of $\pi_{W^*_n}$ gives $d_X(\pi_{W^*_n}(q),W'\cap W^*_n)\le\tilde{\epsilon}_n$. By $\epsilon_0$-separation of $\cF(W^*_n)$ and connectedness of $\Gamma_j$, $\pi_{W^*_n}(\Sigma_{0,j,n}(\Gamma_j))$ is locked into $N_{\tilde{\epsilon}_n}(F^{**}_n)$ for the single crossing flat $F^{**}_n:=W^{**}_{0,n}\cap W^*_n$ within $\tilde{\epsilon}_n$ of $\pi_{W^*_n}(\sigma_{0,n}(r_0^+))$, giving $d_X(\sigma_{j,n}(r_j^+),F^{**}_n)\le\delta+\tilde{\epsilon}_n\le 2\delta$ for all $j\in\{0,\dots,N_n\}$. Passing to $\Cone_\omega(X,\sigma_{0,n}(r_0^+),s_n^{-1})$ places infinitely many points $(\tau_j^+,y_j^{\omega})$ with $\tau_j^+\in[-\frac{10}{c_*},\frac{10}{c_*}]$ inside the ball of radius $\frac{10}{c_*}+2$ in the Euclidean $2$-flat $(F^{**}_n)_\omega\cong\R^2$ at pairwise distances $\ge\frac{1}{4}$, a contradiction.

\emph{Step 3 ($3$-wall contradiction).} We claim: \emph{for any sequence of walls $W_n\in\cW$ with $d_X(\sigma_{0,n}(0),W_n)\le\tilde{\epsilon}_n$, letting $-r^-<0<r^+$ be the two unique times where $d_X(\sigma_{0,n}(t),W_n)=\delta$, there exists a single crossing wall $W'_n\perp W_n$ such that $d_X(\sigma_{0,n}(-r^-),W'_n)\le\tilde{\epsilon}_n$ and $d_X(\sigma_{0,n}(+r^+),W'_n)\le\tilde{\epsilon}_n$ (hence $d_X(\sigma_{0,n}(t),W'_n)\le\tilde{\epsilon}_n$ for all $t\in[-r^-,r^+]$ by convexity).}

To prove the claim, Step~2 yields fixed $\tau_+,\tau_->0$ such that $d_X(\sigma_{0,n}(\pm\tau_\pm s_n),W_n)>3s_n$, hence $d_X(\Sigma_{0,j,n}(u,\pm\tau_\pm s_n),W_n)>s_n\gg\delta$ for all $j,u$ and all large $n$. By Step~0, $\sigma_{0,n}(+r^+)$ lies within $\tilde{\epsilon}_n$ of a unique wall $W^+_n\perp W_n$ and $\sigma_{0,n}(-r^-)$ lies within $\tilde{\epsilon}_n$ of a unique wall $W^-_n\perp W_n$.
\begin{itemize}[leftmargin=*]
\item First, for every $j\in\{1,\dots,N_n\}$ with $d_X(\sigma_{j,n}(0),W_n)\le\delta$: apply Rectangle Unicoherence Separation to $f_j(u,t):=d_X(\Sigma_{0,j,n}(u,t),W_n)$ on $R^+=[0,1]\times[0,\tau_+ s_n]$ at threshold $2\delta$ ($2\delta\le\frac{1}{4}\epsilon_0$). The bottom edge has $f_j\le\delta<2\delta$ (convexity of $W_n$) and the top edge has $f_j>s_n\gg 2\delta$, so the connected boundary $\Gamma_j\subseteq f_j^{-1}(2\delta)$ joins $(0,\tilde{r}_0^+)$ to $(1,\tilde{r}_j^+)$, locking all such $\sigma_{j,n}(\tilde{r}_j^+)$ within $3\delta$ of a single crossing flat $\widetilde{F}^+_n\in\cF(W_n)$. Projecting onto the Euclidean $2$-flat $\widetilde{F}^+_n\cong\R^2$, we claim that at most $M_1(\tau_+):=\lceil 200(\tau_++4)^2\rceil$ indices $j$ satisfy $d_X(\sigma_{j,n}(0),W_n)\le\delta$ for all large $n$: indeed, if at least $M_1(\tau_+)+1$ indices $j_1,\dots,j_{M_1+1}$ satisfied this condition along a subsequence, then passing to $\Cone_\omega(X,\sigma_{0,n}(0),s_n^{-1})$ would place $M_1(\tau_+)+1$ limit points $\lim_\omega\pi_{\widetilde{F}^+_n}(\sigma_{j_r,n}(\tilde{r}_{j_r}^+))$ inside the disk of radius $\tau_++3$ in the Euclidean $2$-flat $(\widetilde{F}^+_n)_\omega\cong\R^2$ at pairwise distances $\ge\frac{1}{4}$ (from $b_n(\sigma_{j,n}(t))=t$ and $\frac{1}{4}$-separation of $\{y_j^\omega\}$), contradicting Euclidean area packing in $\R^2$.
\item Next, consider any $j\in\{1,\dots,N_n\}$ with $d_X(\sigma_{j,n}(0),W_n)>\delta$, and let $u_j^*\in(0,1)$ be the unique point where $d_X(\Sigma_{0,j,n}(u_j^*,0),W_n)=\delta$ (uniqueness by convexity in $u$). Apply Rectangle Unicoherence Separation to $f_j$ on $R^+=[0,1]\times[0,\tau_+ s_n]$ at threshold $\delta$, with $U_0^+$ the component of $\{f_j<\delta\}$ containing $(0,0)$, $A^+:=\overline{U_0^+}$, and $V_1^+$ the component of $R^+\setminus A^+$ containing the top edge $[0,1]\times\{\tau_+ s_n\}$. Always $(0,r^+)\in\Gamma_j^+:=\partial_{R^+} V_1^+\subseteq f_j^{-1}(\delta)$.
  \begin{itemize}[leftmargin=1.5em]
  \item \emph{Case R1 ($A^+\cap(\{1\}\times[0,\tau_+ s_n])\neq\emptyset$):} Setting $r_j^+:=\max\{t\in[0,\tau_+ s_n] : (1,t)\in A^+\}\in(0,\tau_+ s_n)$, the segment $\{1\}\times(r_j^+,\tau_+ s_n]$ is disjoint from $A^+$ and meets the top edge, hence lies in $V_1^+$, so $(1,r_j^+)\in A^+\cap\overline{V_1^+}=\Gamma_j^+$. Connectedness of $\Gamma_j^+$ and $\epsilon_0$-separation of $\cF(W_n)$ lock $\sigma_{j,n}(r_j^+)$ within $2\delta$ of $W^+_n\cap W_n$; by the exact same $\R^2$ packing bound, at most $M_2(\tau_+):=\lceil 200(\tau_++4)^2\rceil$ indices $j$ lie in Case~R1 for all large $n$.
  \item \emph{Case R2 ($A^+\cap(\{1\}\times[0,\tau_+ s_n])=\emptyset$):} Then $([0,1]\times\{\tau_+ s_n\})\cup(\{1\}\times[0,\tau_+ s_n])\cup((u_j^*,1]\times\{0\})$ is connected and disjoint from $A^+$, hence contained in $V_1^+$, placing $(u_j^*,0)\in\Gamma_j^+$. Connectedness of $\Gamma_j^+$ locks $p_j:=\Sigma_{0,j,n}(u_j^*,0)$ within $\tilde{\epsilon}_n$ of $W^+_n$ (using no triple wall intersections to identify the wall at $p_j$ with $W^+_n$).
  \end{itemize}
\item Applying the same dichotomy on $R^-=[0,1]\times[-\tau_- s_n,0]$ eliminates at most $M_2(\tau_-)$ further indices. Since $N_n\to\infty$, for all large $n$ there exists an index $j$ falling in Case~R2 on both $R^+$ and $R^-$. For this $j$, $p_j=\Sigma_{0,j,n}(u_j^*,0)$ satisfies $d_X(p_j,W_n)=\delta$, $d_X(p_j,W^+_n)\le\tilde{\epsilon}_n$, and $d_X(p_j,W^-_n)\le\tilde{\epsilon}_n$. By $\epsilon_0$-separation of $\cF(W_n)$ we obtain $W^+_n\cap W_n=W^-_n\cap W_n$, and no triple wall intersections \cite[Theorem~2.5(iv)]{Xie04} forces $W^+_n=W^-_n=:W'_n$, proving the claim.
\end{itemize}

To reach the final contradiction: by Step~0, pick $W_{0,n}\in\cW$ with $d_X(\sigma_{0,n}(0),W_{0,n})\le\tilde{\epsilon}_n$. Applying the claim to $W_{0,n}$ produces $W_{1,n}\perp W_{0,n}$ ($W_{1,n}\neq W_{0,n}$) with $d_X(\sigma_{0,n}(t),W_{1,n})\le\tilde{\epsilon}_n$ for all $t\in[-r_0^-,r_0^+]$ (in particular at $t=0$). Applying the claim a second time to $W_{1,n}$ produces $W_{2,n}\perp W_{1,n}$ ($W_{2,n}\neq W_{1,n}$) with $d_X(\sigma_{0,n}(r_1^+),W_{2,n})\le\tilde{\epsilon}_n$ and $d_X(\sigma_{0,n}(0),W_{2,n})\le\tilde{\epsilon}_n$, where $r_1^+:=\sup\{t\ge 0 : d_X(\sigma_{0,n}(t),W_{1,n})\le\delta\}$. Because $d_X(\sigma_{0,n}(t),W_{1,n})\le\tilde{\epsilon}_n<\delta$ on $[-r_0^-,r_0^+]$, we have $r_1^+>r_0^+$; by convexity of $d_X(\sigma_{0,n}(\cdot),W_{0,n})$ (which is $\le\tilde{\epsilon}_n<\delta$ at $0$ and equals $\delta$ at $r_0^+$), $d_X(\sigma_{0,n}(r_1^+),W_{0,n})>\delta>\tilde{\epsilon}_n\ge d_X(\sigma_{0,n}(r_1^+),W_{2,n})$, proving $W_{2,n}\neq W_{0,n}$. Thus $W_{0,n},W_{1,n},W_{2,n}$ are three pairwise distinct walls all within $\tilde{\epsilon}_n$ of $x:=\sigma_{0,n}(0)$. Picking $q_1\in W_{1,n}$ with $d_X(x,q_1)\le\tilde{\epsilon}_n$, we have $\pi_{W_{0,n}}(q_1)\in\pi_{W_{0,n}}(W_{1,n})=W_{0,n}\cap W_{1,n}$ and $d_X(x,\pi_{W_{0,n}}(q_1))\le d_X(x,\pi_{W_{0,n}}(x))+d_X(\pi_{W_{0,n}}(x),\pi_{W_{0,n}}(q_1))\le 2\tilde{\epsilon}_n$, whence $d_X(W_{0,n}\cap W_{1,n},W_{2,n})\le 3\tilde{\epsilon}_n\to 0$, contradicting $\epsilon_0>0$.
\end{proof}

\begin{proposition}[Uniform wall and singular-alignment localization of $B_m(Y;p)$]\label{prop:4man-gate}
For every $\epsilon_*>0$, there exists $R_0=R_0(M^4,\beta,C_1,\epsilon_*)\ge 16$ such that for all $R\ge R_0$, every $\Delta\in[D(R)R, C_1 R^\beta]$, every finite nonempty $Y\subset X$ with $\diam_X(Y)\le\Delta$, every $p\in Y$, every radial band $A_m$ with $L_m=mR\ge\frac{\Delta}{10}$ (setting $u_m:=L_m-0.08\Delta$, $h_R:=\sqrt{D(R)}R$, $r_a:=L_m-0.04\Delta$, and $r_b:=L_m-0.01\Delta$), and every $x\in B_m(Y;p)$, there exists a wall $W\in\cW$ such that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item $d_X(x,W)\le 2h_R$, and
\item $d_X(\Pi^p_{r_a}(x),W)\le 5R$, $d_X(\Pi^p_{r_b}(x),W)\le 5R$, and $|z_W(\Pi^p_{r_b}(x))-z_W(\Pi^p_{r_a}(x))|\ge(1-\frac{\epsilon_*}{2})(r_b-r_a)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Suppose the statement fails along $R_n\to\infty$. For each $n$ and $x=x_n\in B_m(Y_n;p_n)$, pick $Y_0\subset B_X(x,4R)\cap Y$ with $|Y_0|>M_0(R)=\exp(R/(\log R)^2)$ whose projections at $u_m$ are pairwise $\varepsilon R$-separated. Write $\sigma_y(t):=\Pi^p_t(y)$, $r_1:=L_m-h_R$, and $h_+:=(L_m-4R)-r_1\ge\frac{1}{2}h_R$.

\emph{Step 1 (Intrinsic cluster extraction at radius $8R$, two-sided window, and Lemma~\ref{lem:4man-loc} at $r_1=L_m-h_R$).} Since $\Pi^p_{u_m}=\Pi^p_{u_m}\circ\Pi^p_{r_1}$ is $1$-Lipschitz, $\Pi^p_{r_1}(Y_0)$ is pairwise $\varepsilon R$-separated inside $B_X(\Pi^p_{r_1}(x),4R)$ (which has diameter $\le 8R$). Set $J_1:=\lceil\log_2(16/\varepsilon)\rceil+1=O(\log\log R)$ and $r^{(k)}:=2^{-k}(8R)$ ($0\le k\le J_1$, so $r^{(J_1)}<\frac{1}{2}\varepsilon R$ strictly), and put $M_k:=\max_{y\in Y_0}\#\{y'\in Y_0 : d_X(\sigma_{y'}(r_1),\sigma_y(r_1))\le r^{(k)}\}$. Then $M_0=|Y_0|>M_0(R)$ and $M_{J_1}=1$ (strictly, since $\Pi^p_{r_1}(Y_0)$ is pairwise $\varepsilon R$-separated), so telescoping yields $k^*\in\{0,\dots,J_1-1\}$ with $M_{k^*}/M_{k^*+1}\ge M_0(R)^{1/J_1}>1$ (which forces $M_{k^*}>1$ and hence $s_1:=r^{(k^*)}\in[\frac{1}{2}\varepsilon R,8R]$). Picking $y_0\in Y_0$ achieving $M_{k^*}$, and taking a maximal subset $C_1=\{y_0,\dots,y_{N_1}\}$ (starting with $y_0$) of $\{y\in Y_0 : d_X(\sigma_y(r_1),\sigma_{y_0}(r_1))\le s_1\}$ that is $\frac{s_1}{2}$-separated in the projected metric $d_X(\sigma_y(r_1),\sigma_{y'}(r_1))$ gives $N_1+1=|C_1|\ge M_{k^*}/M_{k^*+1}\ge\exp(c_1 R/((\log R)^2\log\log R))$ for a uniform constant $c_1>0$. Put $T_1^+:=\frac{s_1}{8R}h_+\ge\frac{\sqrt{D(R)}}{16}s_1$ and $T_1^-:=\frac{1}{4}T_1^+$. Because $y_i,y_0\in B_X(x,4R)$, we have $d_X(\sigma_{y_i}(r_1+h_+),\sigma_{y_0}(r_1+h_+))\le d_X(y_i,y_0)\le 8R$. For $t\in[r_1,r_1+T_1^+]$, $\CAT(0)$ convexity on $[r_1,r_1+h_+]$ gives $d_X(\sigma_{y_i}(t),\sigma_{y_0}(t))\le s_1+\frac{T_1^+}{h_+}(8R)=2s_1$, while comparison at $p$ gives $d_X(\sigma_{y_i}(t),\sigma_{y_j}(t))\ge\frac{s_1}{2}$. For $t\in[r_1-T_1^-,r_1]$, comparison at $p$ gives $d_X(\sigma_{y_i}(t),\sigma_{y_0}(t))\le s_1$, while $\CAT(0)$ convexity on $[t,r_1+h_+]$ (writing $r_1=(1-\lambda)t+\lambda(r_1+h_+)$ with $\lambda\le\frac{T_1^-}{h_+}=\frac{s_1}{32R}$) gives $\frac{s_1}{2}\le(1-\lambda)d_X(\sigma_{y_i}(t),\sigma_{y_j}(t))+\lambda(8R)\le d_X(\sigma_{y_i}(t),\sigma_{y_j}(t))+\frac{s_1}{4}$, so $d_X(\sigma_{y_i}(t),\sigma_{y_j}(t))\ge\frac{s_1}{4}$. Using $b_n(q):=d_X(p,q)-r_1$, Lemma~\ref{lem:4man-loc} at $r_1$ yields a wall $W_{\mathrm{end}}\in\cW$ and a pole $\xi^+\in\partial_\infty W_{\mathrm{end}}$ with $d_X(\sigma_{y_0}(r_1),W_{\mathrm{end}})\to 0$ and $\frac{d}{dt}b_{\xi^+}(\sigma_{y_0}(t))|_{t=r_1}\to -1$. Translating $\sigma_{y_0}(r_1)$ into $K_0$ and stabilizing $\overline{W}_{\mathrm{end}}$ and its antipodal poles $\bar{\xi}^\pm$ by local finiteness shows that $\lim\dot{\sigma}_{y_0}(r_1)$ is the unit singular vector toward $\bar{\xi}^+$, opposite to $\bar{\xi}^-$; hence also $\frac{d}{dt}b_{\xi^-}(\sigma_{y_0}(t))|_{t=r_1}\to +1$ for the opposite pole $\xi^-\in\partial_\infty W_{\mathrm{end}}$.

\emph{Step 2 (Busemann monotonicity on $[0,r_1-\frac{1}{8}T_1^-]$).} Since $t\mapsto b_{\xi^+}(\sigma_{y_0}(t))$ is convex and $1$-Lipschitz on $[0,r_1]$, $-1\le\frac{d^+}{dt}b_{\xi^+}(\sigma_{y_0}(t))\le -1+o(1)$ for all $t\in[0,r_1]$; symmetrically, $+1-o(1)\le\frac{d^+}{dt}b_{\xi^-}(\sigma_{y_0}(t))\le +1$ for all $t\in[r_1,r_1+T_1^+]$. For every $y\in C_1$ and every $t\in[0,r_1-\frac{1}{8}T_1^-]$, $d_X(\sigma_y(r_1),\sigma_{y_0}(r_1))\le s_1$ and $d_X(\sigma_y(t),\sigma_{y_0}(t))\le s_1$ give
\[
  -1\;\le\;\frac{d^+}{dt}b_{\xi^+}(\sigma_y(t))\;\le\;\frac{b_{\xi^+}(\sigma_y(r_1))-b_{\xi^+}(\sigma_y(t))}{r_1-t}\;\le\;-1+o(1)+\frac{2s_1}{\frac{1}{8}T_1^-}\;=\;-1+o(1).
\]

\emph{Step 3 (No entry/exit inside $[r_1-\frac{1}{2}T_1^-,r_1+\frac{1}{2}T_1^+]$ on $\sigma_{y_0}$).} Put $f_y(t):=d_X(\sigma_y(t),W_{\mathrm{end}})$ and $r_{\mathrm{enter}}(y):=\inf\{t\in[0,r_1] : f_y(t)\le\delta\}$. If $r_{\mathrm{enter}}(y_0)\in(r_1-\frac{1}{2}T_1^-,r_1)$ along a subsequence, then $f_{y_0}(r_{\mathrm{enter}}(y_0))=\delta$ and $C_1$ supplies a two-sided window of half-lengths $\ge\frac{1}{2}T_1^-\gg s_1$ around $r_{\mathrm{enter}}(y_0)$. Lemma~\ref{lem:4man-loc} at $r_{\mathrm{enter}}(y_0)$ yields a wall $W'\neq W_{\mathrm{end}}$ with $d_X(\sigma_{y_0}(r_{\mathrm{enter}}(y_0)),W')\to 0$ and $\dot{\sigma}_{y_0}(r_{\mathrm{enter}}(y_0))$ aligned with a pole of $W'$. Since $d_X(W',W_{\mathrm{end}})\le\delta+o(1)<d_{\min}^{\mathrm{disj}}(\cW)$, translating $\sigma_{y_0}(r_{\mathrm{enter}}(y_0))$ into $K_0$ and stabilizing $(W'^\infty,W_{\mathrm{end}}^\infty)$ by local finiteness yields $W'^\infty\perp W_{\mathrm{end}}^\infty$ (whose poles are distinct since $\alpha_F\ge\alpha_{\min}>0$), yet Step~2 gives $\frac{d^+}{dt}b_{\tilde{\xi}^+}(\tilde{\gamma}_\infty(t))\equiv -1$ on $(-\infty,0]$ (even if $r_1-r_{\mathrm{enter}}(y_0)$ remains bounded), which forces $\tilde{\gamma}_\infty(+\infty)=\tilde{\xi}^+$ to be simultaneously a pole of $W'^\infty$ and of $W_{\mathrm{end}}^\infty$, contradiction. Symmetrically, if $\sigma_{y_0}$ exited $N_\delta(W_{\mathrm{end}})$ forward at some $r_{\mathrm{exit}}\in(r_1,r_1+\frac{1}{2}T_1^+)$, Lemma~\ref{lem:4man-loc} at $r_{\mathrm{exit}}$ and local finiteness give $W'^\infty\perp W_{\mathrm{end}}^\infty$ with $\tilde{\gamma}_\infty$ a singular geodesic of $W'^\infty$ (so both $\tilde{\gamma}_\infty(\pm\infty)$ are poles of $W'^\infty$), while Step~2's $\xi^-$ bound forces $\tilde{\gamma}_\infty(-\infty)=\tilde{\xi}^-$ to be simultaneously a pole of $W_{\mathrm{end}}^\infty$ and of $W'^\infty$, contradiction. Hence $r_{\mathrm{enter}}(y_0)\le r_1-\frac{1}{2}T_1^-$ and $f_{y_0}(t)\le\delta$ on $[r_1-\frac{1}{2}T_1^-,r_1+\frac{1}{2}T_1^+]$.

\emph{Step 4 (Every $y\in C_1$ satisfies $f_y(r'_1)\le\frac{\delta}{2}$ at $r'_1:=r_1-\frac{1}{4}T_1^-$).} Set $A_n:=\frac{1}{8}T_1^-$. On $[r'_1-A_n,r'_1+A_n]=[r_1-\frac{3}{8}T_1^-,r_1-\frac{1}{8}T_1^-]$, Steps~1 and~3 give $f_y(t)\le 2s_1+\delta$ and Step~2 gives $\frac{d^+}{dt}b_{\xi^+}(\sigma_y(t))\to -1$ uniformly over all $y\in C_1$. Applying Lemma~\ref{lem:4man-basic}(2) to $y_n\in\operatorname{arg\,max}_{y\in C_1} f_y(r'_1)$ (with $S_n=2s_1+\delta\ll A_n$) yields $\max_{y\in C_1} f_y(r'_1)\to 0$, so $f_y(r'_1)\le\frac{\delta}{2}$ for all $y\in C_1$ and all large $n$.

\emph{Step 5 (Uniform negative entry slope $-\mu_0<0$).} There exists $\mu_0=\mu_0(M^4,\delta)>0$ such that for all large $n$ and every $y\in C_1$ with $r_{\mathrm{enter}}(y)\ge L_m-0.05\Delta$, we have $f'_y(r_{\mathrm{enter}}(y)^-)\le -\mu_0$. Indeed, by Step~4 $f_y(r'_1)\le\frac{\delta}{2}<\delta=f_y(r_{\mathrm{enter}}(y))$, so convexity gives $f'_y(r_{\mathrm{enter}}(y)^-)\le f'_y(r_{\mathrm{enter}}(y)^+)\le-\frac{\delta/2}{r'_1-r_{\mathrm{enter}}(y)}<0$. If $f'_{y_n}(r_{\mathrm{enter}}(y_n)^-)\to 0$ along a subsequence, then $r'_1-r_{\mathrm{enter}}(y_n)\to+\infty$, and for every fixed $t>0$ convexity gives $\delta+tf'_{y_n}(r_{\mathrm{enter}}(y_n)^-)\le f_{y_n}(r_{\mathrm{enter}}(y_n)+t)\le\delta$, so $f_{y_n}(r_{\mathrm{enter}}(y_n)+t)\to\delta$. Translating $\sigma_{y_n}(r_{\mathrm{enter}}(y_n))$ into $K_0$ and stabilizing $(\widetilde{W},\tilde{\xi}^+)$ by local finiteness gives a ray $\tilde{\gamma}_\infty([0,\infty))$ at constant distance $\delta>0$ from $\widetilde{W}$ with $\frac{d}{dt}b_{\tilde{\xi}^+}(\tilde{\gamma}_\infty(t))\equiv -1$ (by Step~2, as $r_{\mathrm{enter}}(y_n)+t\le r'_1$); translating $\tilde{\gamma}_\infty(t_k)$ into $K_0$ along $t_k\to+\infty$ and stabilizing $(\overline{W},\bar{\xi}^+)$ again by local finiteness yields a complete two-sided line at constant distance $\delta>0$ from $\overline{W}$ with $\frac{d}{dt}b_{\bar{\xi}^+}\equiv -1$, contradicting Lemma~\ref{lem:4man-basic}(1).

\emph{Step 6 ($\frac{\delta}{4}$-shell pigeonhole rules out $r_{\mathrm{enter}}(y_0)>L_m-0.04\Delta$).} Suppose $t_0:=r_{\mathrm{enter}}(y_0)>L_m-0.04\Delta$. By Step~5 and convexity of $f_{y_0}$, $f_{y_0}(t)\ge\delta+\mu_0(t_0-t)$ for all $t\in[0,t_0]$. Since $d_X(\sigma_y(t),\sigma_{y_0}(t))\le s_1\le 8R$ for all $y\in C_1$, $f_y(t)\ge\delta+\mu_0(t_0-t)-8R>\delta$ for $t<t_0-\frac{8R}{\mu_0}$, giving $r_{\mathrm{enter}}(y)\ge t_0-\frac{8R}{\mu_0}>L_m-0.05\Delta$ (for large $R$); applying Step~5 to $y$ symmetrically gives $r_{\mathrm{enter}}(y)\le t_0+\frac{8R}{\mu_0}$. Partitioning $[t_0-\frac{8R}{\mu_0},t_0+\frac{8R}{\mu_0}]$ into $O(R)$ subintervals of length $\frac{\delta}{4}$ and pigeonholing over $C_1$ yields a radius $r_*\le r'_1+\frac{\delta}{4}<L_m-\frac{1}{2}h_R$ and $C_2\subset C_1$ of size $|C_2|\ge\exp(c_2 R/((\log R)^2\log\log R))$ (for a uniform constant $c_2>0$) such that $|r_{\mathrm{enter}}(y)-r_*|\le\frac{\delta}{4}$---hence $f_y(r_*)\in[\frac{3\delta}{4},\frac{5\delta}{4}]$---for every $y\in C_2$. Since $C_2\subset Y_0$ is pairwise $\varepsilon R$-separated at $u_m<r_*$ and $(L_m-4R)-r_*\ge\frac{1}{2}h_R$ while $r_*\ge 0.04\Delta\gg\frac{1}{2}h_R$, repeating Step~1 and Lemma~\ref{lem:4man-loc} on $C_2$ at $r_*$ yields $y_*\in C_2$ and a wall $W_2\neq W_{\mathrm{end}}$ (since $f_{y_*}(r_*)\ge\frac{3\delta}{4}$) with $d_X(\sigma_{y_*}(r_*),W_2)\to 0$ and $\dot{\sigma}_{y_*}(r_*)$ aligned with $\R_{W_2}$. Since $d_X(W_2,W_{\mathrm{end}})\le\frac{5\delta}{4}+o(1)<d_{\min}^{\mathrm{disj}}(\cW)$, translating $\sigma_{y_*}(r_*)$ into $K_0$ and stabilizing $(W_2^\infty,W_{\mathrm{end}}^\infty)$ by local finiteness gives $W_2^\infty\perp W_{\mathrm{end}}^\infty$ along a $2$-flat $F^\infty$ containing $\R_{W_2^\infty}$, so the limit line $\gamma_\infty\subset W_2^\infty$ is parallel to $F^\infty\subset W_{\mathrm{end}}^\infty$ and stays at constant bounded distance from $W_{\mathrm{end}}^\infty$ on all of $\R$. Yet by Step~5, $f_{y_*}(r_*-t)\ge\delta+\mu_0(t-\frac{\delta}{4})\to+\infty$ as $t\to+\infty$, contradiction.

Therefore $r_{\mathrm{enter}}(y_0)\le L_m-0.04\Delta=r_a$. By convexity of $f_{y_0}$ and Step~3, $d_X(\sigma_{y_0}(t),W_{\mathrm{end}})\le\delta$ for all $t\in[r_a,r_1]$. Since $y_0\in B_X(x,4R)$ gives $d_X(\sigma_x(t),\sigma_{y_0}(t))\le 4R$ and $d_X(x,\sigma_{y_0}(r_1))\le h_R+8R$, we obtain $d_X(x,W_{\mathrm{end}})\le 2h_R$ and $d_X(\Pi^p_{r_a}(x),W_{\mathrm{end}}),d_X(\Pi^p_{r_b}(x),W_{\mathrm{end}})\le 5R$ for large $R$. Finally, since $b_{\xi^+}|_{W_{\mathrm{end}}}=-z_{W_{\mathrm{end}}}+\mathrm{const}$ and $d_X(\sigma_{y_0}(t),W_{\mathrm{end}})\le\delta$ on $[r_a,r_b]$, Step~2 yields $|z_{W_{\mathrm{end}}}(\Pi^p_{r_b}(x))-z_{W_{\mathrm{end}}}(\Pi^p_{r_a}(x))|\ge(r_b-r_a)(1-o(1))-10R-2\delta\ge(1-\frac{\epsilon_*}{2})(r_b-r_a)$ for large $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real-analytic-4man}]
Let $\epsilon_*:=\epsilon_*(M^4,7)>0$ and $L_0:=L_0(M^4,7)<\infty$ be the constants from Lemma~\ref{lem:4man-basic}(4) for $M=7$. Since $\cW$ consists of finitely many $\Gamma$-orbits of proper $\CAT(0)$ $3$-manifolds $W=Q\times\R$, Papasoglu--Swenson \cite[Theorem~4.4]{PS26b} gives $\dimAN(W)\le 3$ with a linear control constant $\kappa(W)$ on each representative; setting $\kappa:=\max_{[W]\in\Gamma\backslash\cW}\kappa(W)<\infty$, every $W^*\in\cW$ admits a $4$-colored, $5R$-disjoint, $5\kappa R$-bounded cover at every scale $R>0$.

Now let $(U,d_U)$ be finite nonempty with $|U|\le\exp(C_{\mathrm{card}} R^\beta)$, $\psi:U\to X$ $1$-Lipschitz with $\diam_X(\psi(U))\le\Delta\in[D(R)R, C_1 R^\beta]$, and $T$ entrywise nonnegative of $d_U$-propagation $\le R$ (if $\|P_U T P_U\|=0$, take a singleton). Form the Perron probability measure $\pi_U$ and $\pi:=\psi_*\pi_U$ on $Y:=\psi(U)$, fix $p\in Y$, and partition $Y$ into $A_{\mathrm{small}}$, $\{G_m(Y;p)\}$, and $\{B_m(Y;p)\}$ ($N_{\mathrm{lay}}\le 3C_1 R^{\beta-1}+3$ layers). If a heavy layer ($\pi$-mass $\ge N_{\mathrm{lay}}^{-1}$) is $A_{\mathrm{small}}$ or some $G_m(Y;p)$, the small-layer and good-layer cases of the proof of Proposition~\ref{prop:radial-band}(1) together with Lemma~\ref{lem:MH-ODH} immediately produce $U'\subset U$ with $\diam_X(\psi(U'))\le\frac{\Delta}{3}$ and norm loss $\le\exp(O(R/(\log R)^2))$.

If the heavy layer is some $B_m(Y;p)$, cover $B_m(Y;p)$ by the sets $S_W$ ($W\in\cW$) of points $x\in B_m(Y;p)$ satisfying Proposition~\ref{prop:4man-gate}(1)--(2) for $W$ with parameter $\epsilon_*$. For every $y\in U$ belonging to $N_{2R}^U(\psi^{-1}(S_W))$, we have $d_X(p,\psi(y))\ge L_m-2R>r_b=L_m-0.01\Delta$ for large $R$ (so $[\Pi^p_{r_a}(\psi(y)),\Pi^p_{r_b}(\psi(y))]$ is a geodesic segment of length $r_b-r_a=0.03\Delta$), and $1$-Lipschitzness of $\psi$, $\Pi^p_{r_a}$, $\Pi^p_{r_b}$, and $z_W\circ\pi_W$ yields $d_X(\Pi^p_{r_a}(\psi(y)),W)\le 7R$, $d_X(\Pi^p_{r_b}(\psi(y)),W)\le 7R$, and
\[
  \bigl|z_W(\Pi^p_{r_b}(\psi(y)))-z_W(\Pi^p_{r_a}(\psi(y)))\bigr|
  \;\ge\; \Bigl(1-\frac{\epsilon_*}{2}\Bigr)(0.03\Delta)-4R
  \;\ge\; (1-\epsilon_*)(0.03\Delta)
\]
for large $R$ (since $0.03\Delta\ge\max(L_0,\frac{8}{\epsilon_*})R$). By Lemma~\ref{lem:4man-basic}(4), at most one wall $W\in\cW$ contains $y$ in $N_{2R}^U(\psi^{-1}(S_W))$. Pigeonholing over $\{W\in\cW : \pi_U(\psi^{-1}(S_W))>0\}$ yields a wall $W^*\in\cW$ with $Z:=\psi^{-1}(S_{W^*})$ satisfying $\pi_U(Z)>0$ and $\pi_U(N_{2R}^U(Z)\cap U)\le N_{\mathrm{lay}}\pi_U(Z)$. Setting $U_{\mathrm{mid}}:=N_{3R}^U(Z)\cap U$ gives $\|P_{U_{\mathrm{mid}}} T P_{U_{\mathrm{mid}}}\|\ge N_{\mathrm{lay}}^{-1/2}\|P_U T P_U\|$ and $d_X(\psi(x),W^*)\le 2h_R+3R\le 3h_R$ for all $x\in U_{\mathrm{mid}}$.

Because $W^*$ is closed and convex, $\psi^*:=\pi_{W^*}\circ\psi:(U_{\mathrm{mid}},d_U)\to(W^*,d_X)$ is already $1$-Lipschitz with respect to the original pseudometric $d_U$ (at propagation scale $R$). Applying the $4$-colored, $5R$-disjoint, $5\kappa R$-bounded cover of $W^*$ via the proofs of Proposition~\ref{prop:qi-asdim}(2) and Lemma~\ref{lem:MH-ODH} to $P_{U_{\mathrm{mid}}} T P_{U_{\mathrm{mid}}}$ at scale $R$ yields a nonempty $U'\subset U_{\mathrm{mid}}$ with $\diam_{W^*}(\psi^*(U'))\le 5\kappa R+6R$ and
\[
  \|P_{U'} T P_{U'}\|\;\ge\;\frac{1}{2}\|P_{U_{\mathrm{mid}}} T P_{U_{\mathrm{mid}}}\|\;\ge\;\frac{1}{2N_{\mathrm{lay}}^{1/2}}\|P_U T P_U\|\;\ge\;\exp\!\left(-\frac{C_2 R}{(\log R)^2}\right)\|P_U T P_U\|.
\]
Since $d_X(\psi(x),\psi^*(x))\le 3h_R$ on $U_{\mathrm{mid}}$, we obtain
\[
  \diam_X\bigl(\psi(U')\bigr)\;\le\;\diam_{W^*}\bigl(\psi^*(U')\bigr)+6h_R\;\le\;(5\kappa+6)R+6\sqrt{D(R)}R\;\le\;\frac{\Delta}{3}
\]
for all sufficiently large $R$ (since $\Delta\ge D(R)R$ and $\sqrt{D(R)}/D(R)\to 0$). Thus $X\in\CODH$, and Theorem~\ref{thm:reduction} completes the proof.
\end{proof}

\section{Strict Separation From Single-Basepoint Finite Radial Contraction}

\begin{proposition}[Universal failure of single-basepoint finite radial contraction on $T_3\times\R^3$]\label{prop:separation}
Let $X:=T_3\times\R^3$ (the $\ell^2$ product of the $3$-regular metric tree of edge length~$1$ with $\R^3$). Then $X\in\CODH$ (by Theorems~\ref{thm:products} and~\ref{thm:cubical}), yet the finite-basepoint criterion of Proposition~\ref{prop:radial-band}\textup{(1)} fails simultaneously for every choice of basepoint $p\in Y$: for all sufficiently large $R$ and every $\Delta\in[D(R)R, C_1 R^\beta]$, there exists a finite nonempty $Y\subset X$ with $\diam_X(Y)<\Delta$ such that for every $p\in Y$, there exists a radial band $A_m$ ($L_m=mR\ge\frac{\Delta}{10}$) whose bad set $B_m(Y;p)=A_m$ is a single $4R$-connected component of diameter $>0.8\Delta$.
\end{proposition}

\begin{proof}
Fix a vertex $a_0\in T_3$, large $R$, $\Delta\in[D(R)R, C_1 R^\beta]$, and put $r_0:=0.49\Delta$. Let $Y\subset X$ be a maximal $1$-separated net in $S:=\overline{B}_{T_3}(a_0,1.5R)\times S_{\R^3}(0,r_0)\subset T_3\times\R^3$. Since $\diam_{T_3}(\overline{B}_{T_3}(a_0,1.5R))=3R$ and $\diam_{\R^3}(S_{\R^3}(0,r_0))=0.98\Delta$, we have $\diam_X(Y)\le\sqrt{(0.98\Delta)^2+9R^2}<\Delta$ for large $R$.

Fix any basepoint $p=(a_1,u_1)\in Y$, and put $d_1:=d_{T_3}(a_1,a_0)\in[0,1.5R]$. Set $m:=\lfloor r_0/R\rfloor$ (so $L_m:=mR\in[r_0-R,r_0]$ and $L_m\ge\frac{\Delta}{10}$), $A_m:=\{x\in Y : L_m\le d_X(p,x)<L_m+R\}$, and $u_m:=L_m-0.08\Delta$.

\emph{Step 1 (Connectedness and diameter of $A_m$).} Put $\rho:=L_m+0.5R$ ($|\rho-r_0|\le 0.5R$). On $S_{\R^3}(0,r_0)$, the latitude circle $\Sigma:=\{u\in S_{\R^3}(0,r_0) : \|u-u_1\|=\rho\}$ has Euclidean diameter $2\rho\sqrt{1-\frac{\rho^2}{4r_0^2}}\ge\sqrt{3}r_0-R>0.84\Delta$ for large $R$. For every $(a,u)\in\overline{B}_{T_3}(a_0,1.5R)\times\Sigma$, $d_X(p,(a,u))=\sqrt{d_{T_3}(a_1,a)^2+\rho^2}\in[\rho,\rho+\frac{9R^2}{2L_m}]\subset[L_m+0.4R,L_m+0.6R]$, so every net point $y\in Y$ within distance~$1$ of $\overline{B}_{T_3}(a_0,1.5R)\times\Sigma$ belongs to $A_m$ (for $R\ge 10$). Moreover, every $x=(a,u)\in A_m$ satisfies $|\|u-u_1\|-\rho|\le R$, so moving $u$ along the meridian through $u_1$ onto $\Sigma$ moves $u$ by at most $1.5R$; hence every $x\in A_m$ lies within $2.5R$ of a net point near $\overline{B}_{T_3}(a_0,1.5R)\times\Sigma$. Since $\Sigma$ is path-connected, $A_m$ is a single $4R$-connected component of diameter $>0.8\Delta$.

\emph{Step 2 (Every point of $A_m$ is bad).} Fix $x=(a,u)\in A_m$. Let $T_*\subset T_3$ be the union of two connected components of $T_3\setminus\{a_0\}$ not containing $a_1$. Pick $M:=2^{\lfloor 0.5R\rfloor}$ points $a'_1,\dots,a'_M\in T_*\cap S_{T_3}(a_0,1.5R)$ in pairwise distinct connected components of $T_*\setminus B_{T_3}(a_0,0.5R)$. For each $j\in\{1,\dots,M\}$, choose $y_j=(a''_j,u''_j)\in Y$ within distance~$1$ of $(a'_j,u)\in S$; then $d_X(x,y_j)\le d_{T_3}(a,a'_j)+1\le 3R+1<4R$, so $y_j\in B_X(x,4R)\cap Y$. In $T_3\times\R^3$, $\Pi^p_{u_m}(y_j)$ scales the $T_3$-coordinate along $[a_1,a''_j]$ by $\lambda_j:=u_m/d_X(p,y_j)\ge\frac{0.40\Delta}{0.51\Delta}>0.78$ for large $R$. Since $a'_j\in T_*$, $[a_1,a'_j]$ passes through $a_0$ with length $d_1+1.5R$, and $d_{T_3}(a''_j,a'_j)\le 1$ keeps $a''_j$ in the same component of $T_*\setminus B_{T_3}(a_0,0.5R)$ at distance $\ge d_1+1.5R-1$ from $a_1$. Thus $\Pi^p_{u_m}(y_j)_{T_3}$ lies on $[a_1,a''_j]$ at distance from $a_1$ at least
\[
  \lambda_j(d_1+1.5R-1)\;=\;d_1+\lambda_j(1.5R-1)-(1-\lambda_j)d_1\;\ge\; d_1+0.78(1.5R-1)-0.22(1.5R)\;>\; d_1+0.8R
\]
for large $R$. Hence $\Pi^p_{u_m}(y_j)_{T_3}$ stays in its own component of $T_*\setminus B_{T_3}(a_0,0.5R)$ at distance $>0.8R$ from $a_0$, so for all $j\neq j'$,
\[
  d_X\bigl(\Pi^p_{u_m}(y_j),\Pi^p_{u_m}(y_{j'})\bigr)\;\ge\; 2(0.8R-0.5R)\;=\;0.6R\;>\;2\varepsilon R.
\]
Therefore $\cN_{\varepsilon R}(\Pi^p_{u_m}(B_X(x,4R)\cap Y))\ge 2^{\lfloor 0.5R\rfloor}\gg\exp(R/(\log R)^2)=M_0(R)$, so $x\in B_m(Y;p)$ for every $x\in A_m$.
\end{proof}

\begin{proposition}[Universal failure of single-basepoint finite radial contraction on $\mathbb{H}^2\times\mathbb{H}^2$]\label{prop:separation-h2h2}
Let $X:=\mathbb{H}^2\times\mathbb{H}^2$ (dimension~$4$, asymptotic rank~$2$, sectional curvature~$-1$ on each factor). Then $X\in\CMH\subseteq\CODH$ (by Proposition~\ref{prop:regular-ideal}(1)), yet the finite-basepoint criterion of Proposition~\ref{prop:radial-band}\textup{(1)} fails simultaneously for every choice of basepoint $p\in Y$: for all sufficiently large $R$ and every $\Delta\in[D(R)R, C_1 R^\beta]$, there exists a finite nonempty $Y\subset X$ with $\diam_X(Y)<\Delta$ such that for every $p\in Y$, there exists a radial band $A_m$ ($L_m=mR\ge\frac{\Delta}{10}$) whose bad set $B_m(Y;p)$ contains a $4R$-connected component of diameter $>0.9\Delta$.
\end{proposition}

\begin{proof}
Fix $a_0,b_0\in\mathbb{H}^2$, set $m:=\lfloor 0.98\Delta/R\rfloor-1$ and $r_0:=\frac{1}{2}(m+0.5)R$ (so $2r_0=L_m+0.5R$ with $L_m=mR\in[0.98\Delta-2R,0.98\Delta-R]$). Let $Y\subset X$ be a maximal $1$-separated net in $S:=\overline{B}_{\mathbb{H}^2}(a_0,1.5R)\times S_{\mathbb{H}^2}(b_0,r_0)$; then $\diam_X(Y)\le\sqrt{(2r_0)^2+9R^2}<\Delta$ for large $R$.

Fix any $p=(a_1,b_1)\in Y$, and put $d_1:=d_{\mathbb{H}^2}(a_1,a_0)\in[0,1.5R]$ and $u_m:=L_m-0.08\Delta$.

\emph{Step 1 (Connected large subset of $A_m$).} Let $\Sigma_{\mathrm{opp}}\subset S_{\mathbb{H}^2}(b_0,r_0)$ be the closed semicircle of points $b$ with $\angle_{b_0}(b_1,b)\in[\frac{\pi}{2},\pi]$; it is path-connected of diameter $2r_0>0.9\Delta$. By the hyperbolic Law of Cosines, every $b\in\Sigma_{\mathrm{opp}}$ satisfies $\cosh d_{\mathbb{H}^2}(b_1,b)=1+2\sinh^2 r_0\sin^2(\frac{1}{2}\angle_{b_0}(b_1,b))\ge\sinh^2 r_0+1$, giving $2r_0-3\le d_{\mathbb{H}^2}(b_1,b)\le 2r_0$ for large $R$. Hence for every $(a,b)\in\overline{B}_{\mathbb{H}^2}(a_0,1.5R)\times\Sigma_{\mathrm{opp}}$, $d_X(p,(a,b))=\sqrt{d_{\mathbb{H}^2}(a_1,a)^2+d_{\mathbb{H}^2}(b_1,b)^2}\in[2r_0-3,2r_0+\frac{9R^2}{4r_0}]$, so every net point $y\in Y$ within distance~$1$ of $S_{\mathrm{opp}}:=\overline{B}_{\mathbb{H}^2}(a_0,1.5R)\times\Sigma_{\mathrm{opp}}$ lies in $A_m$ (as $2r_0=L_m+0.5R$). Since $S_{\mathrm{opp}}$ is path-connected, subdividing any path in $S_{\mathrm{opp}}$ into steps of length $\le 1$ and replacing each sample point by a net point within distance~$1$ yields a $3$-chain in $C:=N_1^X(S_{\mathrm{opp}})\cap Y$, so $C\subset A_m$ is $4R$-connected of diameter $\ge 2r_0-2>0.9\Delta$.

\emph{Step 2 (Every point of $C$ is bad).} Fix $x=(a,b)\in C$. If $a_1\neq a_0$, let $H_*\subset\mathbb{H}^2$ be the closed half-plane bounded by the geodesic through $a_0$ perpendicular to $[a_0,a_1]$ whose interior does not contain $a_1$; if $a_1=a_0$, let $H_*$ be any closed half-plane bounded by a geodesic through $a_0$. Pick $M:=\lfloor e^{0.5R}\rfloor$ points $a'_1,\dots,a'_M\in H_*\cap S_{\mathbb{H}^2}(a_0,1.4R)$ at pairwise angular separation $\ge e^{-0.5R}$ around $a_0$, and choose net points $y_j=(a''_j,b''_j)\in Y$ within distance~$1$ of $(a'_j,b)\in S$. Then $d_X(x,y_j)\le d_{\mathbb{H}^2}(a,a'_j)+1\le 2.9R+1<4R$, so $y_j\in B_X(x,4R)\cap Y$. For each $j$, $\Pi^p_{u_m}(y_j)$ scales the first coordinate along $[a_1,a''_j]$ by $\lambda_j:=u_m/d_X(p,y_j)\ge\frac{L_m-0.08\Delta}{L_m+5R}\ge 0.90$ for large $R$. Since $\angle_{a_0}(a_1,a'_j)\ge\frac{\pi}{2}$ (or $a_1=a_0$), the hyperbolic Law of Cosines gives $\cosh d_{\mathbb{H}^2}(a_1,a'_j)\ge\cosh d_1\cosh(1.4R)$, hence $d_{\mathbb{H}^2}(a_1,a'_j)\ge d_1+1.4R-\log 2$, and the altitude $h:=d_{\mathbb{H}^2}(a_0,[a_1,a'_j])$ satisfies $\sinh h\le\sinh(d_1)\sinh(1.4R)/\sinh d_{\mathbb{H}^2}(a_1,a'_j)<1$, so $h<\operatorname{arsinh}(1)<1$. Letting $q_j\in[a_1,a'_j]$ realize $h$ ($d_{\mathbb{H}^2}(a_1,q_j)\le d_1+1$), convexity of $d_{\mathbb{H}^2}$ on $[q_j,a'_j]$ vs.\ $[a_0,a'_j]$ keeps $[q_j,a'_j]$ within distance~$1$ of $[a_0,a'_j]$, and $d_{\mathbb{H}^2}(a'_j,a''_j)\le 1$ keeps $[a_1,a''_j]$ within distance~$1$ of $[a_1,a'_j]$. Thus $z_j:=\Pi^p_{u_m}(y_j)_1$ lies within distance~$2$ of a point $\tilde{z}_j\in[a_0,a'_j]$ at distance from $a_0$ at least $0.90(d_1+1.4R-2)-d_1-3\ge 1.26R-0.10(1.5R)-5\ge R$ for large $R$. By the hyperbolic Law of Cosines, for all $j\neq j'$ at angular separation $\theta\ge e^{-0.5R}$,
\[
  \sinh\!\left(\frac{d_{\mathbb{H}^2}(z_j,z_{j'})+4}{2}\right)
  \;\ge\; \sinh\!\left(\frac{d_{\mathbb{H}^2}(\tilde{z}_j,\tilde{z}_{j'})}{2}\right)
  \;\ge\; \sinh(R)\sin\!\left(\frac{e^{-0.5R}}{2}\right)
  \;\ge\; \frac{1}{8}e^{0.5R},
\]
so $d_X(\Pi^p_{u_m}(y_j),\Pi^p_{u_m}(y_{j'}))\ge d_{\mathbb{H}^2}(z_j,z_{j'})\ge R-10>2\varepsilon R$ for all large $R$. Thus $\cN_{\varepsilon R}(\Pi^p_{u_m}(B_X(x,4R)\cap Y))\ge M=\lfloor e^{0.5R}\rfloor>M_0(R)=\exp(R/(\log R)^2)$, proving $x\in B_m(Y;p)$ and hence $C\subseteq B_m(Y;p)$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}